\documentclass[11pt,a4paper]{article}
\usepackage[margin=25mm,top=26mm,bottom=26mm,headheight=16pt]{geometry}
\usepackage{amsmath,amsthm,amssymb,booktabs,microtype,xcolor,fancyhdr}
\definecolor{ink}{HTML}{153F57}
\definecolor{sea}{HTML}{066965}
\usepackage[colorlinks=true,linkcolor=sea,pdfauthor={Atsuo Sadahiro},pdftitle={Counting four-site supports at zero baseline increment}]{hyperref}
\newtheorem{lemma}{Lemma}
\newtheorem{proposition}{Proposition}
\newtheorem{theorem}{Theorem}
\newcommand{\sect}[1]{\section[#1]{\color{ink}#1}}
\newcommand{\ep}{\varepsilon}
\newcommand{\dd}{\mathrm d}

\allowdisplaybreaks[2]
\begin{document}
\noindent{\color{sea}\small\bfseries COUNTING AT THE RIGHT ENDPOINT}
\par\vspace{5mm}
{\LARGE\bfseries\color{ink}Counting four-site supports at zero\\[3pt] baseline increment\par}
\vspace{3mm}
\noindent{\large Atsuo Sadahiro}\par
\begin{abstract}
We count four-site perturbation supports at the midpoint of an alternating polynomial family. The perturbed vector is positive, preserves three signed moments and the baseline, and cancels a quadratic functional representing the cubic response. We impose the strict cutoff and count each support once. Under the stated estimates for this family, the number of supports at even order $m$ is at most $m^{7/12+o(1)}$. For a short pair we separate a slowly varying comparison graph from an exponential perturbation. For distant sites we use phase reflection and a radial Harnack estimate. In the intermediate range two projections share a height coordinate. Counting on the shorter height lattice gives the required exponent even when the other two lattice scales differ. The bound leaves open whether such supports exist at arbitrarily large orders.
\end{abstract}
\sect{The counting problem}
Throughout, P3 refers to the companion paper~\cite{P3}.
Use the alternating family and the midpoint vector $z^{\rm mid}$ of P3, Sections 1--2. Write $\mathcal I$ for its $2m$ movable sites, $X_i$ for their rescaled coordinates, $d_i$ for the signed moment weights and $\kappa_i$ for the baseline weights. For $h=f-z^{\rm mid}$ require
\[
 f>0,\qquad \sum_{i\in\mathcal I}d_i X_i^j h_i=0\quad(0\le j\le2),
 \qquad \sum_{i\in\mathcal I}\kappa_i h_i=0,\qquad F(f)=0 .
\]
Here $F$ is the coefficient of the cubic response in P3. It is quadratic in $f$. We count each support of size four once. We impose the P3 cutoff $E(f)<0$ throughout.

Write $N_m$ for this count. Order the four distances $m^2(b-i)$ from the last interior site $b$ as $p<U<T<S$.
\begin{theorem}[Four-site support count]\label{global59}
Assume the P3 inputs below. For each fixed $\ep>0$ and all sufficiently large even $m$,
\[
 N_m\le m^{7/12+\ep}.
\]
\end{theorem}
\paragraph{Inputs and scope.}
We assume the definitions and estimates of P3 listed here. We use the site factorization and separation in Sections 4--5 of P3, the residual and diagonal identities in Sections 12--15 of P3, the bound of eight completions for three fixed sites in P3 Section 12 and the unit column sign in Section 14 and the spacing, row and column estimates in Sections 18, 19 and 21 of P3. The small-position case uses P3 (16) only within its stated range. We distinguish the P3 site parameters from local chart variables by specifying the latter in each argument.

We give the input list in Section~\ref{sources61}. Lemma~\ref{radial60} derives P3 (13a) from the alternating polynomial data. Section~\ref{rows} uses this lemma to derive the signed band bound of P3 Section 20, including the deletion of four columns.

\newpage
\paragraph{Comparison with earlier counts.}
At zero increment, P3 Section 16 bounds the number of singular four-sets by $O((m\log m)^{3/2})$. Singularity is necessary for a nonzero displacement preserving the moments and baseline. It does not impose the remaining tests. P3 Section 21 bounds the number of solution supports with $U\le m/20$ by $O(m^{13/12}\sqrt{\log m})$. On that same range our exponent drops by $1/2$ up to arbitrarily small losses. Theorem~\ref{global59} also covers $U>m/20$. It does not improve the count for unrestricted singular sets or prove eventual nonexistence.
\paragraph{Proof guide.}
Section~\ref{rows} separates the cases using $W=\lambda_m U/(m\log m)$. The following rows are disjoint. Each exponent allows an arbitrarily small positive loss.
\begin{center}\small
\begin{tabular}{@{}lll@{}}
\toprule
Range & Counting step & Exponent\\
\midrule
$W\le 1/5$ & Short pair, Proposition~\ref{combined} & $1/2+1/12$\\
$W>1/5$, $T\ge m^{5/4}$ & Reflection, Proposition~\ref{far55} & $7/12$\\
$W>1/5$, $T<m^{5/4}$ & Exceptions and shared height, Section~\ref{pairplanes59} & $7/12$\\
\bottomrule
\end{tabular}
\end{center}
In the last row Proposition~\ref{highcount} first removes exceptional supports. Fixing $p$ then costs $1/3$. For $T=m^{1+o(1)}$ use Proposition~\ref{global58}. For positive limiting growth exponent of $T/m$, the two projections in Section~\ref{pairplanes59} leave at most $1/4$ for the remaining choices. The proof concludes there. No effective starting order is claimed.
\sect{Positions and the counting tools}\label{coords}

Order the four values of $m^2(b-i)$ as $p<U<T<S$, where $b$ is the last interior alternating site and $i$ denotes a site in unit coordinates. Set
\[
 B=m^2(1-b),\quad g=U-p,\quad A=T-U,\quad D=S-T,
 \qquad W=\frac{\lambda_m U}{m\log m}.
\]
We use the phase index $I$ of Section~\ref{phase}, with $I'=1/(\pi V)$ and integer values at the sites in this range. The positive function $L$ is the baseline weight per absolute moment displacement, up to a common factor. When both last sites are above $u$, write $n=I(S)-I(T)$ and determine $S$ from $T,n$. By moment interpolation the absolute ratios to the first displacement are
\[
 a_2=\frac{(T-p)(S-p)}{A(S-U)},\quad
 a_3=\frac{g(S-p)}{AD},\qquad a_4=\frac{g(T-p)}{(S-U)D}.
\]
Here $v$ as a reference site denotes the penultimate interior site. Denote the ordered positions by $t_i$ and put $N=|d_v|$, $y_i=d_i h_i/N$ and $p_i=t_i|y_i|$. The moment null vector has entries proportional to $1/\prod_{j\ne i}(t_i-t_j)$ by polynomial interpolation, so $a_i=|y_i/y_1|$. In particular $p_1\le p_2$ and $p_4\le p_3$. Write $\epsilon_i=1$ for a decrease of a reciprocal and $-1$ for an increase. If sites 3 and 4 increase, the exact baseline equation is
\begin{equation}\label{bal}
 a_3 L(T)+a_4L(S)=\epsilon_1 L(p)+\epsilon_2a_2L(U).
\end{equation}

A feasible support is singular in the sense of P3 Section 12, since the nonzero change vector annihilates the three moment rows and the baseline row. Hence fixing three sites leaves at most eight choices for the fourth.

An exponent $a$ in a count means an upper bound $m^{a+o(1)}$ unless an explicit loss is indicated. Write $\ell=\log m$. We pass to subsequences whenever a bounded ratio or logarithmic exponent needs a limit. Limits of unbounded positive ratios are allowed to be infinite.

\subsection{Determinants and small values}

Write $O(m^{-\infty})$ for an error bounded by $C_A m^{-A}$ for every fixed $A>0$. A finite set $\mathcal B$ of pairs of nonnegative integers is lower if decreasing either index preserves membership.
We use the determinant method of Bombieri and Pila~\cite{BP}. For the related problem of lattice points near smooth curves see Huxley and Sargos~\cite{HS}. We give the precise covering argument here because the two lattice scales can differ and the graphs vary with $m$. The cover alone does not bound the number of points on a polynomial component. Section~\ref{pairplanes59} treats the two projections together by retaining their common height.
\begin{lemma}\label{det}
Let $X,Y$ be integer coordinates translated and divided by $M,N$ respectively, with $1\le M,N\le m^{O(1)}$. In a bounded box assume
$Y=f_m(X)+O(m^{-\infty})$ at the samples, where $f_m$ is holomorphic and uniformly bounded in a fixed complex neighborhood of the horizontal interval. Put
\[
 h=|\mathcal B|\ge2,\quad Q=\binom h2,\quad
 (i_*,j_*)=\sum_{(i,j)\in\mathcal B}(i,j).
\]
For lower $\mathcal B$, the samples lie on the union of $O(M^{i_*/Q}N^{j_*/Q})$ zero sets of nonzero polynomials supported on $\mathcal B$.
\end{lemma}
\begin{proof}
Evaluate the monomials at any $h$ points in a horizontal interval of length $r$. Replacing $Y$ by $f_m(X)$ changes the determinant by $O(m^{-\infty})$. Expand each column about the center. Two equal Taylor powers give proportional columns, so the total degree is at least $Q$. Cauchy's estimate gives an absolutely summable bound $O(r^Q)$ for small $r$. The original determinant is an integer multiple of $M^{-i_*}N^{-j_*}$ by triangular translation on the lower set. For $r=cM^{-i_*/Q}N^{-j_*/Q}$ with $c$ small it vanishes. The resulting rank deficiency gives one polynomial per interval.
\end{proof}
\begin{lemma}\label{samples}
Suppose holomorphic $F_m$ converge locally uniformly on a connected neighborhood of a compact real interval to $F\not\equiv0$. At points separated by at least $m^{-B_0}$ for fixed $B_0>0$, the condition $|F_m|=O(m^{-\infty})$ holds uniformly at only $O(1)$ points of the interval.
\end{lemma}
\begin{proof}
Enclose each limiting zero in a small disjoint disk with zero-free boundary. Outside the disks uniform convergence excludes the samples. In a disk of multiplicity $b$, Rouch\'e's theorem gives $b$ zeros counted with multiplicity. Divide by the monic polynomial of these zeros. The quotient has modulus uniformly bounded below on the boundary and hence throughout the disk. Each sample is within $o(m^{-B_0})$ of some zero, proving the claim.
\end{proof}

The full triangle $i+j\le d$ has $\binom{d+2}{2}$ elements and coordinate sum $\binom{d+2}{3}$ on each axis. Each weight in Lemma~\ref{det} is therefore $c_d=4/[3(d+3)]$. We choose $d$ before taking subsequences.
\paragraph{Uniformity convention.}
We work in dyadic boxes with at most logarithmic powers of further subdivisions. If a bound fails by a fixed power of $m$, retain a most populated box and, after the fixed choices, a fiber with excess count. Divide each normalized index interval into $\lceil\ell^2\rceil$ parts and retain a most populated rectangle. Centering at a sample and taking a subsequence puts this shrinking rectangle in a single local graph disk whenever such disks exist along every subsequence after extraction. A graph disk of radius at least a constant times $1/\ell$ also suffices after rescaling. For an unbounded number of samples per determinant polynomial we may choose the offending polynomials before extracting their normalized coefficient limits. When a divisor of an integer axis is below one, boundedly many choices there and the P3 completion bound suffice if three sites are then fixed. The same applies to a fixed index gap determining the other endpoint from one endpoint.

\sect{Phase density and inversion}\label{phase}

Use P3, Sections 4 and 14, with $c=a_2^{\rm site}$ and $u=a_3^{\rm site}$ denoting the second and third alternating sites, distinct from the interpolation ratios. We use the separation of $0,c,u,1$ there. Let $P=(1-p_m)/2$, where $p_m$ is the alternating polynomial. Then $P(u)=1$, $P'(u)=0$, and $P$ has real roots, of multiplicities $m+3,m$ at $0,c$, with all others to the right of $u$. Put $f=|p_m'|/\sqrt{1-p_m^2}$ with removable limits. We claim
\begin{align*}
 f(x)\sqrt{(x-u)(1-x)}&=\mathcal B_m(x)+E_m(x),\\
 \mathcal B_m(x)&=4m+4-\frac{(m+3)\sqrt u}{x}
 -\frac{m\sqrt{(u-c)(1-c)}}{x-c},\\
 |E_m(x)|&\lesssim 1/(x-u),\qquad
 |\mathcal B_m(u)|\lesssim\sqrt m .
\end{align*}
The error bound holds also on disks of radius $(x-u)/2$ about $x$.

Take $Z(z)=\sqrt{(z-u)(z-1)}\sim z$ at infinity. To the left of $\Re z=u$ set $G_-=ZP'/P$. To the right use $G_+=ZP'/\sqrt{P(P-1)}$, positive beyond 1. Indeed $G_+^2=(z-u)J(z)$ with $J=(1-z)f^2$ continued by P3. Its zeros and poles are excluded from the right half-plane by the residual root bound. Thus $G_+$ is holomorphic and positive on $(u,1)$. Subtracting $\mathcal B_m$ removes the left poles and the common value at infinity. Cauchy's formula on the two half-planes represents the remainder by the boundary jump.

On $z=u+iy$ put $\eta=|y|>0$. List all roots $\zeta_j$ of $P$ with multiplicity, put $d_j=|u-\zeta_j|$ and $q_j=\eta/d_j$. Because $P(u)=1$,
\[
 R^2:=|P(z)|^2=\prod_j(1+q_j^2)>1.
\]
On each open half-line the ratio $G_+/G_-$ is the branch of $(1-1/P)^{-1/2}$ tending to one at infinity, by the expansions there and continuation in $|1/P|<1$. Thus the difference of this factor from one has modulus at most $C/\sqrt{R^2-1}$, by the Taylor bound for $R\ge2$ and $|1-1/P|\ge 1-1/R$ otherwise.

\paragraph{Cancellation in the jump.}
Subtract the logarithmic derivative at $u$, which vanishes. Then
\[
 \eta|P'/P|\le\sum_j\frac{q_j^2}{\sqrt{1+q_j^2}},
 \qquad
 \left(\sum_j\frac{q_j^2}{\sqrt{1+q_j^2}}\right)^2
 \le\sum_j q_j^2+2\sum_{i<j}q_i^2q_j^2\le2(R^2-1).
\]
The diagonal estimate uses $q_j^4/(1+q_j^2)\le q_j^2$. Consequently $|\Delta|=|G_+-G_-|\lesssim |Z|/\eta$. For a complementary bound, the positive and negative sums in $\sum_j(u-\zeta_j)^{-1}=0$ balance. The roots on the left are at $0,c$, hence $\sum d_j^{-1}=O(m)$. With $Q_0=\sum d_j^{-2}=O(m^2)$, use $|P'/P|\le\eta Q_0$ and $R^2-1\ge\eta^2 Q_0$. We obtain
\[
 |\Delta|\lesssim\min(m\sqrt\eta,\eta^{-1/2})\quad(0<\eta\le1).
\]
For $\eta\ge1$ use $|P'/P|\lesssim m/\eta$ and $R\ge(1+\eta^2/u^2)^{(m+3)/2}$ to get an integrable tail of uniformly bounded mass. Thus $\int|\Delta|\,\dd y=O(1)$ and $\int|\Delta|\,\dd y/|y|=O(\sqrt m)$ by splitting at $1/m$.

For fixed $m$ the subtracted functions vanish at infinity and stay bounded at $u$. The outer arcs and an indentation at $u$ therefore disappear from the Cauchy formula. With the vertical line oriented upwards, for $\Re z>u$ this gives
\[
 E_m(z)=\frac1{2\pi i}\int_{u-i\infty}^{u+i\infty}
 \frac{G_-(w)-G_+(w)}{w-z}\,\dd w .
\]
Taking $z\downarrow u$ on the real line by dominated convergence and using $G_+(u)=0$ proves the asserted endpoint estimate. For every fixed $j\ge0$,
\[
 |E_m^{(j)}(z)|\le C_j (x-u)^{-1-j},
 \qquad |z-x|\le(x-u)/2,\quad u<x\le1 .
\]

This follows by differentiating the kernel at distance at least $(x-u)/2$. The boundary value at $u$ uses the separate integrable majorant above. At 1, Cauchy bounds for $D_m/m$ and its positive central lower bound make the inverse disk there independent of $m$.

\subsection{Inversion at the right endpoint}

Near 1 the function $D_m(z)=(\mathcal B_m+E_m)(1-z)/\sqrt{1-u-z}$ is holomorphic on a fixed disk and $O(m)$, with $D_m(0)\asymp m$ by P3. Set $B=m^2(1-b)$. Integration from 1 gives
\[
 I(t)=\frac{2D_m(0)}{\pi}\sqrt z\,H_m(z),\quad z=(t+B)/m^2,\quad
 H_m(z)=\int_0^1 D_m(zv^2)/D_m(0)\,\dd v .
\]
Here $I$ is integer at the alternating sites. The maps $zH_m(z)^2=z+O(z^2)$ have uniformly bounded holomorphic inverses $G_m(w)=w+O(w^2)$ on a fixed disk, by shrinking until the derivative is within $1/2$ of 1 and applying Rouch\'e's theorem.
Write $c_m=2D_m(0)/(\pi m)$, so $I(t)=c_m\sqrt{t+B}\,H_m((t+B)/m^2)$. The phase is measured from 1 in units of $\pi$. In particular $\pi V(t)=1/I'(t)$ is comparable to $\sqrt{t+B}$ near the right endpoint.

Write $\ell=\log m$, $w(t)=\lambda_m t/(m\ell)$, $P=\max(p_2,p_3)$.
For even $m\ge300$, P3 Section 15 gives two opposite changes above $s$. Their larger scaled distance is bounded by
\[
 t_v+m\log(784m^{39})/2.64+5m\ell
 =(435/22)m\ell+O(m)<20m\ell
\]
eventually, since $t_v=O(1)$ by P3 Section 18. Thus $U\le20m\ell$. For $x=b-t/m^2>u$ use
\[
 A_{12}(x)=x^{m+2}(x-c)^m(x-u)^2R(x),\quad
 A_*(t)=A_{12}(x)/A_{12}(v),\quad L(t)=t(t+B)A_*(t).
\]
Here $v$ precedes $b$ and $\lambda_m=(\log A_{12})'(1)/m\asymp1$. At all discrete sites take $L(t_i)=t_v(t_v+B)L_i/L_v$ with $L_i=\kappa_i/|d_i|$. The residual formula gives the displayed interpolation above $u$ only. No phase inversion at an exceptional site is required.
The P3 bound from the proof of (17a) in Section 21 $(\log J)'(1)=O(\sqrt m\,\ell)$ with
$J\propto x^{m+1}(x-c)^{m-2}/R(x)$ gives, by subtraction of logarithmic derivatives, $2(\log R)'(1)/m=\lambda_m+o(1)$. Indeed the difference $(\log A_{12})'-2(\log R)'$ equals $(\log J)'+1/x+2/(x-c)+2/(x-u)$. Logarithmic second derivatives are $O(m)$ near 1 by root separation. On complex $t$ disks of radius $O(m\ell)$ the same remainders hold after factoring off the square root. Cauchy estimates give the scaled derivatives, and integrating the inverse derivative gives, by subtraction of logarithmic derivatives, relative estimates for short differences. Taylor expansion and the phase formula give, for $t=O(m\ell)$,

\[
 L(t)=t(t+B)e^{-\lambda_m(t-t_v)/m+O(\log^2 m/m)},\quad
 I(t)=c_m\sqrt{t+B}\,(1+O(m^{-1/2}\log^2m)).
\]
Here $B,c_m\asymp1$ and $t_v=O(1)$. In this range $L(t)$ uses the common normalization given above. We pass to $\lambda_m\to\lambda>0$.

\sect{Amplitude and the separation of cases}\label{rows}

We detail the reduction to P3, Sections 18--21, to distinguish the use of the row estimates from the small-$U$ hypothesis of the separation theorem there. Use the signed displacements $y_i=d_i h_i/N$, the row changes $r_i=y_i\phi(t_i)$ and the original and added column weights $Q_j^0,q'_j$ of P3. The function $\phi$ is the cubic in P3 Section 21, with bounded derivative and $|\phi(t)|\lesssim t$ on the sites. We use
\[
 |q'_j|\lesssim t_jY_j,\qquad Y_j=|y_j|L_j/L_v,\qquad
 \sum Y_j\lesssim m,\qquad \sum Q_j^0\lesssim m^{5/2}.
\]
With $x_j=b-t_j/m^2$ and $\beta-X_j=(b-x_j)/c$, the formula for $q_j$ preceding P3 (4) gives
\[
 |q'_j|=m^2q_j|h_j|/\kappa_v=2t_jY_j/(c|Hg(\beta)|).
\]
This identity needs no isolation of the fourth site. Likewise $\phi(t)=(t+B)(b-c-t/m^2)(b-u-t/m^2)$ follows by scaling $w_i$.

\paragraph{Uniform bounds before splitting the support.}
An ordinary site excludes $a_1,s$. Write $z=z^{\rm mid}$. At an ordinary site $x_j>u$ one has $z_j=1$. The residual formulas of P3 Sections 14 and 18 give
\[
 \frac{|d_j|}{N}=\frac{x_jt_v}{vt_j}
 \left(\frac{R(x_j)}{R(v)}\right)^2
 \lesssim t_j^{-1} e^{-2.64(t_j-t_v)/m},
\]
since $(\log R)'\ge1.32m$ and $t_v\asymp1$. Set $Z_j=\kappa_j z_j/\kappa_v$.
Multiplying by $L_j/L_v\lesssim t_j^2 e^{-2(t_j-t_v)/m}$ from the proof of P3 (10) yields
$Z_j\lesssim t_j e^{-2t_j/m}\lesssim m$.
At $a_1,s$, $Z_j\le m^5 L_j/L_v$ by $D(z)\le m^5N$, hence $Z_j$ is smaller than every inverse power by (10). Since $Y_j=\kappa_j|h_j|/\kappa_v$, positivity and baseline preservation give
\[
 \sum Y_j=2\sum_{h_j<0}Y_j\le 2\sum_{h_j<0}Z_j\lesssim m
\]
with at most four decreases. Spacing (6) gives $O(\sqrt H)$ sites on $H\le t<2H$. Summing dyadically thus gives $\sum Z_j/t_j\lesssim\sqrt m$ and $\sum Q_j^0\lesssim m^{5/2}$ since $Q_j^0=2t_jZ_j/(c|Hg(\beta)|)$.

Choose an ordinary decreasing index $d$ by P3 Section 15. Then $|y_d|\lesssim1/t_d$. For any other changed index $i$, cancellation of the shared factor in the interpolation formula gives
\[
 |y_i|=|y_d|\prod_{k\ne i,d}^{\rm changed}
 \frac{|t_d-t_k|}{|t_i-t_k|}
 \lesssim \frac1{t_d}\left(1+\frac{t_i+t_d}{\sqrt{t_i}}\right)^2
 \lesssim \frac{t_i}{t_d}+\frac{t_d}{t_i}\lesssim m^2 .
\]
Here both denominators obey (6), and $1/7\le t_j\le m^2$. Thus every changed row is $O(m^4)$, without restrictions on the last gap.

\paragraph{Exact linear coefficient after fixing the moments.}
Use $a=u/c$ for the symbol $U$ of P3 Section 2, and put $X=X_j$. The coefficient $\ell^b$ uses $\tau_b$ of P3 Section 14. To avoid confusing the displacement with the cardinal factor, denote the latter by $\widehat h_j$. Directly from the definitions,
\[
 \frac{\lambda_j}{\kappa_j}=\frac{2}{\widehat h_j V_j R_0(X)}
 =\frac{2(\beta-X)(X-a)}{Hg(\beta)(X-1)},\quad
 \tau_b=-\frac{Hg(\beta)}{r(\beta-a)^2}.
\]
Indeed $R_0/g=(X-1)/(X-a)$ and $H_*=-g/(X-a)$.
Using $E_j=r(a-1)\lambda_j/(X-a)$ and retaining both signs gives
\begin{align*}
 \frac{\ell^b_j}{\kappa_j}
 &=-\frac{2(\beta-1)(X-a)}{(\beta-a)(X-1)}
 \left(\frac1{\beta-1}-\frac1{\beta-a}-\frac1{\beta-X}\right)
 +\frac{2(a-1)(\beta-X)}{(\beta-a)^2(X-1)}\\
 &=\frac{2}{\beta-X}=\frac{2cm^2}{t_j}>0 .
\end{align*}
In the common quadratic unit, the entire linear term therefore satisfies
\[
 0<\frac{c^2m^2\ell^b(z+h)}{N\kappa_v}
 \le \frac{2c^3m^4}{N}\sum_j\frac{Z_j+Y_j}{t_j}
 \lesssim m^5/N\le m^{-27},
\]
using $N\ge m^{32}$ from P3 Section 14. The same bound in absolute value holds for the variation alone. This calculation concerns $\ell^b$, not the original coefficient with $\tau$.

\paragraph{Quadratic response.}

The three moments are unchanged, as required for the substitution in P3 (4). In P3 (4) take the positive unit $c^{-2}N\kappa_v/m^2$. Write $R_i^0=m^2 w_i z_i/N$. In these units the quadratic at $z+h$ is exactly
\[
 \sum_j(Q_j^0+q'_j)\sum_i R_i^0 H_{ij}
 +\sum_{i\ {\rm changed}} r_i \sum_j H_{ij}(Q_j^0+q'_j).
\]
Here $H_{ij}=1/(t_j-t_i)$ off the diagonal and $H_{ii}=D_i^*/m^2$. The new column weights are positive.
\paragraph{Negative contribution after deleting columns.}
We give the argument of P3 Section 20 in these units, retaining the dependence on the number of deleted columns. Write $j$ for the unit coordinate of a site in denominators such as $s-j$. Define
\[
 C_j^*=w_j D_j^*+\sum_{i\ne j}\frac{w_i}{i-j},
 \qquad W_s=\frac{w_s(z_s-1)}{N}.
\]
For $j>s$ the unit column satisfies $C_j^*<0$ by P3 Section 14, following (5). Since only $s$ differs from one in $z$, the original row response is
\[
 B_j^0:=\sum_i R_i^0 H_{ij}=\frac{C_j^*}{N}+\frac{W_s}{s-j}.
\]
Indeed $t_j-t_i=m^2(i-j)$ and the diagonal uses $D_j^*/m^2$. This formula keeps the original rows fixed even when a column changes.

To bound $W_s$, put $F_0(X)=X^2(X-1)$ and use the moment functional $\mathcal D$ of P3 Section 1 at the all-ones vector. Its site terms above $u$ are $d_iX_i(X_i-1)$. Their signs alternate, ending negative at $v$, and their magnitudes increase by the residual formula for $|d_i|$ and $R'/R>0$. With $v_-$ the preceding site, the ratio of the last two magnitudes (smaller over larger) is at most
\[
 \frac{b-v}{b-v_-}=\frac{t_v}{t_v+(t_{v_-}-t_v)}\le1-\delta
\]
for some fixed $\delta>0$ by (6) and $t_v\asymp1$. Pairing from the right leaves at most one unpaired negative term. The last magnitude is $NX_v(X_v-1)\gtrsim N$. The site $a_1$ contributes $o(N)$ by P3 Section 5. The endpoint term
$H[(g'/g)(\beta)F_0(\beta)-F_0'(\beta)]$ is $O(m^5)=o(N)$ by the inverse gaps, $H\le m^3$ and $N\ge m^{32}$. Thus $-\mathcal D_{\mathbf 1}(F_0)\gtrsim N$.

The slope in the $s$ coordinate is $d_sX_s(X_s-1)>0$. Since $z_s-1=(\delta_F+\delta_H)/2$ with $\delta_H>0$, the zero $\delta_F$ of this affine functional gives
\[
 W_s\ge\frac{-\mathcal D_{\mathbf 1}(F_0)}{2N}
 \frac{(s-c)(1-s)(s-u)}{X_s(X_s-1)}
 \gtrsim s-u\ge a_4^{\rm site}-u\gtrsim m^{-2/3}.
\]
Here the fraction equals $c^2(1-s)(s-u)/s$, and $c>0.12$, $s<0.64$. The last step is Lemma~\ref{radial60}, whose proof uses only the alternating polynomial and its geometry. In particular $B_j^0\le-W_s$ for every $j>s$.

Let $\mathcal B=\{j:m\le t_j\le2m\}$. These sites are above $s$ for large $m$. By Section~\ref{phase}, consecutive sites give successive integers and
\[
 |\mathcal B|=I(2m)-I(m)+O(1)
 =c_m(\sqrt2-1)\sqrt m+O(1).
\]
Indeed $H_m(z)=1+O(z)$ on this interval in the phase formula. Here $Q_j^0\asymp m^2$ by P3 Section 18. If $\mathcal J$ denotes the changed columns, then for absolute constants $c_0,c_1>0$,
\[
 \sum_{j>s}(Q_j^0+q'_j)B_j^0
 \le -c_0 m^2 W_s\,|\mathcal B\setminus\mathcal J|
 \le -c_1 m^{11/6}.
\]
For the last inequality use $|\mathcal J|\le4$, so $|\mathcal B\setminus\mathcal J|\gtrsim\sqrt m$. The discarded columns above $s$ have positive new weights and negative response. The same deletion argument for this sum works for $o(\sqrt m)$ changed columns with positive new weights. It makes no assertion about the changed rows in that generality.

The three early weights, even modified, are smaller than every inverse power by P3 (10) and $|y_i|\lesssim m^2$. The original absolute row mass is at most $m^7$, and $H=O(m)$ entrywise. The constant term is negative.

For the second sum let $t=t_i$. The off-diagonal absolute row cost for original columns is at most
\[
 2\sum_{t_j>2t} Q_j^0/t_j+
 C\min(t^2,m^2)\ell/\sqrt t\lesssim m^{3/2}\ell .
\]
Use P3 (6), (10) and dyadic summation. The spacing proof of (6) uses only angular separation and $a_1\ge c/4$, not the restriction on the changed sites in that section. Near the right endpoint the diagonal costs $O((1/t+1/m)\min(t^2,m^2))$. Elsewhere $t\gtrsim m^2$ and (10) absorbs the crude $O(m)$ kernel. For changed columns $t_j\le40m\ell$, spacing gives $O(m\sqrt{t_j})$ off the diagonal and $O(m+t_j)$ on it. For the next bound it is essential to retain the exponential in the proof of P3 (10). Above $u$, both $Q_j^0$ and $L_j/L_v$ are bounded by $Ct_j^2\exp[-2(t_j-t_v)/m]$. Thus the exponential is $O(m^{-40})$ for $t_j>20m\ell$. The fixed-power envelope in (10) alone would give only inverse logarithms at this threshold. Beyond $20m\ell$, each ordinary column satisfies
\[
 Q_j^0+|q'_j|\lesssim (t_j^2+m^2 t_j^3)m^{-40}.
\]
At $a_1,s$ one has $t_j\asymp m^2$, so (10) itself suffices with an arbitrarily large fixed exponent. This tail stays negligible even after multiplication by $O(m^4)$ changed rows and summation over $O(m)$ columns. Thus the second sum costs $O(Pm^{3/2}\ell)$, proving $P\gtrsim m^{1/3}/\ell$.
If $T>40m\log m$ and $U\le T/2$, put $M=\max(1,p_2)$. The first two rows cost $M m^{3/2+o(1)}$ at most. At $t_j<T/2$ the last two rows together have response $O(M/T)$. Indeed for $S\ge2T$ interpolation gives $p_3+p_4=O(M)$. Otherwise $(p_3+p_4)D=O(MT)$ and $|r_3+r_4|=O(M)$, since $y_4/y_3=-1+O(D/T)$. Subtract the kernels using their difference $O(D/T^2)$. The columns here have total absolute weight $O(m^{5/2}+mU)$, while beyond $T/2$ the factor $e^{-2t/m}\le m^{-40}$ absorbs the polynomial costs above. This gives $M m^{3/2+o(1)}$ again and proves $p_2\ge m^{1/3-o(1)}$.

\subsection{The high range}

For an ordinary decrease above $u$, positivity and $|d_i|\propto iR(i)^2/(b-i)$ give $p_j\lesssim e^{-2.64t_j/m}$ by P3 Section 14, and $p_j\le m^{-w(t_j)+o(1)}$ for $t_j=O(m\ell)$. Beyond $20m\ell$ even the crude interpolation loss $O(m^2)$ in $y$ and $O(m^2)$ in $t$ contradicts Section~\ref{rows}. 
The exceptional sites have negligible baseline weights by P3 (10).
Take $W\ge1/5$. If $T>40m\ell$, the preceding row estimate forces $p_2\ge m^{1/3-o(1)}$, excluding a second-site decrease. Otherwise
\[
 p_3/p_2=(T/U)\frac{g}{T-p}(1+A/D).
\]
This and its reciprocal are at most $m^{1/2+o(1)}$ by spacing. A decrease at 2 or 3 would force $P\le m^{1/2-1/5+o(1)}$, impossible.

If 4 is an ordinary decrease, $S\le20m\ell$. For $g\asymp U$ both ratios
\[
 a_2/a_4=(S-p)D/(gA),\qquad
 a_3/a_4=(S-p)(S-U)/((T-p)A)
\]
are at most $m^{1/2+o(1)}$, giving the same contradiction. For $g=o(U)$ they are at most $m^{1+o(1)}$, so $P\ge m^{1/3-o(1)}$ implies $w(S)\le2/3+o(1)$. All positions now have $w\ge1/5-o(1)$. Every decrease has $Y_j\le m^{1-2/5+o(1)}$, while $Y_i\ge p_i m^{1-2/3-o(1)}$ throughout. Balance would give $P\le m^{2/3-2/5+o(1)}$, again impossible.

The first site is therefore the only ordinary decrease. If $g=o(U)$ then $L(p)/L(U)=m^{o(1)}$. Divide balance by $|y_1|$ before dropping exceptional tails. This gives $a_2\le m^{o(1)}$, hence $p_2\le m^{-1/5+o(1)}$, impossible by either case above. Thus $g\asymp U$.

\subsection{A signed estimate in the high range}\label{signed}

Continue with $W>1/5$. Put $\Pi(t)=\prod_{i=1}^4(t-t_i)$ and $C=y_1\Pi'(p)$. For each column at $z$ let $R(z)$ be the sum of the four changed rows against its kernel, before multiplication by its new column weight. By the partial fractions of P3 (15),
\[
 R(z)=\frac{C\phi(z)}{\Pi(z)}\quad(z\notin\{p,U,T,S\}),\qquad
 \phi(z)=(z+B)(b-c-z/m^2)(b-u-z/m^2).
\]
At a changed column the constant term of this fraction, plus the diagonal, gives
\[
 R(t_i)=y_i\phi'(t_i)+r_i\left(H_{ii}-\sum_{l\ne i}\frac1{t_i-t_l}\right).
\]
This follows by subtracting $r_i/(z-t_i)$ and taking the limit. We only need columns $z\le20m\ell$ by the tail bounds above. Their $\phi(z)$ is positive and comparable to $z$. On $p<z<U$ the sign of $R(z)$ is that of $y_1$.

Write $p=m^{\beta+o(1)}$, $0\le\beta\le1$, and let
\[
 J_*=\max_{2\le i\le4,\ t_i\le 21m\ell}
 p_i\left(m^{-1}+\sum_{l\ne i}|t_i-t_l|^{-1}\right).
\]
This set contains $U$. We claim
\begin{equation}\label{signedcost}
 m^{11/6}\lesssim m^{o(1)}
 \left(m^{3/2}+{\bf1}_{y_1>0}m^{5/2}/p+mpJ_*\right).
\end{equation}
Here and below $m^{o(1)}$ absorbs logarithmic factors. Balance and $p_1=O(1)$ give $\sum Y_i\lesssim p$ since $Y_1\lesssim p$ and exceptional tails are negligible. For each retained $i\ge2$ we have $p_i t_i A_*(t_i)\lesssim p$. Also $L(U)\lesssim L(p)$ since $a_2\ge1$, so $A_*(U)\lesssim (p/U)^2$. All comparisons absorb the fixed normalization at $v$.

First sum over unchanged columns. If $|z-t_i|\ge m$ for every $i$, then
\[
 |R(z)|\lesssim \frac{z}{p|z-p|}
 \prod_{i=2}^4\frac{t_i-p}{|z-t_i|}\lesssim m^{o(1)}/p,
\]
since each ratio is at most $1+|z-p|/m$. A similar bound holds if the closest site is $p$ and $z>2p$, since then each ratio is at most two. The total original mass is $O(m^{5/2})$. For $z<p$ in the first estimate we have $p\ge m$, and for $z\ge U$ in either estimate the column mass is at most $m^{5/2+o(1)}(p/U)^2$ by monotonicity of $A_*$ and spacing. Thus only the interval $(p,U)$ needs the second term of \eqref{signedcost}. If $p$ is closest and $z\le2p$, then $|R(z)|\lesssim1/|z-p|$. The original column estimate of Section~\ref{rows} suffices.

In the remaining case the closest site $t_i$ is at distance less than $m$ with $i\ge2$. Each other factor satisfies $|t_i-t_l|\le2|z-t_l|$, so $|R(z)|\lesssim p_i/|z-t_i|$. Since $t_i\asymp m\ell$, the column weights are $O(t_i^2 A_*(t_i))$ by local comparison. Spacing and harmonic summation give a cost at most
\[
 m^{o(1)}p_i t_i^{3/2}A_*(t_i)\lesssim m^{1/2+o(1)}p.
\]
At a changed column the original weight alone costs at most this same bound for $i\ge2$, by the constant term formula and spacing. At $p$ it costs $O(p^2(1/p+1/m))$ since $g\asymp U$. Finally the added column at $p$ costs $O(p^2(1/p+1/m))$ as well, and the other added columns cost at most $m^{1+o(1)}pJ_*$ by their total mass. Comparing with the unchanged negative band proves \eqref{signedcost}.

\paragraph{Two alternatives.}
We may pass to fixed signs and limiting exponents. Unless $y_1>0$ and $\beta\le2/3$, the last term of \eqref{signedcost} must have exponent at least $11/6$. In the former sign case $y_1>0$ forces the first original index to be even, since $h_1<0$ and $\operatorname{sgn}d_i=-\sigma_i$. The alternating moment vector then forces even and odd indices at $U,T$ respectively whenever both increase.

\subsection{The low range and the last interaction}

\paragraph{Now take $W\le1/5$.}
For $U\le m/20$, P3 Section 21, (16) and its proof give increases at 3 and 4, $T\asymp m\ell$, $S<2T$, $U\gtrsim m^{5/6}/\ell$ and $n^2\lesssim U\ell/m^{5/6}$. Hence $D\asymp n\sqrt T=o(m)$.

For $U\ge m/20$, $Y_2\lesssim m$ implies $p_2\le m^{W+o(1)}$. Section~\ref{rows} rules out $T>40m\ell$. Thus $p_3\ge m^{1/3-o(1)}$ and $Y_3\lesssim m$ gives $w(T)\ge1/3-o(1)$. In particular $A\asymp T\asymp m\ell$. Since $Tg\le U(T-p)$, the interpolation ratio above gives
\[
 m^{2/15-o(1)}\le p_3/p_2\le 1+A/D,\qquad D\le m^{13/15+o(1)}.
\]
Now $p_4/p_3=(S/T)(T-p)A/((S-p)(S-U))\to1$. Neither of these two ordinary sites can decrease.

\subsection{A signed estimate for the whole low range}\label{lowpair}
\begin{proposition}[Separation in the low range]\label{lowseparation}
For feasible supports with $W\le1/5$ and sufficiently large even $m$,
\begin{equation}\label{pairedcost}
 \frac{g}{n^2}\gtrsim \frac{m^{5/6}}{\ell},\qquad
 n\lesssim m^{1/12}\ell .
\end{equation}
The last two original indices are odd and even respectively. Both reciprocals increase.
\end{proposition}
\begin{proof}
For $U\le m/20$ use P3 (16), since $H_0\le1$. In the rest of this proof take $U>m/20$. We do not use the hypothesis $U\le T/20$ of the estimates following P3 (14). Section~\ref{rows} up to the initial low-range reduction gives
\[
 T\asymp m\ell,\quad T\le40m\ell,\quad A\asymp T,\quad
 D\le m^{13/15+o(1)},\quad p_1\le p_2\le m^{1/5+o(1)} .
\]
Both last sites increase and are ordinary. We allow $p_2$ to grow as fast as $m^{1/5+o(1)}$. Direct interpolation gives
\begin{equation}\label{farrows}
 \frac{p_3}{p_2}=\frac{Tg}{U(T-p)}\frac{A+D}{D},\qquad
 P_fD\lesssim p_2(g/U)T,\qquad P_f\le m^{7/10+o(1)} .
\end{equation}
Here $P_f=p_3+p_4$, $p_4\le p_3$ and $D\gtrsim\sqrt T$ by P3 (6).

\paragraph{Original columns near the last pair.}
For $t_j\ge T-m$, we need $Q_j^0\lesssim T^2A_*(T)$. P3 Section 21 uses $T<5m\ell$ here, whereas we only know $T\le40m\ell$. For ordinary columns use $Q_j^0\lesssim t_j^2 A_*(t_j)$ and $(\log A_*)'\le-2/m$ as there. The product decreases for $t_j\ge T-m>m$, and $A_*(T-m)/A_*(T)\le e^{10}$ by the local derivative bound. For the two exceptional columns P3 (10) beats every inverse power, while $A_*(T)\ge m^{-400+o(1)}$ by the same local bound. Spacing and the diagonal bound give total cost
\[
 O(P_f T^{3/2}A_*(T)\ell)\lesssim Y_3\sqrt T\,\ell\le m^{3/2+o(1)}.
\]

\paragraph{Terms outside the last pair.}
Use the positive unit and the decomposition of Section~\ref{rows}. The preceding band argument gives an upper bound $-c m^{11/6}$ from unchanged band columns, for some $c>0$. The remaining original response on positive new columns above the midpoint is negative, with the early and linear errors negligible as there. The following are absolute upper exponents for the changed rows, with subpower factors suppressed.
\begin{center}\small
\begin{tabular}{@{}lr@{}}
\toprule
Contribution & Exponent\\
\midrule
Rows 1,2 on original columns & $3/2+1/5$\\
Rows 3,4 on original columns below $T-m$ & $1/2+6/5$\\
Rows 3,4 on remaining original columns & $3/2$\\
Added columns across groups & $7/10+2-1$\\
Added columns within the first pair, off diagonal & $1/5+2-1/2$\\
All added diagonal terms & $7/10+1$\\
\bottomrule
\end{tabular}
\end{center}
Indeed the first row uses the original column sum in Section~\ref{rows} per unit row magnitude. For the second, $y_4/y_3=-(T-p)(T-U)/((S-p)(S-U))=-1+O(D/T)$. Hence $|r_3+r_4|\lesssim P_fD/T$ by the derivative bound on $\phi$. For $t_j<T-m$ the two denominators have absolute value at least $m$, so
\[
 |r_3H_{3j}+r_4H_{4j}|\lesssim P_fD/(Tm)+P_fD/m^2.
\]
Summing against mass $O(m^{5/2})$ costs $O(m^{1/2}P_fD)$. The third uses the estimate $O(Y_3\sqrt T\,\ell)$ proved just above for the remaining original columns. The two off-diagonal estimates use $\sum |q'_i|\lesssim S\sum Y_i\lesssim Sm$, with separations at least $A$ and $g\gtrsim\sqrt U$, respectively. For the diagonal use $|H_{ii}q'_i|\lesssim(1+t_i/m)Y_i$ before multiplying by the row magnitude. All six exponents are at most $17/10<11/6$.

\paragraph{Sign and mass of the remaining pair.}
Since $F(f)=0$ and the constant term is negative, the remaining term must satisfy
\begin{equation}\label{signedpair}
 m^{11/6}\lesssim J_{34}:=\frac{r_3q'_4-r_4q'_3}{D}
 \lesssim \frac{P_f T(Y_3+Y_4)}{D}.
\end{equation}
In fact $H_{34}=1/D$ and $H_{43}=-1/D$. The column increments are positive since the P3 Section 14 weights $q_i$ are positive and both reciprocals increase. The rows have opposite signs and $\phi(T),\phi(S)>0$, so $y_3>0$ and $y_4<0$. As $\operatorname{sgn}d_i=-\sigma_i$, the asserted parities follow. Using $D\asymp n\sqrt T$ in \eqref{farrows} and \eqref{signedpair} yields
\begin{equation}\label{massgap}
 m^{11/6} n^2\lesssim T\,\frac{g}{U}\,p_2(Y_3+Y_4).
\end{equation}

We claim $p_2(Y_3+Y_4)\lesssim U$. If the second site decreases, positivity gives $p_2=O(1)$, and $\sum Y_i\lesssim m\lesssim U$. Otherwise only the first site decreases. Then $p_1=O(1)$, $a_2=O(1)$ since $A\asymp T$, and $p_2=(U/p)a_2p_1$. Balance gives $Y_3+Y_4\le Y_1\lesssim p$ by $L(p)\lesssim p^2$. This proves the claim without a lower bound on $p/U$. Substitution gives the first assertion of \eqref{pairedcost}, and the second follows from $g\le U\lesssim m\ell$.
\end{proof}

\sect{The short pair}\label{short}

Assume $W\le1/5$. Apply Proposition~\ref{lowseparation} throughout, including when only the first site decreases and $p\le U/2$. Then $T\asymp m\ell$, $U/T$ stays away from one, and the last two sites increase. We have $n\le m^{1/12+o(1)}$ and $D\asymp n\sqrt T$ by integrating the inverse phase derivative, so $D/m\le m^{-5/12+o(1)}$. We split $U$ dyadically and $T$ into intervals of length $m$. The bounded and divergent alternatives for $U/m$ are exhaustive along subsequences.

\paragraph{Scope of the input estimates.}
In P3 Section 12 the weight $A(x)(b-x)(1-x)$ is exactly
$m^{-4} A_{12}(v)L(t)$ for $x=b-t/m^2$ above $u$. Here $v$ denotes the reference site. All four positions are in this region eventually. The continuous ratios below interpolate these positive magnitudes, with fixed signs only at the samples. In P3 (16), valid including $U=m/20$, one has $gH_0\le U$ and the original index gap equals $n$ since each intervening phase step has size $\pi$. For $U>m/20$ the short gap estimate comes from Section~\ref{rows}, independently of (16). P3 (17a) is stated through $10m\ell$ only. For any fixed $M$, on $|t|\le M m\ell$ the factor $H_m$ in Section~\ref{phase} equals $1+O_M(\ell/m)$ by its fixed disk bound. The residual root disk of P3 Section 14 gives $(\log A_*)''=O_M(m^{-3})$ there by the chain rule. These are the extensions used below, with no complex continuation of an absolute value.

\subsection{Small first position and divergent second scale}

Put $a=U/m\to\infty$. First take $p\le m/a$, and fix $U,n$ and the signs. Split $T$ into intervals of length $m$. At a sample center $T_0$ put
\[
 t_0=T_0/m,\quad \tau=T/m,\quad q_m=a/t_0,\quad
 z=\pi V(T_0)(I(T)-I(T_0))/m .
\]
The ratio $q_m$ may tend to zero. After taking a subsequence let $q_m\to q<1$. The phase expansion gives
$\tau=t_0(1+z/(2t_0))^2+O(m^{-c_0})$
on fixed local intervals for some $c_0>0$, including three derivatives. Set
\[
 e=\exp[-\lambda_m(U+B)/(4m)],\quad
 x=\sqrt{\frac{p+B}{U+B}},\quad
 X=\frac{I(p)}{c_m\sqrt{U+B}\,e},\qquad r=\frac{L(p)}{a_2L(U)} .
\]
Use one box for $x/e\le1$ and dyadic boxes above one. Since $W\le1/5$, $e\ge m^{-1/20-o(1)}$. Dividing \eqref{bal} by $a_2L(U)(1-x^2)$ gives
\[
 \mathcal E=\frac{\epsilon_2+\epsilon_1r}{1-x^2},\qquad
 \mathcal E=\frac{a_3L(T)+a_4L(S)}{a_2 L(U)(1-x^2)} .
\]
Write $C=2(U+B)L(T_0)/(n\pi V(T_0)L(U))$. For bounded $X$,
\[
 \mathcal E/C\longrightarrow (1-q)e^{-\lambda z},
 \qquad r\longrightarrow X^4(1-q)^2
\]
with local smooth convergence. To see the normalization, cancellation of the factors in $a_2$ gives the exact formula
\[
 \mathcal E=\frac{U+B}{D L(U)}
 \left(\frac{S-U}{T-p} L(T)+\frac{T-U}{S-p} L(S)\right).
\]
Both rational factors tend to $1-q$ on this chart. Moreover, $a e^2\to0$, $p/m=O(a e^2)$, and $D/m$ is polynomially small. For $C$ tending to a positive finite limit the graph for $z$ is a constant minus $\lambda^{-1}$ times the logarithm of a nonconstant quartic, locally on its positive set. Its second derivative cannot vanish identically. The case $C\to\infty$ is impossible for bounded $X$.

For $X_0\to\infty$ use $X/X_0$ near one. The bound $p/m\le1/a$ gives $r/X_0^4\to(1-q)^2(X/X_0)^4$ in these coordinates. Thus $\epsilon_1=1$, $C/X_0^4$ has a positive finite limit, and the limiting graph is a constant minus $4\lambda^{-1}\log(X/X_0)$.
Suppose $X$ is bounded and $C\to0$. The signs are opposite, $r\to1$ and $X\to(1-q)^{-1/2}$. Put $\sigma=\epsilon_2$. We retain the actual parameter $q_m$ in the derivative estimate. Let
\[
 v=1+z/(2t_0),\qquad b'=a/\tau,\qquad P_m(X)=p/U,\qquad
 R_m(X)=L(p)/L(U).
\]
Near the limiting root $P_m\to0$, $R_m\to X^4$ with all fixed derivatives. These limits also follow directly from $x=eX(1+O(m^{-1/2}\log^2m))$ and $a e^2\to0$.
Replacing $S$ by $T$ in the two ratios in $r$ gives
\[
 r=R_m(X)\left(\frac{1-b'}{1-P_m(X)b'}\right)^2+O(m^{-c_0}).
\]
Decrease $c_0>0$ if necessary. The error includes three local derivatives by the integrated phase estimate. In the leading expression one may use $b'=q_m/v^2$ up to the same precision.

Let $F_m(b')$ solve the displayed main term equal to one near $q$. The nonzero $X$ derivative gives $F_m\to F$, where $F(b')=(1-b')^{-1/2}$, in $C^3$ on a fixed neighborhood. The solution without the forcing term $C$ is therefore $F_m(q_m/v^2)$ up to polynomially small errors.

\subsection{The complementary gap}

Take $p>m/a$. Fix $p,n$ and the signs, and split $g=U-p$ dyadically. At a center $U_0$ write $g_0=U_0-p$, $v=g/m$ and $v_0=g_0/m$.

\paragraph{Bounded $v_0$.}
Then $p\sim U$ and
$\log(L(p)/(a_2 L(U)))=(\lambda_m+O(1/a))v$,
by integrating from $g=0$. In particular $\epsilon_1=1$.
Divide \eqref{bal} by $gL(p)$ and normalize at the center. The left side tends to $e^{-\lambda z}$. In fact, $a_3/g$ and $a_4/g$ have ratios to their center values tending to one, while the two weights have the common exponential limit after division by their center values. The right side is asymptotic in the local smooth coordinates to the center-normalized function
\[
 H_\pm(v)=(1\pm e^{-\lambda v})/v.
\]
The horizontal affine phase coordinate is $v_0+\pi V(U_0)(I(U)-I(U_0))/m$. Its inverse approaches the identity locally.
For $v_0\to0$ rescale the sum branch by $v_0$ to obtain a reciprocal function of $v/v_0$. For the difference branch keep the original scale. Before taking a limit, divide the exact difference by $v$ using the integral of its derivative from zero.
\paragraph{Unbounded $v_0$.}
Use $X=\pi V(U_0)(I(U)-I(U_0))/g_0$. The term $a_2L(U)/L(p)$ vanishes smoothly. For $g_0=o(U_0)$ its exponential decay absorbs powers of $v_0$. For $g_0\asymp U_0$, $U_0/p=O(a_0^2)$ with $a_0=U_0/m$ and the same conclusion follows. Hence $\epsilon_1=1$. Put $\gamma=\lim g_0/U_0$ and $\kappa=\lim g_0/(T_0-U_0)$. Phase inversion gives $(U-U_0)/g_0\to b(X)=X+\gamma X^2/4$. The normalized equation tends to
\[
 e^{-\lambda z}\frac{1+b(X)}{1-\kappa b(X)}=1.
\]

\subsection{Bounded second scale}

Suppose $U/m$ stays bounded. Fix $U,n$ and the signs and use Section~\ref{short} with $e$ replaced by 1 in $X$. Write $a=(U+B)/m\to a_0$, $\alpha=\lambda a_0$. We have $U\to\infty$ by Section~\ref{rows}. Uniformly with fixed derivatives,
\[
 X=x+o(1),\quad R_m=L(p)/L(U)\to R=x^4e^{\alpha(1-x^2)},
 \qquad r\to R,\qquad \mathcal E/C\to e^{-\lambda z}.
\]
Indeed the factors $g$ cancel before taking limits and $U/T\to0$. For two decreases split $1-x\asymp\delta$ dyadically. Multiply the equation by $\delta$ and use $(X(1)-X)/\delta$ as coordinate. For $\delta\to0$ the right side tends to $1/v$ with $v=(1-x)/\delta$. For opposite signs use $K=\sigma(1-r)/(1-x^2)$, $\sigma=\epsilon_2$, with removable endpoint. Two increases are impossible.

For a positive finite limit of the scaled $C$ the transverse derivative in $z$ is nonzero. Divergence of the scaled $C$ is impossible at samples.
Only opposite signs allow $C\to0$. A zero $x_*$ of $K_\infty=\sigma(1-R)/(1-x^2)$ is simple, interior for $\alpha>2$ by $R'/R=4/x-2\alpha x$, or at 1 for $\alpha=2$ by $1-R\sim(1-x^2)^2$. Solve instead for $X$.
Put $h=m/T$ and $K=\sigma(1-r)/(1-x^2)$.
Set $d=1-x^2$, $b_0=p/m$, $\Delta=D/m$. The exact factorization
\[
 a_2^{-1}=(1-ad h/(1-b_0h))
 (1-ad h/(1+(\Delta-b_0)h))
\]
shows why division by $d$ causes no loss at $x=1$. Setting $\Delta=0$ in this expression changes $K$ by $O(\Delta h^2)$ for real samples. The same estimate with the supremum of $|\Delta|$ holds on a fixed small complex neighborhood. Indeed $S-T$ is the integral of the inverse phase derivative over $n$ steps and its scaled supremum is $O(n\sqrt{m\ell}/m)$. The analytic phase expansion in Section~\ref{phase} gives $X=x+O(\ell/m)$ here, with the square root taken in $x$. The inverse map has uniformly bounded derivatives. All fixed derivatives on smaller disks therefore preserve the error beyond every fixed power of $m/T_0$.
In particular $K=\sigma(1-R_m)/(1-x^2)+2\sigma a R_m h+O(h^2)$ with analytic remainder for the comparison $S=T$ in $1/a_2$.

\paragraph{A finite-order test for cancellation.}
For fixed real $U,T,S$ in the bounded second scale vary $p$ continuously in $(0,U)$. This tests the unforced equation $r=1$ only. Put
\[
 M=U+B,\, c=M/U,\, \rho=M/(T-U),\, \rho'=M/(S-U),
 \, d=(U-p)/M,\, l(t)=\log A_*(t).
\]
Then $0<d<1/c$ and
\[
 \Psi(d)=-\frac{\log r}{d}
 =\frac{-\log(1-d)-\log(1-cd)+\log(1+\rho d)+\log(1+\rho'd)}{d}
 + M\int_0^1 l'(U-sMd)\,\dd s .
\]
This follows by factoring $L(p)/L(U)$ and $1/a_2$ before taking logarithms. The removable value and derivative bound are
\[
 \Psi(0)=1+c+\rho+\rho'+M l'(U),\qquad
 \Psi'(d)\ge \frac{1+c^2-\rho^2-(\rho')^2-M^2\sup_{[0,U]}|l''|}{2}.
\]
Indeed each $-\log(1-kd)/d$ has derivative at least $k^2/2$ for $k>0$, by integrating $s k^2/(1-skd)^2$ over $[0,1]$. The positive logarithms contribute at least minus half the corresponding squares. Thus $\Psi'\ge1-o(1)$ uniformly up to the open endpoint since $\rho,\rho'=O(1/\ell)$ and $M=O(m)$. As $d\uparrow1/c$ the function diverges to positive infinity. For all sufficiently large orders there is exactly one interior comparison root if $\Psi(0)<0$, and none otherwise. At equality only the removable quotient vanishes at $d=0$.

For $U\le m/20$, the local derivative bound $l'\ge-10/m$ from the residual bounds of P3 Section 14 gives $\Psi(0)\ge3/2-o(1)$. Hence $(1-r)/d\ge 1-e^{-1}$ eventually, using $0<d<1$ and concavity of $1-e^{-d}$. Thus the small-position case cannot enter the opposite-sign inverse branch. More generally $\Psi(0)\to2-\alpha$. Near $\alpha=2$, $c-1=O(1/m)$ and with $h=m/T$ one obtains
\[
 \Psi(0)=2-\lambda_m a+2ah+O(h^2+1/m).
\]
Indeed $Ml'(U)=-\lambda_m a+O(1/m)$ and $D/m=o(1)$. The positive correction matters at the limiting threshold. When $\Psi(0)\to0$ from below, the interior root satisfies $d_*=-\Psi(0)(1+o(1))$ by the derivative bound and $\Psi'(d)\to1$ as $d\to0$. This test does not assert existence of a lattice sample for the forced equation.

\paragraph{Regular branches.}
First exclude the two inverse cases with $C\to0$ in Section~\ref{short}. The graphs in the remaining cases converge holomorphically on small fixed disks in the stated affine coordinates. For divergent $U/m$, $a e^2\to0$ controls the exponent on bounded $X$ disks. On a disk in $X/X_0$ for large $X_0$, $p/m=O(1/a)$ still holds in modulus. In the gap chart with $v_0\to\infty$ choose the disk so $\Re(g/g_0)>1/2$. The ratio $a_2L(U)/L(p)$ is then bounded by a fixed polynomial in $1+v_0$ times $e^{-c v_0}$, using $U_0/p=O(1)$ if $g_0=o(U_0)$ and $O(a_0^2)$ otherwise. For bounded $v_0$ the divided difference extends analytically at zero. For bounded $U/m$ use the removable quotient above or the scaled sum at $x=1$. All short phase differences use the integral of the inverse derivative. The transverse derivative in $z$ is nonzero at regular limiting samples.

For divergent $U/m$ the limiting graph functions are logarithms of nonconstant rational functions or of $H_\pm$ up to affine changes. A zero or pole gives a nonzero logarithmic increment, including a nonzero imaginary zero of $1\pm e^{-\lambda v}$ for $H_\pm$. For bounded $U/m$ the remaining logarithm is of
\[
 J(x)=\frac{1\pm x^4 e^{\alpha(1-x^2)}}{1-x^2}
\]
up to a constant factor. For $\alpha=0$ use the rational argument. For $\alpha>0$ the meromorphic $J'/J$ cannot be rational. It is $O(1/x)$ along the positive real axis but asymptotic to $-2\alpha x$ along the imaginary axis.

Indeed if $\log J$ were algebraic, so would be its derivative by implicit differentiation of its minimal polynomial. A single-valued meromorphic algebraic function on the plane is rational. Its poles are confined to zeros of the leading coefficient, and the polynomial root bound gives polynomial growth outside a large disk. Subtract the principal parts and apply Cauchy estimates. Thus no regular limit lies in a polynomial zero set. Compactness of normalized coefficients and Lemma~\ref{samples} give bounded intersection counts in these charts.

\sect{A local count through cancellation}\label{cancel}

Assume $C\to0$ on one of the two bounded-$X$ inverse branches. In the divergent case $q$ may be any subsequential limit in $[0,1)$.
Set $L=t_0=T_0/m\asymp\log m$ locally, and $v=1+z/(2L)$. Keep $X$ as the affine phase coordinate of the first site. Define $X_m^0(v)$ by dropping only the forcing $\mathcal E$ from the divided equation
\[
 K_m(X,v)=\sigma(1-r)/(1-x^2)=\mathcal E,\qquad \sigma=\epsilon_2 .
\]
In particular we retain $S=S(T,n)$ in $r$. The comparison equation extends holomorphically to a fixed small disk about $v=1$. By Section~\ref{phase}, $T/m=Lv^2+O(m^{-c})$ there for some $c>0$, and $D/m=O(m^{-5/12+o(1)})$ by integration over the $n$ phase steps. These estimates concern positions alone. No bound on the forcing on this enlarged disk is needed. At $x=1$ use the removable quotient of Section~\ref{short}. The limiting root is simple, so the comparison root exists on a smaller fixed disk.

\paragraph{Divergent $U/m$.}
As in Section~\ref{short}, $X_m^0(v)=F_m(q_m/v^2)+O(m^{-c})$, decreasing $c$ as needed. In this approximation alone replacing $S$ by $T$ is harmless. The functions $F_m$ converge holomorphically near $q$ to $(1-b')^{-1/2}$ by the simple root and the weight estimates of Section~\ref{short}. Use
\[
 Y=(X-X_m^0(1))/s_m,\qquad s_m=q_m.
\]
Since $q_m\gtrsim1/L$, the comparison ordinate $Y_m^0$ converges locally holomorphically to
\[
 f_q(v)=\frac{(1-q/v^2)^{-1/2}-(1-q)^{-1/2}}q,\qquad
 f_0(v)=(v^{-2}-1)/2.
\]
At zero this follows by integrating $F_m'$ between the two arguments before dividing by $q_m$.

\paragraph{Bounded $U/m$.}
Here $a_0>0$. With $k=K_\infty'(x_*)\ne0$, the root derivative in $h=m/T$ with $S=T$ tends to $-2\sigma a_0/k$ by the reciprocal factorization. The true comparison root differs by $O(m^{-c})$. Taking $s_m=1/L$ gives limiting ordinate $(-2\sigma a_0/k)(v^{-2}-1)$, a nonzero multiple of $f_0$.

\paragraph{Return to fixed $z$ disks.}
Write $X_m(z)$ for the exact root. On a small fixed complex disk, the forcing divided by $C$ tends to $(1-q)e^{-\lambda z}$ for divergent $U/m$, or $e^{-\lambda z}$ for bounded $U/m$. The derivative of $K_m$ in $X$ at the comparison root tends to $-4\sigma\sqrt{1-q}$ or $k$, respectively. These limits follow at $v=1+z/(2L)$, uniformly on smaller disks. By simple-root inversion and subtraction of the two equations,
\[
 Y_m(z)=Y_m^0(v)+\beta_m B_m(z),\quad \beta_m=C/s_m,\quad
 B_m(z)=\frac{X_m(z)-X_m^0(v)}{C}\longrightarrow b e^{-\lambda z},
\]
where $b=-\sigma\sqrt{1-q}/4$ or $1/k$. The equality is exact. In particular there is no position approximation error divided by $C$, even when $C$ is much smaller than $s_m$.

The limit above will be used only after a joint normalization. In particular, the smallness of $C$ alone gives no lower bound for the value of a polynomial on the exact graph.
\sect{The low range with unrestricted degrees}\label{lowcomplete}
At cancellation a polynomial may vanish on the limiting comparison graph. We control the comparison and the exponential perturbation jointly.

\begin{proposition}[Low range]\label{combined}
For any fixed $\ep>0$ and all sufficiently large even $m$, $N_m(W\le1/5)\le m^{7/12+\ep}$.
\end{proposition}
\paragraph{Consequence for the forcing.}
For $U>m/20$ one also has $p_2^2 A_*(U)\lesssim1$. This follows immediately for a decrease at 2. Otherwise $L(p)\ge a_2 L(U)\ge L(U)$, so $U^2 A_*(U)\lesssim p^2$ and the preceding estimate for $p_2$ applies. At an actual sample in the notation of Section~\ref{short},
\[
 Y_3+Y_4=Y_2(1-x^2)\mathcal E,\qquad
 Y_2\asymp p_2 U A_*(U),\qquad 1-x^2=g/(U+B).
\]
Thus \eqref{massgap} gives the additional necessary condition
\begin{equation}\label{forcinggap}
 \mathcal E\gtrsim \frac{m^{11/6}n^2}{TU}\left(\frac{U}{g}\right)^2
 \gtrsim \frac{n^2}{m^{1/6}\ell^2}\left(\frac{U}{g}\right)^2 .
\end{equation}
This is a real sample estimate. The complex comparison below will use it only at the center.

\subsection{A local estimate for analytic families}
\begin{lemma}\label{jetfamily}
Let $F(w,\theta)$ be holomorphic near $(0,\theta_*)$ with finitely many complex parameters and write $F=\sum_{i\ge0} f_i(\theta)w^i$. On a smaller parameter neighborhood there are fixed $N,C,r>0$ such that
\[
 \sup_{|w|\le r}|F(w,\theta)|\le C\max_{i\le N}|f_i(\theta)|.
\]
\end{lemma}
\begin{proof}
Translate the parameter center to zero. In the ring of convergent parameter series let $I$ be the ideal generated by all $f_i$. The zero ideal is immediate. Order parameter monomials by increasing scalar product with a vector of positive rationally independent weights. Bounded weight sets are finite. The initial exponents of nonzero members of $I$ form an upward closed subset of the nonnegative integer lattice. It has finitely many minimal elements: any infinite sequence has a coordinatewise nondecreasing subsequence by successive extraction in each coordinate. For each minimal exponent $\alpha$ choose a member $g_\alpha$ with initial term $\theta^\alpha$. Each is a finite analytic combination of $f_i$ through some common $N$.

Write $g_\alpha=\sum_{k=0}^N b_{\alpha k}f_k$. For $0<t<1$ take the Banach algebra of series with finite norm
\[
 \|H\|_t=\sum_\nu |H_\nu|t^{\langle\omega,\nu\rangle}.
\]
Completeness follows by rescaling coefficients to ordinary $\ell^1$, and multiplication is bounded by convolution. Each member defines an analytic germ and evaluation on $|\theta_i|\le t^{\omega_i}$ has norm at most one. By joint absolute convergence choose $t,r$ small enough that $\sum_i\|f_i\|_t r^i<\infty$ and all the finitely many $b_{\alpha k}$ have finite norm. Decrease $t$ further until
\[
 \|g_\alpha-\theta^\alpha\|_t\le \tfrac12 t^{\langle\omega,\alpha\rangle}
\]
for every selected exponent. Indeed after division by the weight of the initial term every tail summand tends to zero and is dominated by its value at the original radius.

Assign each exponent in the initial exponent set to one minimal exponent below it. Let $Q_\alpha$ select the corresponding coefficients and shift their indices down by $\alpha$. Let $R$ select the complementary coefficients. Then
\begin{equation}\label{divisionnorm}
 H=RH+\sum_\alpha\theta^\alpha Q_\alpha H,\qquad
 \|RH\|_t+\sum_\alpha t^{\langle\omega,\alpha\rangle}\|Q_\alpha H\|_t=\|H\|_t .
\end{equation}
Thus $D=\sum_\alpha(g_\alpha-\theta^\alpha)Q_\alpha$ has operator norm at most $1/2$. Put $H_i=(1+D)^{-1}f_i$ using the convergent geometric series. We have $\|H_i\|_t\le2\|f_i\|_t$ and
\[
 f_i=RH_i+\sum_\alpha g_\alpha Q_\alpha H_i .
\]
In particular $RH_i$ belongs to $I$ as a germ by this finite identity. If nonzero, its initial exponent would belong to the set excluded by $R$. Thus $RH_i=0$. This step uses no assumption that $I$ is closed under infinite sums.

Put $B_t=\max_\alpha t^{-\langle\omega,\alpha\rangle}\sum_{k\le N}\|b_{\alpha k}\|_t$. Then \eqref{divisionnorm} gives $|f_i(\theta)|\le 2B_t\|f_i\|_t\max_{k\le N}|f_k(\theta)|$. Summation proves the claim with one constant for the entire smaller polydisk, also at common zeros.
\end{proof}

\subsection{Approximating only the comparison graph}\label{slowfamily}
Use the two inverse cases of Section~\ref{cancel} with $C\to0$. We record the exact form needed below:
\begin{equation}\label{exactforcing}
 X_m(z)=X_m^0(v)+C B_m(z),\qquad v=1+z/(2L),\qquad B_m(z)\longrightarrow b e^{-\lambda z},\quad b\ne0 .
\end{equation}
Here $L=T_0/m\asymp\ell$, while $L(t)$ denotes the site weight. The inverse cases exclude $U\le m/20$ by Section~\ref{short}. At the chosen real sample center $\mathcal E/C$ tends to one or $1-q>0$ there. Hence \eqref{forcinggap} gives
\begin{equation}\label{forcingfloor}
 C=\frac{2(U+B)L(T_0)}{n\pi V(T_0)L(U)}
 \gtrsim m^{-1/6}\ell^{-2}.
\end{equation}
No lower bound on a complex extension of $\mathcal E$ is used.

For every fixed $P>0$ the graph $X_m^0(v)$ on a fixed smaller disk about one has an approximation
\begin{equation}\label{analyticapprox}
 X_m^0(v)=\Phi(v,\theta_m)+O(m^{-P}),\qquad \theta_m\to\theta_*,
\end{equation}
after extraction, with $\Phi$ jointly holomorphic in finitely many parameters near $(1,\theta_*)$. The family may depend on $P$. We give details because compactness of bounded holomorphic functions alone would not imply Lemma~\ref{jetfamily}.

Write $M=U+B$, $b_0=B/M$, and use $e=1$ in the bounded case or $e=\exp(-\lambda_m M/(4m))$ in the divergent case. Put $x=e y$, so $p+B=M e^2 y^2$. In the inverse charts $y$ is bounded and bounded away from zero near the limiting sample. The exact first phase coordinate is $X=yH_m(Me^2y^2/m^2)$ in the notation of Section~\ref{phase}. Factoring out the linear logarithmic term gives
\begin{align*}
 L(p)/L(U)&=\frac{y^2(y^2-b_0/e^2)}{1-b_0}
 \exp\{c_0-c_1 y^2+J_m(e^2y^2)-J_m(1)\},\\
 c_0&=4\log e+\lambda_m M/m,\qquad c_1=\lambda_m M e^2/m,\\
 J_m(s)&=\log A_*(Ms-B)-\log A_*(-B)+\lambda_m Ms/m .
\end{align*}
In particular $c_0=0$ on the divergent branch. Both coefficients are bounded, $b_0/e^2=o(1)$, and the logarithm is the analytic branch near the endpoint. By the factorization of $A_{12}$ and the P3 Section 14 root disk, its $O(m)$ roots stay a fixed distance from 1. Expanding the individual logarithms, the coefficient of $s^j$ in $J_m$ for $j\ge2$ is bounded by $O(m)(C_0 M/m^2)^j$ for fixed $C_0$. The constant and linear coefficients vanish. Truncation at sufficiently high fixed degree therefore costs $O(m^{-P})$ on any fixed bounded $s$ disk.

For the two last positions put $R=T_0$, $\delta=R/m^2$ and
\[
 u_T(v)=I(T)/(c_m\sqrt R),\qquad u_S(v)=u_T(v)+n/(c_m\sqrt R).
\]
The functions $u_T,u_S$ are affine in $v$ by the definition of $z$ and converge to $v$ by phase inversion. For $i=T,S$ write
\[
 Z_i=(i+B)/R=u_i^2\,\frac{G_m(\delta u_i^2)}{\delta u_i^2},\qquad
 a_2^{-1}=\prod_{i=T,S}\frac{Z_i-M/R}{Z_i-(M/R)e^2y^2}.
\]
The denominators stay separated from zero. The uniformly analytic functions $G_m(w)/w$ and $H_m(w)$ can be replaced by fixed Taylor polynomials at zero to error $O(m^{-P})$ because their arguments are $O(\ell/m)$. Use the same truncated function in numerator and denominator. In the bounded case the resulting $1-r$ still vanishes at $y=1$ identically in $v$, so division by $1-y^2$ preserves the error on smaller disks by Cauchy's formula. To preserve this identity for independent parameters take $e=1$, $c_0=c_1$ and $b_0/e^2=b_0$ there. On the divergent branch $1-e^2y^2$ is a unit.

\paragraph{Uniformity at the endpoint.}
For clarity, write $\widehat r$ for the expression for $r$ after these truncations. The Taylor degrees may all be taken as $J=\lceil P\rceil+2$: on fixed smaller disks the largest tail is $O(m(C_2\ell/m)^{J+1})=O(m^{-P})$, with $C_2$ fixed. The scalar coefficients, ratios, affine coefficients and finitely many Taylor coefficients are bounded and admit a converging subsequence. For the bounded branch use the tied parameters just specified. The two numerator factors $1-r$ and $1-\widehat r$ both vanish at $y=1$ for every $v$. In a disk $|y-1|\le R_0<1$ within the common domain the maximum principle gives
\begin{equation}\label{endpointnorm}
 \sup_{|y-1|\le R_0}\left|\frac{r-\widehat r}{1-y^2}\right|
 \le \frac{\sup_{|y-1|=R_0}|r-\widehat r|}{R_0(2-R_0)} .
\end{equation}
The right side is uniform on the smaller $v$ disk. Joint holomorphy of the truncated quotient also follows by integrating the numerator derivative from $1$ to $y$ in the parameter family. At an interior limit away from $1$ no division estimate is needed.

In particular, at the threshold $\alpha=2$ the limiting quotient without its sign is $(1-y^4 e^{2(1-y^2)})/(1-y^2)=(1-y^2)+O((1-y^2)^2)$, with derivative $-2$ at one. At an interior limiting zero simplicity follows from Section~\ref{short}. On the divergent branch the derivative at the center is $-4\sigma\sqrt{1-q}$, nonzero also at $q=0$. In each case take the signed limiting derivative $k_*\ne0$. On smaller convex $y$ disks and smaller $v$ disks the exact and truncated derivatives lie within $|k_*|/2$ of $k_*$ eventually by holomorphic convergence. The exact root exists by Section~\ref{cancel} and the truncated one by the joint implicit function theorem at the limiting parameters. Both remain in these disks after shrinking. Integration along the segment joining the roots bounds their separation by $2/|k_*|$ times the supremum of the equation error. Composition with the first phase, whose derivative tends to one, proves \eqref{analyticapprox}.

\subsection{The full triangle at cancellation}
Fix any degree $d$. Here a simpler instance of \eqref{analyticapprox} suffices. Set $J_m=0$, $H_m(w)=1$ and $G_m(w)/w=1$ in the comparison model only, retaining all scalar parameters and the affine arguments $u_i$. Indeed the logarithmic tail starting at degree two is $O(m(M/m^2)^2)=O(\ell^2/m)$ and both phase errors are $O(\ell/m)$. By \eqref{endpointnorm} and the same simple-root estimate, the ordinate error is $O(\ell^2/m)$ uniformly on a smaller fixed disk. On the original small $z$ disk define
\begin{equation}\label{relativeforcing}
 \widehat B_m(z)=B_m(z)+\frac{X_m^0(v)-\Phi(v,\theta_m)}{C},
 \qquad X_m(z)=\Phi(v,\theta_m)+C\widehat B_m(z).
\end{equation}
The latter identity is exact. By \eqref{forcingfloor} the added term is $O(m^{-5/6}\ell^4)=o(1)$ locally uniformly. Hence $\widehat B_m$ retains the limit $b e^{-\lambda z}$ without a degree-dependent loss. More generally the same argument needs only uniform $o(C)$ error in the comparison ordinate on this disk.

For any nonzero polynomial in the full triangle of degree $d$ from Lemma~\ref{det} in $(z,X)$, substitute $z=2L(v-1)$ and normalize the resulting polynomial $Q_m(v,X)$ to maximum coefficient one. Extract its coefficient limit. Put
\[
 A_{j,m}(v)=\frac{1}{j!}\partial_X^j Q_m(v,\Phi(v,\theta_m)),\qquad 0\le j\le d .
\]
Apply Lemma~\ref{jetfamily} at $w=v-1$, including the polynomial coefficients as parameters. Increase the common $N$ to at least $d$. Write $a_{ij,m}=[w^i]A_{j,m}(1+w)$ and set
\begin{equation}\label{jointnorm}
 D_m=\max_{j\le d,\,i\le N} C^j |a_{ij,m}|(2L)^{-i}
 \gtrsim \min\{C,(2L)^{-1}\}^{d}.
\end{equation}
Indeed some coefficient with $i+j\le d$ has size bounded below, since the limiting polynomial is nonzero and the substitution $X=\Phi(v,\theta_*)+s$ is locally invertible in $(v,s)$. It preserves the order of vanishing at the corresponding point, at most $d$. Thus even when a restriction vanishes identically the joint normalization is nonzero.

On fixed small $z$ disks the Taylor tail past $N$ for each $A_{j,m}$ is $O(L^{-N-1}\max_{i\le N}|a_{ij,m}|)$ by the lemma and Cauchy estimates. Multiplication by $C^j$ makes this $O(D_m/L)$. In particular there is no need to divide a bare comparison error by $D_m$. Expand the polynomial using \eqref{relativeforcing}:
\[
 \frac{Q_m(v,X_m(z))}{D_m}
 =\sum_{j=0}^d\sum_{i=0}^N
 \frac{C^j a_{ij,m}}{(2L)^i D_m} z^i\widehat B_m(z)^j +O_d(L^{-1}).
\]
All displayed coefficients have modulus at most one and at least one attains one. The $\widehat B_m$ are uniformly bounded on the smaller disk. After extraction the exact compositions with this normalization converge locally uniformly to
\[
 \sum_{j=0}^d P_j(z)b^j e^{-j\lambda z},\qquad \deg P_j\le N .
\]
At least one polynomial is nonzero by the maximum in \eqref{jointnorm}. Independence of the distinct exponential rates over polynomials follows by continuation to the real axis and successive removal of the largest rate at positive infinity. The limit germ is nonzero. Lemma~\ref{samples} therefore bounds intersections on each extracted shrinking chart, since distinct horizontal indices have polynomial separation and the graph is single valued. There is no sample error from the approximation: zeros are taken on the exact composition. Although $N$ may depend on the extracted limit, a sequence with unbounded intersections would admit the same extraction and lead to a contradiction.

\begin{proof}[Proof of Proposition~\ref{combined}]
In regular charts Section~\ref{short} already allows the full triangle. At cancellation the preceding argument allows it as well. Fixing $U$ or $p$ costs at most $1/2$ by square-root spacing, and $n$ costs at most $1/12$ by Proposition~\ref{lowseparation}. Both remaining lattice divisors are at most $m^{1/2+o(1)}$ as in Section~\ref{cancel}. Thus the low exponent is at most
\[
 \frac12+\frac1{12}+c_d=\frac7{12}+\frac4{3(d+3)} .
\]
Take $d$ large enough for the prescribed loss before choosing shrinking boxes and extracting limits, as in Section~\ref{coords}. This proves the low estimate. The boundary $W=1/5$ is included.
\end{proof}
\sect{Three comparable logarithmic positions}\label{comparable}

Suppose $U,T,S\asymp m\ell$, $g\asymp U$ and only the first site decreases. Put $k=I(T)-I(U)$. On dyadic boxes let the smaller and larger of $k,n$ have respective exponents $a,b$ along a subsequence, $0\le a\le b\le1/2$. Spacing gives $A\asymp k\sqrt U$, $D\asymp n\sqrt U$. Since $p_1=O(1)$, moment interpolation gives
\[
 m^{1/3-o(1)}\le P\lesssim U^3/(pAD),\qquad
 p\le m^{5/3-a-b+o(1)}.
\]
In the high range, $J_*\lesssim m^{o(1)}P m^{-1/2-a}$ since $g\asymp U$ and $p_4\le p_3$. Thus $mpJ_*\le m^{5/2-2a-b+o(1)}$. Unless $y_1>0$ and $\beta\le2/3$, we must have $2a+b\le2/3$, hence $a\le2/9$. In this case fixing $p$ and the smaller gap costs at most $1/2+2/9=13/18$. In the other case it costs $\beta/2+a$.

Fix $p$ and the smaller gap. Their combined cost exponent is at most $5/6+(a-b)/2$ by square-root spacing. The exact equation is
\[
 1=F_2+F_3+F_4,\qquad F_i=a_iL(t_i)/L(p).
\]
At a sample center use $X$ equal to the larger gap divided by its central value. Use $Y=\pi V(Z_0)(I(Z)-I(Z_0))/m$, with $Z=U$ except when $k>n$ and $\mathcal R=(F_3+F_4)/F_2\ge1$, when $Z=T$. Split $Z$ into intervals of length $m$. These are affine lattice charts. At fixed gaps the derivatives of positions with respect to $Y$ are positive and comparable to $m$, by phase inversion. Log derivatives of gaps are $O(1/\ell)$ by integrating the inverse phase derivative. Thus $\partial_Y\log F_i$ is negative and bounded away from zero near the center.
Use Lemma~\ref{det} with the full triangle of any fixed degree $d\ge4$. Its cost is at most $c_d(b+1/2)$ in the exponent. We show that the local intersection count per polynomial is $m^{o(1)}$.
When $A,D=O(m)$ the leading coefficients are
\[
 \frac{g^2}{A(A+D)},\qquad\frac{g^2}{AD},\qquad
 \frac{g^2}{(A+D)D}.
\]
The larger index gap gives a position gap with central ratio tending to $X$, the other ratio tends to one. The limiting sum has the form $e^{-\lambda Y}F(X)$ since all three positions translate by $mY+o(m)$. The remaining exponential factors come from relative shifts in the moving gap and are regular and positive at zero. Term 3 has positive limiting central share by the displayed ratios. Thus $F$ has a pole at zero with no cancellation. The graph $\log F/\lambda$ is nonalgebraic by continuation around the pole.

If $n\ge k$ and $D/m\to\infty$, term 4 vanishes relative to 3. For $A/m\to\infty$ term 3 also vanishes relative to 2 since $A/D=O(1)$. For bounded $A/m$, $A/D\to0$ and terms 2 and 3 have the same limiting horizontal factor. In both cases this is $(S-p)/(S-U)$ normalized at the center. Indeed $S/U\to(1+c+dX)^2$ by Section~\ref{phase} with $0\le c\le d$. For $d>0$ the pole is at $-c/d$ since $p/U$ stays away from one. For $d=0$ the normalized limit is $(1+r)/(r+X)$ with $r=\lim A_0/D_0$. Again the vertical factor is $e^{-\lambda Y}$.

These limits are holomorphic locally near $X=1,Y=0$. For a vanishing term the real part of its large gap stays positive and comparable on a sufficiently small disk, by the integrated phase formula. Thus exponential suppression holds there as well. The implicit graphs converge on smaller disks. A subsequential limit of coefficient-normalized polynomials is nonzero, so Lemma~\ref{samples} or the argument principle bounds intersections uniformly.

It remains to take $k>n$, $B_*=A_0/m\to\infty$. Retain term 2 alone for $\mathcal R<1$ and terms 3 and 4 alone otherwise. Call the resulting root the reduced graph. Its retained central mass is at least half, so its height is bounded. We compare intersections on the exact graph below.

\subsection{Continuation in the larger gap}

For $Z=U$ the reduced horizontal factor is the normalized product $(T-p)(S-p)/[(T-U)(S-U)]$. The limiting ratios $T/U,S/U$ are $(1+cX)^2,(1+cX+d)^2$. If $c=0$, use $X^{-1}(1+r)/(X+r)$ with $r=\lim D_0/A_0$. In either case a pole remains at zero. For $Z=T$, $\mathcal R\ge1$ implies $D/A\lesssim e^{-c' A/m}$ by the ratios in Section~\ref{coords}, so $D=o(m)$. The two retained terms have proportional limiting horizontal factors from $g/A,g/(A+D)$. Writing $\theta=\lim(1-\sqrt{U_0/T_0})$ and $r_T=\lim p/T_0$, these are proportional to
\[
 \frac{(1-\theta X)^2-r_T}{1-(1-\theta X)^2}
 \quad(\theta>0),\qquad 1/X\quad(\theta=0).
\]
All reduced limits have vertical factor $e^{-\lambda Y}$ and hence nonalgebraic roots.

Extend right for $Z=U$ and left for $Z=T$ by $K\log B_*/B_*$. At bounded height the discarded sum is $O(e^{-c B_*|X-1|})$ since $T_X,S_X\asymp A_0$ in the first chart and $-U_X\asymp A_0$ in the second. Coefficient log derivatives in $X$ stay bounded. The bracketing argument below keeps the exact root bounded and unique. On disks of radius $4r$, $r=c_0/B_*$, the terms remain bounded by phase inversion and the root extends holomorphically by the uniform implicit function theorem in scaled coordinates for small $c_0$.
Fix a convergent chart subsequence as above and normalize polynomial coefficients in the original $(X,Y)$ chart to Euclidean norm one. This normalization can be repeated after undoing any affine subdivision in Section~\ref{coords}. Set $B=B_*$ here. The reduced graphs converge holomorphically on a fixed disk at 1 because their horizontal factors have no zero or pole there, after shrinking the disk, and their limiting vertical logarithmic derivative is $-\lambda$. By nonalgebraicity and compactness of the coefficient sphere, the maximum absolute derivative through some fixed order $N$ at 1 for the limiting compositions has positive minimum. For any fixed $K$ the terminal centers tend to 1, so eventually half this minimum works there for the reduced compositions. Otherwise a sequence annihilating progressively longer derivative lists would have a nonzero limit vanishing identically on the limiting graph. This chooses $N$ before $K$.
On the real extension the retained sum at height zero is bounded above and below by positive constants. The other sum is bounded above. The negative vertical log derivatives are bounded away from zero on every fixed bounded height range with a common eventual lower bound from phase ratios. Taking a sufficiently large fixed height in both directions brackets a unique real root. In coordinates $B(X-X_c),Y-Y_c$ at each such root the terms are uniformly bounded on a fixed bidisk. Indeed position changes are $O(m)$ there, gap ratios stay bounded away from zero by integration, and weight ratios are bounded by Section~\ref{phase}. Cauchy estimates and the transverse derivative bound give uniform implicit disks, which agree on overlaps by real uniqueness.

Choose $cK>N+2$ with $c$ the decay constant in the discarded sum estimate. On the terminal disk the discarded sum stays $O(B^{-cK})$ at the reduced root by the same ratio estimates. The uniform inverse bound there gives this error for the roots and hence for polynomial values. Cauchy's lower bound on the reduced supremum is at least a fixed multiple of $r^N/N!$, so the exact supremum retains half for large $B$.

Divide the exact composition by a common upper bound on the disks. If $L_j$ denotes minus the logarithm of its radius-$r$ supremum after $j$ return steps of length at most $r$, disk inclusion and the three-circle inequality at radii $r,2r,4r$ give $L_{j+1}\le2L_j$. Thus $L_{\rm final}\le2^{O(\log B)}O(1+N\log B)=B^{O(1)}$. Centering at a maximizing point within $r$ of the starting sample, Jensen's formula at radii $2r,3r$ gives at most $L_{\rm final}/\log(3/2)$ zeros on the original radius-$r$ disk.

In the last chart $B_*=O(\ell)$. Divide horizontal intervals into lengths $c/\ell$ before applying Lemma~\ref{det}, rescaling the horizontal coordinate on each. This costs only a logarithmic factor and supplies the fixed complex radius in that lemma. When fewer than one lattice step fits, uniqueness suffices. For a horizontal scale below one after subdivision, there are boundedly many gap choices per piece, and the vertical root is unique there. The comparison with the reduced graph was made only after continuation.

\paragraph{Order of choices.}
Suppose some fixed $\delta>0$ allows at least $m^\delta$ distinct samples on one polynomial in a shrinking rectangle for infinitely many orders. Keep those rectangles and choose sample centers before passing to a limiting chart. The finite derivative bound $N$ on this chart works for the entire unit sphere of polynomials of the fixed degree, so we may choose $K$ next. At most $1+K\log B/c_0$ return steps suffice. Thus the zero count is
\[
 O\big((1+N\log B)B^{K\log(2)/c_0}\big)=o(m^\delta)
\]
along this sequence since $B=O(\log m)$. Here each horizontal value gives at most one sample by vertical monotonicity and the fixed index data. This contradiction gives the required subpower bound without any uniform numerical choice of $K$ across limiting charts.

Thus the total exponent is at most $5/6+(a-b)/2+c_d(b+1/2)\le5/6+c_d$. For the signed exceptions we will use the fixed-gap intersection estimate before summing over the first site and the smaller gap.

\sect{A distant fourth site}\label{far}

Take $W>1/5$. Section~\ref{rows} gives $U\asymp m\ell$, $g\asymp U$ and a sole ordinary decrease at the first site. Thus $p_1=O(1)$.
Suppose $S/U\to\infty$. Write $T,S$ on dyadic scales $m^{1+t},m^{1+s}$ and split $U$ further into intervals of length $m$. We omit $o(1)$ in exponents. The weights are $L(v)=v(v+B)A_*(v)$ with $A_*$ as in P3 Section 21. With ordinary increases at the last two sites, balance is
\[
 L(p)=a_2L(U)+a_3L(T)+a_4L(S).
\]
Contributions from sites at distance $\gg m\log m$ with ratio tending to infinity are $O(m^{-\infty})$, even after polynomial factors by spacing. For an exceptional site there, use its actual sign and P3 tail bound before omitting its term. The displayed equality is then used only up to $O(m^{-\infty})$. The retained weights at $p,U$ are bounded below by fixed inverse powers.

If $T/U$ stays bounded, put $k=I(T)-I(U)$ of scale $m^\alpha$, $0\le\alpha\le1/2$. Then $p_3/p_2=O(1)$ by interpolation and $a_2\lesssim\sqrt U/k$. Since $p_2=(U/p)a_2p_1$, we get $p\le m^{7/6-\alpha+o(1)}$. Angular spacing gives $O(\sqrt Y)$ sites up to position $Y$. Fixing $p,k$ therefore costs exponent $7/12+\alpha/2\le5/6$.

For bounded $T/U$, $J_*\le m^{-1/2-\alpha+o(1)}O(p_2)$, so $mpJ_*\le m^{2-2\alpha+o(1)}$. Unless $y_1>0$ and $\beta\le2/3$, this gives $\alpha\le1/12$, hence cost at most $1/2+1/12=7/12$. Otherwise the cost is $\beta/2+\alpha$.

If $T/U\to\infty$, only $U$ enters $J_*$ and $mpJ_*\le m^{1+o(1)}$ since $p_2\lesssim U/p$. Thus $y_1>0$ and $\beta\le2/3$ are necessary. Here $a_2=O(1)$ gives $p\le m^{2/3+o(1)}$, so fixing $p$ costs $1/3$. The balance gives $L(p)/L(U)=1+O(U/T)$. Since $-(\log L)'(U)\gtrsim1/m$, fixing $p$ leaves at most
\[
 m^{\max(0,1/2-t)+o(1)}
\]
choices of $U$. For fixed $p,U$ in the range $T<m^{3/2}$, the estimate
$|L(p)/L(U)-(1+g/(T-U))|\lesssim U/S$
gives width $O(T^2/S)$ in $T$ and at most $O(1+T^{3/2}/S)$ choices by spacing.

For $T<m^{3/2}$ and $S>m^{15/8}$ the latter count, followed by eight completions, gives in this second case
\[
 5/6-t+\max(0,1/2+3t/2-7/8)\le5/6.
\]

\subsection{Bounded third-to-second ratio}

Take $T/U$ bounded, fix $p,k$ and retain $a_2L(U)+a_3L(T)$. Use $R=U_0$ at a sample center.
\[
 y=\pi V(U_0)(I(U)-I(U_0))/m,\qquad \rho=U_0/S_0.
\]
The terms after sending $S$ to infinity are
$(1+g/A)L(U)$ and $gL(T)/A$. Their exact correction factors are $(S-p)/(S-U)$ and $(S-p)/(S-T)$.

Across the box the width in $U$ is $O(m\rho)$, since the uncorrected sum has negative logarithmic derivative of magnitude $\gtrsim1/m$. Indeed the gap factors have logarithmic derivatives $O(1/U)$, while the weight derivatives have size comparable to $1/m$. Both exact corrections equal $1+O(\rho)$ uniformly on the real box, and the omitted tail is smaller than $\rho$ times either fixed inverse-power lower bound for the retained sum. For $s\ge1/2$ the number of choices of $U$ is $O(1+m\rho/\sqrt{U_0})=m^{o(1)}$. Each determines $T$ through $k$, so eight completions suffice, including the boundary $s=1/2$. This real argument does not require phase inversion at $S$.

We now have $s<1/2$, hence eventually $S\le m^{7/4}$. The expression for $R/(S+B)$ below makes these factors holomorphic for independent small $x,w$ with denominators separated from zero after division by $S+B$.
\[
 x=I(R)/I(S),\quad x_0=I(R)/I(S_0),\quad X=x_0/x.
\]
Here $x$ is a local parameter, and $X$ is the scaled integer coordinate. With $w_0=((R+B)/m^2)H_m((R+B)/m^2)^2$ we have
\[
 w=w_0/x^2,\qquad \frac R{S+B}=\frac R{m^2w_0}x^2\frac{w}{G_m(w)}.
\]
For fixed $k$ we have $\dd T/\dd U=V(T)/V(U)$ and $A/A_0=1+O(1/\log m)$ on bounded complex $y$ disks, by integrating the inverse phase derivative across the gap. If $A/m$ stays bounded the two corrections have the same limit. If $A/m\to\infty$ the second term is negligible by exponential decay. Thus the normalized equation at $w=0$ tends to
\[
 e^{-\lambda y}(1-rx^2)/(1-x^2)=1,\qquad r=\lim p/U_0<1.
\]
The estimates here use the analytic versions of Section~\ref{phase}. Near the origin the transverse derivative tends to $-\lambda$. Uniform boundedness and the holomorphic implicit function theorem give a bounded holomorphic root $y=K_m(x,w)$ on a fixed bidisk. The limit $K$ is a nonzero multiple of the logarithm of the displayed ratio. Continuation around 1 adds a nonzero constant on every turn, excluding a polynomial relation.

The principal root at $x=0$ is independent of $w$ and the correction is $O(x^2)$. At the center the actual $y$ is zero. Hence the principal root is $O(\rho)$ on a fixed complex $X$ disk about 1.

The scales of the integer coordinates $I(S)$ and $I(U)$ have exponents $(1+s)/2$ and $1/2-s$. Thus the full triangle costs at most $c_d$ in the exponent, taking any scale below one separately. The exact samples differ from the graph by $O(m^{-\infty})$ by the tail estimate and simple-root inversion. We verify the intersection bound despite $x_0\to0$.
Undo the vertical normalization to express the polynomial in $X,y$. Take this polynomial from Lemma~\ref{det} of degree at most $d$ for any fixed $d\ge4$. Substitute $X=x_0/x$, multiply by $x^d$ and normalize the coefficients in $x,y$ to norm one. This is injective. Pass to a coefficient limit $Q_m\to Q\ne0$ in the span of $x^{d-i}y^j$ for $(i,j)\in\mathcal B$. Here $K(x)=\lim K_m(x,0)$ is the logarithmic limit above, so $Q(x,K(x))$ is not identically zero. In
\[
 Q_m(x,K_m(x,w))=\sum c_{ij,m}x^iw^j
\]
some $c_{n0,m}$ has a nonzero limit. Set $\xi=x/x_0$. On a fixed disk about 1 we have $x_0\ge m^{-3/8-o(1)}$ and $w_0/x_0^2=O(m^{-1/4})$. Keep $i\le n,j\le2n$. The remainder is
\[
 O(x_0^{n+1}+(w_0/x_0^2)^{2n+1})=o(x_0^n)
\]
by Cauchy's estimate, since $(w_0/x_0^2)^{2n+1}/x_0^n\le m^{-1/4-n/8+o(1)}$. Only $(n,0)$ contributes to $\xi^n$ in the retained sum. Divide by the maximum absolute Laurent coefficient, at least a constant times $x_0^n$, and multiply by $\xi^{4n}$. A subsequence converges locally uniformly to a nonzero polynomial. Samples on the original zero set give values $O(m^{-\infty})$ after normalization, since the loss is polynomial. Distinct horizontal indices give spacing $\gtrsim1/m$ in $\xi$ and equal indices force equal vertical indices by the approximation. Lemma~\ref{samples} bounds the count per polynomial.

\sect{Squared indices for a distant third site}\label{square}

Take $T/U\to\infty$, $T<m^{3/2}$ and $S\le m^{15/8}$. Fix $p,U$, and center at a sample $T_0,S_0$ within the dyadic boxes. With the maps of Section~\ref{phase} write
\[
 J_m(z)=zH_m(z)^2,\quad G_m=J_m^{-1},\qquad
 J_m((t_i+B)/m^2)=\left(\frac{\pi I(t_i)}{2D_m(0)}\right)^2.
\]
Here $J_m$ is the phase map, distinct from the P3 residual. Set
\[
 e=T_0/m^2,\quad s_0=J_m((S_0+B)/m^2),\quad
 X=\frac{J_m((S+B)/m^2)}{s_0},\quad
 Y=\frac{J_m((T+B)/m^2)}{e}.
\]
Both axes are integer squares divided by scales between 1 and $O(m^2)$. We have $e\lesssim s_0\lesssim m^{-1/8}$, $e\gtrsim m^{-1}$, and $e/s_0\to\nu\in[0,1]$ on a subsequence.
Only $s_0=o(1)$ is needed for the Taylor tail below. The phase truncation uses the separate bound $e\le m^{-1/2}$.

Put $b_0=(U+B)/T_0$, $\gamma=g/T_0$ and $c=(L(p)/L(U)-1)/\gamma$. The two remote terms are smaller than every inverse power, even after division by $\gamma$. For $t'=(T+B)/T_0$ and $s'=(S+B)/T_0$ the principal equation is
\[
 (1+\gamma/(t'-b_0))(1+\gamma/(s'-b_0))=1+\gamma c .
\]
At the center $c\to1+\nu=:c_\infty$ and $b_0,\gamma\to0$. Solving the principal equation gives
\[
 t'=b_0+\frac1c+\frac{\gamma+1/c}{c(s'-b_0)-1},
 \qquad s'=G_m(s_0 X)/e .
\]
After multiplying the last denominator by $e/s_0$ its limit is $c_\infty X-\nu$, equal to one at the center. Thus the principal graph $Y=J_m(e t')/e$ is uniformly bounded and holomorphic on a fixed small disk at 1. Sample errors are $O(m^{-\infty})$ there by the exact rational formula and the polynomial scales.

Pass to convergent subsequences of the site parameters and of the uniformly bounded analytic maps on smaller fixed disks. Write $G=\lim G_m$. We first show that $1/G$ is not algebraic as a meromorphic germ at zero.

By Section~\ref{phase} the limiting phase primitive, up to a nonzero constant, is
\[
 \sqrt{J_\infty(1-x)}
 \ \propto\ \int_x^1
 \frac{\mathcal B_\infty(t)}{\sqrt{(t-u_\infty)(1-t)}}\,\dd t,
 \qquad \mathcal B_\infty=\lim\mathcal B_m/m .
\]
This identity near 1 suffices. Indeed the integral itself gives continuation of that germ along paths avoiding the finite singularities. At zero its integrand has a simple pole with nonzero residue from $-\sqrt{u_\infty}/t$. A loop there adds a nonzero constant to the primitive, yielding infinitely many values even after squaring. Hence $J_\infty$ is not algebraic. Inverting a polynomial relation by exchanging its variables would imply the contrary if $G$ were algebraic.

Put $r=s_0 X$, $b_*=b_0+1/c$ and
\[
 Z_m(r)=\frac{J_m(e t'(r))-J_m(e b_*)}{e^2},
 \qquad t'(r)=b_*+\frac{e(\gamma+1/c)}
 {cG_m(r)-e(cb_0+1)}.
\]

Write $D(r)=cG_m(r)-e(cb_0+1)$ for the denominator here.
Choose $r_*>0$ so small that $|G_m(r)-r|\le |r|/4$ on $|r|\le2r_*$. Eventually $c\ge3/4$, $e/s_0\le2$ and $|cb_0+1|\le2$. Therefore
\[
 |D(r)|\ge(9/16)|r|-4s_0\ge(5/16)|r|
 \quad (16s_0\le |r|\le r_*).
\]
In particular $t'$ is bounded on this annulus, so $e t'$ stays inside the fixed disk for $J_m$. For the sample disk $|X-1|\le1/8$ the scaled denominator satisfies
\[
 D(s_0X)/s_0\to (1+\nu)X-\nu,\qquad
 |(1+\nu)X-\nu|\ge3/4 .
\]
Thus $|D(s_0 X)/s_0|\ge1/2$ eventually on this disk. On the outer circle we have
\[
 Z_m(r)\longrightarrow\frac{1}{c_\infty^2G(r)}
\]
uniformly by $J_m'(0)=1$. In particular this limit has no polynomial relation with $r$. The outer circle is used for the analytic principal graph only. No sample approximation is required at positions of order $m^2$.
Let a polynomial of any fixed total degree at most $d$ come from Lemma~\ref{det} applied to the principal graph. Substitute $X=r/s_0$ and $Y=J_m(e b_*)/e+e Z$, then normalize the resulting polynomial $Q_m(r,Z)$ to coefficient norm one. This is an invertible affine substitution. Pass to $Q_m\to Q\ne0$. At samples assigned to this polynomial,
\[
 F_m(X):=Q_m(s_0 X,Z_m(s_0 X))=O(m^{-\infty}).
\]
Indeed the normalized polynomial vanishes at the transformed sample, its arguments grow at most polynomially, and conversion to $Z$ loses only $1/e$.

\subsection{Clearing the pole}

\paragraph{A common truncation order.}
Fix $d$ first. Let $\mathcal G$ be the family of all cluster limits of the inverse phase maps on a common smaller disk, with convergence uniform on compact subsets. It is compact by local boundedness and diagonal extraction. Every member comes from a subsequence with convergent site parameters after further extraction, so the continuation argument above applies to each member. Shrink the disk once so that $|G(r)/r-1|\le1/4$ throughout for every $G\in\mathcal G$.

For $G\in\mathcal G$, $a\in[1,2]$ and any polynomial $Q$ of degree at most $d$ and coefficient norm one, consider
\[
 H_{G,a,Q}(r)=G(r)^d Q\big(r,1/(a^2G(r))\big).
\]
It is holomorphic, since every term has a nonnegative power of $G$, and is not identically zero by nonalgebraicity. Its Taylor coefficients depend continuously on the three parameters. On their compact product the open sets where some coefficient through order $h$ is nonzero form an increasing cover. Hence for a single $h_d\ge d$ and some $\eta_d>0$,
\[
 \min_{G,a,Q}\max_{0\le l\le h_d}|[r^l]H_{G,a,Q}|\ge\eta_d .
\]
With $a=c_\infty$, the first nonzero Laurent index $j$ of $Q(r,1/(a^2G(r)))$ therefore satisfies $-d\le j\le L_d:=h_d-d$. This upper bound is independent of the selected graph and polynomial. It need not be effective.
Take
\[
 N=d+2L_d+2,\quad k=Nd,\qquad M=k+L_d.
\]
Replace $J_m$ in the difference defining $Z_m$ by its Taylor polynomial $J_{m,N}$ through degree $N$, retaining the exact $D$ and $t'$. Denote the result by $\widehat Z_m$. On the sample disk and outer circle $t'$ stays bounded. Cauchy's estimate gives
\[
 |\widehat Z_m-Z_m|\lesssim e^{N-1},\qquad
 |Q_m(r,\widehat Z_m)-Q_m(r,Z_m)|\lesssim e^{N-d}
 \lesssim m^{-L_d-1}.
\]
Indeed the two ordinates are $O(1/e)$, and the derivative of a unit-coefficient-norm polynomial there is $O_d(e^{1-d})$. The implied constants may depend on the fixed degree.

Define the pole-cleared function
\[
 P_m(r)=D(r)^k Q_m(r,\widehat Z_m(r)).
\]
Since $\widehat Z_m$ has denominator at most $D^N$, this function extends holomorphically across every denominator zero in the disk. On $|r|=r_*$ it converges uniformly to
\[
 (c_\infty G(r))^k Q\big(r,1/(c_\infty^2G(r))\big).
\]
The limit extends through zero with order $k+j\le M$. Thus the coefficient of $r^{k+j}$ in $P_m$ tends to a nonzero limit by Cauchy's formula. This uses no control of the exact composition at the pole.

Write $p_{l,m}=[r^l]P_m$. On the sample disk the Taylor polynomial
\[
 R_m(X)=\sum_{l=0}^{M}p_{l,m}s_0^{l-k}X^l
\]
approximates $P_m(s_0X)/s_0^k$ with error $O_d(s_0^{L_d+1})$ by the uniform outer-circle bound. Its coefficient norm $b_m$ satisfies $b_m\gtrsim s_0^j\ge s_0^{L_d}\gtrsim_d m^{-L_d}$ along the chosen subsequence. It is the retained coefficient at index $k+j$ that supplies this lower bound, even if lower coefficients tend to zero slowly.
For the exact composition $F_m(X)=Q_m(s_0X,Z_m(s_0X))$ the estimates yield
\[
 \left\|\frac{(D(s_0 X)/s_0)^k F_m(X)}{b_m}
       -\frac{R_m(X)}{b_m}\right\|_{|X-1|\le1/8}
 \lesssim s_0+m^{-1}.
\]
For the Taylor error use $b_m\gtrsim s_0^{L_d}$ and for the phase error use $b_m\gtrsim m^{-L_d}$. After coefficient extraction the polynomial on the right of the difference converges to a nonzero polynomial of degree at most $M$. Hence the normalized exact function on the left has that same limit.

It is essential to apply Lemma~\ref{samples} to the normalized exact function. The Taylor error need only tend to zero for convergence. At assigned samples the exact function retains the $O(m^{-\infty})$ bound because $1/b_m$ costs at most a fixed power of $m$ and the scaled denominator is bounded. On $|X-1|\le1/16$ the lemma's disk argument gives at most $M$ distinct horizontal samples eventually along the subsequence. Indeed every limiting zero can account for no more samples than its multiplicity. Distinct indices have spacing at least a constant times $m^{-2}$ after scaling, and an equal horizontal index forces a unique vertical index because both vertical values are within $O(m^{-\infty})$ of the same graph value and their lattice step is $\gtrsim m^{-2}$.

If the number of samples per polynomial diverged, select offending polynomials and extract the subsequence just used. The common finite $M$ contradicts divergence. In particular, the truncation order can be fixed before those polynomials are selected. Thus the squared-index range costs at most $5/6+4c_d$ since the two scales have exponents at most two each.

\sect{Reflection beyond the phase expansion}\label{reflect}

Let $T\ge m^{3/2}$. The low range has $T\asymp m\ell$ and is absent. Section~\ref{far} fixes $p,U$ at cost $1/3+o(1)$, including equality at the threshold. Write $x_v=b-v/m^2$ and $\delta=x_S-u$. The only movable site below $u$ is $a_1$, which if present fixes $S$ and leaves at most eight completions. For $0<\delta<m^{-2/3}$ angular spacing in the interior gives $O(m^{1/3})$ choices. For $m^{-2/3}\le\delta\le m^{-4/9}$ we have by Section~\ref{phase} and $\mathcal B_m'(x)\asymp m$
\[
 f(u+\delta)\lesssim \sqrt m\,\delta^{-1/2}+m\sqrt\delta+\delta^{-3/2}.
\]
The three integrals are respectively $O(m^{5/18}),O(m^{1/3}),O(m^{1/3})$. Consecutive sites have phase distance $\pi$. Thus this part also costs at most $m^{2/3+o(1)}$ after eight completions per triple.

For the remaining sites put
\[
 H(x)=\frac1g\int_p^U\frac{\dd v}{b-x-v/m^2},\qquad H_0=H(u).
\]
The principal equation is reflection in this coordinate,
\[
 H(x_T)+H(x_S)=\frac{m^2}g\log\frac{L(p)}{L(U)}+O(m^{-\infty}).
\]
Split $r=H-H_0$ dyadically on each axis. On scale $r_0$ put $r=r_0 v$. The absolute phase density in $H$ is $f(x)/(\pi H'(x))$. Up to positive scale factors, its limits on compact positive $v$ intervals are
\[
 \begin{array}{ll}
 v^{1/2}&r_0\to0,\\
 \mathcal B_\infty(1-1/h)/(h\sqrt{(1-u_\infty)h-1})
   &r_0\to r_*>0\text{ finite},\\
 v^{-3/2}&r_0\to\infty ,
 \end{array}
\]
where $h=(1-u_\infty)^{-1}+r_*v$ and $\mathcal B_\infty=\lim\mathcal B_m/m$ along a subsequence. At the left endpoint, with $d=x-u$ locally, $\mathcal B_m(u)=o(md)$ and $E_m/(md)=O(m^{-1/9})$. In the interior $H\to1/(1-x)$, and at the right endpoint $(1-b+U/m^2)/(1-x)=o(1)$. These estimates hold on sufficiently small complex disks in the scaled variable by Section~\ref{phase} and the integral for $H$. Local inverses exist there after shrinking, since the scaled derivatives have positive limits on the real interval.
Here $T\ge m^{3/2}$. For the complex domains we use an explicit inverse. For $a=g/m^2$, $x_p=b-p/m^2$, $x_U=b-U/m^2$ one has locally
\[
 H(x)=a^{-1}\log\frac{x_p-x}{x_U-x},\qquad
 x(H)=x_U-\frac{a}{e^{aH}-1},\qquad
 x'(H)=\frac{a^2 e^{aH}}{(e^{aH}-1)^2}.
\]
At the retained real sites $H_0\asymp1$ and $H\lesssim m^{1/2}$. Thus $aH=O(m^{-1/2}\log m)$ even on disks of radius a small constant times $H-H_0$. On them $x'(H)=H^{-2}(1+O(|aH|^2))$. In particular, near $H_0$ integrate this derivative from $H_0$ to compare $x-u$ to $H-H_0$ without subtracting approximate endpoints. For large $H$, $1-x=H^{-1}(1+o(1))$ since $1-x_U=O(\log m/m)$. Shrinking the relative radius keeps the image inside the disk in Section~\ref{phase} and avoids $x=1$.

With $\delta=x-u\ge m^{-4/9}$ near the left endpoint, the two relative errors in the numerator of the phase density are
\[
 O(m^{-1/2}/\delta)=O(m^{-1/18}),\qquad O(m^{-1}/\delta^2)=O(m^{-1/9}).
\]
Use the smaller of the two dyadic widths in $H$ as a common local scale. Reflection restricts both coordinates to this width up to a constant. Divide each centered phase by the common width times its central density, increasing the divisor to one if necessary. Each natural divisor is at most $O(m)$ by the density formulas. A divisor below one gives boundedly many values on that axis, so eight completions suffice. Otherwise the limiting curves are primitives of the displayed densities at oppositely moving arguments. The larger-scale component becomes affine if the ratio of scales diverges. The principal reflection gives a holomorphic graph by phase inversion, with sample errors $O(m^{-\infty})$ since all scale changes cost only fixed powers of $m$.
When the smaller scale tends to a positive finite limit, its density has a simple pole of nonzero residue at $h=1$ from the term in $1/x$. An affine partner is regular there. A reflected interior partner is also regular there since its argument exceeds $(1-u_\infty)^{-1}$. Continuing the primitive around that pole adds a nonzero constant each time, which excludes a polynomial relation.
\subsection{Monomials of arbitrary fixed degree}
Take degree $d\ge4$. If the smaller scale has a positive finite limit, use the full triangle by the pole argument. Otherwise put $x=v$, $y=v^\alpha$ when one component is affine, and $x=v^\alpha$, $y=(a-v)^\alpha$ for comparable endpoint scales, with $a>0$. These forms follow by integrating the densities and applying separate affine changes, including translation. Here $\alpha=3/2$ at the left and $\alpha=-1/2$ at the right. In the affine case use the exponent of the nonaffine component. Use the following lower subsets of $i+j\le d$:
\[
 \alpha=3/2:\quad i<3,\qquad
 \alpha=-1/2:\quad i=0\ \text{or}\ j<2 .
\]
For an affine partner the powers $i+\alpha j$ are distinct. Indeed any collision would require a difference of at least three in $i$ in the first case, or an increase of at least one in $i$ and two in $j$ in the same direction in the second.

For comparable scales, continue around $0$ and $a$ separately to project any relation onto each parity of $i,j$. Remove the common parity factors. For $\alpha=3/2$ each relation now reads
\[
 A((a-v)^3)+v^3 B((a-v)^3)=0 .
\]
Replacing $a-v$ by a primitive cube root of unity times $a-v$ changes $v^3$ as a polynomial and leaves the two arguments fixed. Hence $A=B=0$. For $\alpha=-1/2$ the remaining terms are a constant and separate positive powers of $1/v$ or $1/(a-v)$, independent by their distinct principal parts.

Each lower set is invariant in span under separate invertible affine changes. Thus after coefficient normalization no nonzero limiting polynomial in the chosen space vanishes on the limiting curve. Apply Lemma~\ref{samples} to its compositions with the local graphs, using horizontal spacing $\gtrsim1/m$ and uniqueness of the vertical index within the sample error. As in Section~\ref{coords}, a divergent count per polynomial would contradict this after extraction.

Each endpoint set removes the translate of the degree $d-3$ triangle by $(3,0)$ or $(1,2)$. It has $3d$ terms and total degree sum $3d(d+1)/2-1$, since degree $l\ge2$ contributes three terms. Both phase divisors are $O(m)$, so Lemma~\ref{det} costs at most
\[
 \frac{3d(d+1)-2}{3d(3d-1)}
 =\frac13+\frac{4d-2}{3d(3d-1)}\le\frac13+c_d .
\]
The interior costs $2c_d$, also within this bound. Including $p,U$ gives $2/3+c_d$ up to subpower factors.

\sect{Phase coordinates for two gaps}\label{lines}
Fix $p$ in the high range with $p/U=o(1)$ and $L(p)$ bounded below by a fixed inverse power of $m$. We use the positive balance at ordinary sites, with remote terms omitted only to all orders as in Section~\ref{far}. 
Let $k,n$ be the absolute original index differences for $(U,T)$ and $(T,S)$, respectively. Above $u$ these are $I(T)-I(U)$ and $I(S)-I(T)$. We restrict to comparable gaps
$C^{-1}\le n/k\le C$ for fixed $C\ge1$ in this local calculation. Take $T\le m^{73/72}$ initially. The wider ranges are checked in Section~\ref{unequal}. To describe a one-variable slice set $n=ak+b'$ with $C^{-1}\le a\le C$ and $|b'|\le\sqrt m$.
$I(S)=I(U)+(1+a)k+b'$. Since $n\le Ck$ and $T\le m^{73/72}$, angular spacing and phase inversion give $S=O_C(T)$. Indeed $I(S)\le(1+C)I(T)$, and the inverse formula in Section~\ref{phase} at this index still lies in the fixed endpoint disk. In particular the fourth site is ordinary and the three positive terms $F_i$ of Section~\ref{comparable} sum to one.

Use dyadic boxes in $k$, split $U$ into intervals of length $m$ and center at a sample $k_0,U_0$. Put
\[
 X=k/k_0,\qquad Y=\pi V(U_0)(I(U)-I(U_0))/m .
\]
The lattice divisors are $k_0\lesssim m^{73/144}$ and $m/(\pi V(U_0))=m^{1/2+o(1)}$. With the subdivisions of Section~\ref{coords}, Lemma~\ref{det} for the full triangle of fixed degree $d$ costs at most $m^{(145/144)c_d+o(1)}$ once a uniformly bounded local graph is available. We show that each polynomial accounts for boundedly many samples along any extracted chart sequence, passing to further subsequences as needed.

\paragraph{Bounded $T/U$.}
Pass to limits $a\to a_*>0$, $n_0/k_0\to v>0$ and $k_0/I(U_0)\to c\ge0$. Here $n_0=ak_0+b'$. We have $D\asymp A$ by the integrated phase derivative. At fixed $X$ the vertical log derivatives of the terms are strictly negative near the center as in Section~\ref{comparable}. Locally the index gaps divided by $k_0$ tend to $X$ and $N(X)=v+a_*(X-1)$.

If $A_0/m$ stays bounded, then $c=0$. Position gaps divided by $A_0$ tend to $X,N(X)$ by phase inversion. Each position translates by $mY+o(m)$ at fixed $X$. At $Y=0$ the shifts from the center, divided by $m$, tend to affine functions of $X$ since the index shifts are $O(k_0)$ and $k_0/I(U_0)\to0$. Thus the limiting sum is $e^{-\lambda Y}F(X)$, where $F$ is a positive linear combination of
\[
 \frac{e^{l_2(X)}}{X(X+N(X))},\quad
 \frac{e^{l_3(X)}}{XN(X)},\quad
 \frac{e^{l_4(X)}}{N(X)(X+N(X))}
\]
with real affine $l_i$. All three central shares are bounded below by the leading ratios of Section~\ref{comparable} and bounded exponential shifts. Moving left from one until either gap first vanishes gives a pole without cancellation. The logarithmic root is therefore nonalgebraic.

If $A_0/m\to\infty$, terms 3 and 4 vanish locally uniformly since $D\asymp A$ and the real parts of both scaled gaps stay positive and comparable to their central values on a sufficiently small complex disk. The surviving factor at $Y=0$, normalized at one, is
\[
 \frac{1}{X(X+N(X))}\quad(c=0),\qquad
 \prod_{Z\in\{X,X+N(X)\}}
 \frac{(1+cZ)^2}{(1+cZ)^2-1}\quad(c>0).
\]
Here $p/U\to0$ by assumption. In both cases this is a nonconstant rational function, strictly decreasing on a real neighborhood of one. Its logarithm has nontrivial monodromy around a zero or pole. The vertical factor is again $e^{-\lambda Y}$. In both regimes the uniform implicit function theorem gives bounded holomorphic graphs converging on smaller disks. A coefficient-normalized limiting polynomial cannot vanish identically there, so Lemma~\ref{samples} applies.

\paragraph{Divergent $T/U$.}
Terms 3 and 4 are $O(m^{-\infty})$ at real samples by the tail estimate of Section~\ref{far}. For the principal graph retain only $a_2L(U)=L(p)$. We give the normalization explicitly because a graph converging to a constant does not by itself control intersections. Set
\[
 I_0=I(U_0),\quad x=I_0/k,\quad x_0=I_0/k_0,\quad
 w_0=(I_0/(c_m m))^2,\quad w=w_0/x^2,\quad
 j(Y)=I(U)/I_0 .
\]
Here $x_0\to0$, $j(Y)=1+O(1/\ell)$ on bounded disks and $b'/I_0=O(1/\sqrt\ell)$. For $Z=T,S$ respectively put
\[
 B_T=1+xj(Y),\qquad B_S=1+a+x(j(Y)+b'/I_0).
\]
Then exactly
\[
 \frac{U_0}{Z+B}=\frac{U_0}{m^2w_0}
 \frac{x^2}{B_Z^2}\frac{wB_Z^2}{G_m(wB_Z^2)}.
\]
The last quotient is regular at zero. Treating $x,w$ as independent gives a holomorphic extension of both ratios on a fixed bidisk. Write $(Z-p)/(Z-U)$ by dividing numerator and denominator by $Z+B$. The principal equation after division by $L(p)$ has limit at $w=0$
\[
 e^{-\lambda Y}
 \frac{(1+x)^2}{1+2x}
 \frac{(1+a_*+x)^2}{(1+a_*)(1+a_*+2x)}=1 .
\]
Indeed $L(U_0)/L(p)\to1$ by the central balance and $a_*\in[C^{-1},C]$ is a subsequential slope limit. The logarithm of this nonconstant rational product is nonalgebraic. The implicit roots $Y=K_m(x,w)$ are uniformly holomorphic near $(0,0)$ and converge at $w=0$ to that logarithm divided by $\lambda$. Their compositions with $x=x_0/X$, $w=w_0X^2/x_0^2$ give bounded graphs on a fixed disk at $X=1$. The sample errors remain $O(m^{-\infty})$ by simple-root inversion.

For completeness, substitute $X=x_0/x$ in any determinant polynomial, multiply by $x^d$, and normalize in $(x,Y)$ to get $Q_m\to Q\ne0$ after extraction. In $Q_m(x,K_m(x,w))$ some coefficient of $x^j w^0$ has nonzero limit by nonalgebraicity. Write $\xi=x/x_0$. We have $x_0\gtrsim m^{-1/144}$ and $w_0/x_0^2=O(m^{-71/72})$. Keep powers of $x,w$ through $j$ in each variable. On a fixed disk about $\xi=1$ the discarded terms cost
\[
 O(x_0^{j+1}+(w_0/x_0^2)^{j+1})=o(x_0^j).
\]
Only $(j,0)$ contributes to $\xi^j$ in the retained Laurent polynomial. Divide by the largest absolute Laurent coefficient, at least a constant times $x_0^j$, and multiply by $\xi^{2j}$. As in Section~\ref{far}, the normalized exact compositions converge after extraction to a nonzero polynomial, retaining superpolynomial smallness at the samples. Distinct $k$ give separation $\gtrsim1/k_0$ in $\xi$, and equal $k$ force the same vertical index by the approximation and lattice spacing. Lemma~\ref{samples} completes the intersection bound.
\sect{A count across all comparable gap pairs}\label{surface}

We now treat both index gaps as independent variables. The argument first puts samples on a surface of bounded degree, then gives a plane relation on the same square.
\subsection{Two successive determinants}
Write $\kappa=73/144$. On a shrinking box let $(X,Z)$ have a common translated lattice divisor $K\le m^{\kappa+o(1)}$, and let $Y$ have divisor $M\le m^{\kappa+o(1)}$, all divisors at least one. Suppose
\[
 Y=f_m(X,Z)+O(m^{-\infty})
\]
with $f_m$ real on real inputs, holomorphic and uniformly bounded in a fixed complex neighborhood of the limiting center. The projection is injective for large $m$. Assume the following after extraction.
\begin{enumerate}
\item The real Hessian of $f_m$ on a smaller box is positive definite, with smallest eigenvalue at least $m^{-B}$ for some fixed $B$.
\item For any sequence of nonzero polynomials $P_m$ of fixed bounded degree vanishing on a selected subset of samples, there is a further subsequence and a locally uniformly convergent sequence of holomorphic functions $G_m(X,Z)$ with nonzero limit germ, such that $G_m=O(m^{-\infty})$ at the projections of those samples.
\end{enumerate}
The second condition will be proved by normalizing compositions, with a separate argument when the graph flattens. We show the count is at most $m^{2\kappa/3+\ep}$ in the subsequence sense of Section~\ref{coords}.

\paragraph{Lattice steps and the first degree.}
We give the reduction also for Section~\ref{unequal}, allowing distinct horizontal divisors $K,L$ with $L=K$ here. All three divisors are at most $m$ eventually in both applications. Put
\begin{equation}\label{latsteps}
 h=\binom{d+3}{3},\quad A_d=\binom{d+3}{4},\qquad
 h'=\binom{D+2}{2},\quad B_D=\binom{D+2}{3}.
\end{equation}
The full sets of monomials through degrees $d$ and $D$ in three and two variables have coordinate sums $A_d$ and $B_D$ on each respective axis, by summing the powers of one coordinate. Translating the columns is triangular with diagonal one. Thus the two sample determinants, before analytic replacement, are integer multiples of
\[
 (KLM)^{-A_d}\quad\hbox{and}\quad (KL)^{-B_D},
\]
respectively. These steps are at least $m^{-3A_d}$ and $m^{-2B_D}$. No arithmetic condition will be imposed on the later change of horizontal coordinates.

Fix $0<\eta<1$ and choose $d=\lceil54/\eta^2\rceil$ before extraction. Divide the two horizontal axes into intervals of length $m^{-\eta}$. At any $h$ samples in one square, replacing the height by the graph changes the determinant by $O_d(m^{-\infty})$ by multilinearity and bounded entries. For the replaced determinant use a single complex dilation. Write the horizontal points as $c+m^{-\eta}w_i$ about a sample $c$, with $\|w_i\|_\infty\le1$. Evaluate the monomials on the graph at $c+zw_i$. The determinant is holomorphic and bounded on a fixed disk $|z|\le r_0$ with constants independent of the points. In the column expansions equal horizontal multiindices give proportional vectors. Consequently the order at zero is at least the minimum total degree $J(h)$ of $h$ distinct bivariate monomials. If $h=s(s+1)/2+b$ with $0\le b<s+1$, filling degrees from zero gives
\[
 J(h)=2\binom{s+1}{3}+sb\ge h^{3/2}/4\quad(h\ge16).
\]
For the inequality, degrees below $\lfloor\sqrt h/2\rfloor$ account for at most $3h/16$ indices and the cutoff is at least $\sqrt h/3$. Applying the maximum principle after division by $z^{J(h)}$ gives the bound $O_d(m^{-\eta J(h)})$ at the actual scale. Since $h>d^3/6$ and $d\eta^2\ge54$, we have $\eta\sqrt h>3d$. Thus $\eta J(h)>3dh/4=3A_d$ by the exact coordinate sum. Thus every actual minor vanishes for large $m$. There is a nonzero real polynomial $P_m$ of degree at most $d$ through all the samples of the square, also if fewer than $h$ occur.

Retain a most populated square and apply the second condition. Use fixed real linear coordinates $(u,v)$ about the limiting center in the horizontal plane so that the limit $G(0,v)$ is not identically zero. This is possible by its first nonzero homogeneous term. If $G(0,0)\ne0$ no samples remain. Otherwise choose a small circle $|v|=r$ on which $G(0,v)$ does not vanish. On a fixed small $u$ disk, $G_m$ is bounded away from zero on that circle and has a fixed number $l\ge1$ of interior zeros with multiplicity by Rouch\'e's theorem. Choose $r$ initially so that zero is the only zero of $G(0,\cdot)$ in the closed disk. Shrink the $u$ disk so all $l$ zeros are within $r/2$, using the same argument with the inner circle. Both comparisons use a common positive minimum of $|G(0,\cdot)|$ on the two circles.

Let $W_m(u,v)$ be the monic product over these zeros. Its coefficients are bounded and holomorphic in $u$: the power sums are contour integrals of $v^j\partial_vG_m/G_m$ and the coefficients follow by Newton's identities. On the outer circle $(r/2)^l\le |W_m|\le(3r/2)^l$. For each $u$ the quotient $W_m/G_m$ extends through the zeros with their multiplicities. Its uniform bound on the circle therefore holds inside by the maximum principle. This is the direction of division that converts small values of $G_m$ into small values of $W_m$. For each horizontal monomial $H=X^i Z^j$ the polynomial in $v$
\[
 R_H(u,v)=\frac1{2\pi i}\int_{|t|=r}
 H(u,t)\frac{W_m(u,t)-W_m(u,v)}{(t-v)W_m(u,t)}\,\dd t
\]
has degree below $l$ and uniformly bounded holomorphic coefficients for fixed $i,j$. Cauchy's formula gives $H-R_H=O_{i,j}(W_m)$ for $|v|\le r/2$, meaning a uniformly bounded multiple. Thus at selected samples the replacement costs $O(m^{-\infty})$. No separation of the individual roots is needed.

\paragraph{A second determinant on the same square.}
The fixed linear coordinate change gives $|u_i-u_0|\le C m^{-\eta}$ for all retained samples, with $u_0$ taken at one of them. The constant may depend on the extracted germ. Since the square approaches the limiting center, all $|v_i|\le r/2$ eventually. Thus there is no further subdivision. For the local argument take $D=\lceil8l/(3\eta)\rceil$. Any larger fixed integer works as well, so a prior upper bound on $l$ permits a prior choice of $D$. Evaluate the $h'$ horizontal monomials in the original lattice axes and replace each by $R_H$ at the samples. For the replaced determinant write $u_i=u_0+m^{-\eta}w_i$ and vary $u_i$ as $u_0+zw_i$, leaving $v_i$ fixed. A common disk for $z$ exists because $|w_i|\le C$ and $u_0\to0$. At power $a$ of $z$ the columns lie in the span of the $l$ vectors $(w_i^a v_i^j)_i$, $0\le j<l$. Thus with $h'=al+b$, $0\le b<l$, the order is at least
\begin{equation}\label{striporder}
 J_l(h')=la(a-1)/2+ab
 =\frac{h'(h'-l)+b(l-b)}{2l}.
\end{equation}
The same maximum principle bounds the replaced determinant by $O_{D,l}(m^{-\eta J_l(h')})$ along this sequence. Here $h'=D^2/2+3D/2+1$, $\eta D\ge8l/3$ and $3D/2+1>l$. Consequently
\[
 \eta J_l(h')\ge\frac{\eta h'(h'-l)}{2l}>
 \frac{\eta h'D^2}{4l}\ge\frac{2Dh'}3=2B_D .
\]
Hence the actual projected points in this square lie on a nonzero real polynomial of degree at most $D$, using the second step of \eqref{latsteps}. The fewer-than-$h'$ case follows directly by linear algebra.

\paragraph{Error and quantifier check.}
For the first comparison it suffices that the height errors be $o(m^{-3A_d})$. For the second it suffices that the selected values of $G_m$ be $o(m^{-2B_D})$, since the quotient and remainder bounds transfer this error to every entry, and the determinant size is now fixed. These are separate sufficient conditions. The second can be applied for each fixed $D$ using the all-orders smallness in condition 2. The first error estimate alone does not imply the second. In particular the first polynomial need not have bounded coefficients before normalization and its germ need not have uniformly bounded multiplicity.

\paragraph{Counting the plane curves.}
A nonlinear irreducible plane factor of fixed degree contributes $O_D(1+K^{2/3})$ grid points in a bounded box. Here are details. For a defining polynomial $P$, cut at the zeros on the curve of $P_Z$, $P_X$ and
\[
 P_{XX}P_Z^2-2P_{XZ}P_XP_Z+P_{ZZ}P_X^2 .
\]
On a smooth graph the last expression equals $-P_Z^3 Z''$. If it vanishes identically on a real arc, that arc is straight, forcing a linear factor. Isolated points are singular. For completeness, a coprime pair of bounded degrees has boundedly many common points: after a generic linear change both leading coefficients in the second variable are constant, and the nonzero resultant, a Sylvester determinant of bounded size and degree, allows only boundedly many first coordinates. This applies to the cuts for irreducible factors with a real arc. Factors without a smooth real arc contribute only singular points by the same argument with a nonzero partial derivative. Cutting also at box boundaries and the resulting vertical fibers gives boundedly many monotone strictly convex or concave graphs. On each, consecutive grid chords scaled by $K$ are distinct integer vectors by strict turning. Their total length is $O(K)$ by monotonicity, and $N$ distinct nonzero integer vectors have total length $\gtrsim N^{3/2}$ by counting in disks. This proves the bound.

For a line factor project onto the horizontal axis along which its variation is larger. In this coordinate the graph of $Y$ on the line has bounded second derivative and second derivative at least $m^{-B}$. In any interval of length $c(KM)^{-1/3}$ the three-point determinant in this coordinate and $Y$ is bounded by $O(c^3/(KM))+O(m^{-\infty})$, using Taylor's theorem. It is an integer multiple of $1/(KM)$ and therefore zero for small $c$. But any three distinct samples have coordinate spacings at least $1/K$, so the second divided difference differs from that of the graph by $O(K^2m^{-\infty})$, impossible by the lower curvature bound. This gives $O(1+(KM)^{1/3})$ samples per line, including vertical lines by exchanging axes.

The initial square selection costs $O(m^{2\eta})$. Retain a most populated square before extracting the germ. With $2\eta<\ep/2$, an excess over $m^{2\kappa/3+\ep}$ would leave a fixed-power excess on one of the boundedly many factors, contradicting the line and curve bounds. We use this order of choices also for unequal scales.
\subsection{Verification on the phase graphs}
Use the boxes and $Y$ of Section~\ref{lines}, but now take independent variables
\[
 X=k/k_0,\qquad Z=(k+n)/k_0,\qquad K=k_0,\quad M=m/(\pi V(U_0)).
\]
Thus $Z-X$ stays bounded away from zero and $Z$ stays bounded. As there, $S=O_C(T)$ and the divisors meet the required bounds. Shrink all three axes as in Section~\ref{coords} and extract limiting centers. At bounded $T/U$ the same phase expansions as in Section~\ref{lines} hold on a fixed bidisk: the normalized index gaps are now $X,Z-X$, and their sum is $Z$. Gap ratios stay bounded away from zero there. Vertical transversality gives a holomorphic graph converging locally uniformly to $\lambda^{-1}\log F(X,Z)$ up to an additive constant.

If $A_0/m$ stays bounded, $F$ is a positive sum of three terms with affine real exponents and denominators $XZ,X(Z-X),(Z-X)Z$, respectively. The Hessian of each logarithm is positive definite, since the two denominator forms are linearly independent. The Hessian of the logarithm of the sum is their weighted mean plus the positive semidefinite covariance of their gradients. If $A_0/m$ diverges, the two exponentially suppressed terms still vanish uniformly on the bidisk, and $F$ is proportional to $1/(XZ)$ or to $g(X)g(Z)$ with
\[
 g(t)=\frac{(1+ct)^2}{(1+ct)^2-1},\qquad c>0 .
\]
Here $(\log g)''=2c^2(3v^2-1)/(v^2(v^2-1)^2)>0$ for $v=1+ct$. Hence holomorphic convergence gives the curvature bound in all bounded-ratio cases. The limit graph is nonalgebraic: on a generic fixed $Z$ slice the first case has an uncancelled pole in $F$ at $X=0$, and the other cases have a nonconstant rational factor. A polynomial relation would specialize to a nonzero relation on such a slice, contradicting logarithmic continuation. Normalizing $P_m$ to coefficient norm one and passing to a nonzero limit proves the second condition using $P_m(X,Z,f_m)$.

\paragraph{The flattening graph.}
For $T/U\to\infty$ retain the principal equation of Section~\ref{lines}. On fixed complex disks about the centers put
\[
 x_0=I_0/k_0,\qquad x_1=x_0/X,\quad x_2=x_0/Z,\qquad
 w_i=w_0/x_i^2,\quad w_0=(I_0/(c_m m))^2 .
\]
Here $I_0=I(U_0)$ and $j(Y)=I(U)/I_0$. Use the exact ratio formula of Section~\ref{lines} separately for the two gaps from $U$, with $B_i=1+x_i j(Y)$ in place of $B_T,B_S$. Treat $x_1,x_2,w_1,w_2$ as independent. The principal root is a bounded holomorphic function $Y=K_m^*(x_1,x_2,w_1,w_2)$ on a fixed polydisk by the implicit function theorem. Its limit at $w_1=w_2=0$ is
\[
 \frac1\lambda\log\left(\frac{(1+x_1)^2}{1+2x_1}
                         \frac{(1+x_2)^2}{1+2x_2}\right).
\]
At $x_1=x_2=0$ the root is independent of $w_1,w_2$, and the first derivatives in the $x_i$ vanish there for all $w_i$, since each ratio $U_0/(t+B)$ carries $x_i^2$. Thus after the displayed substitutions
\[
 \frac{f_m(X,Z)-K_m^*(0,0,0,0)}{x_0^2}
 \longrightarrow \lambda^{-1}(X^{-2}+Z^{-2})
\]
locally uniformly, by Taylor expansion and $w_i=o(1)$. The limiting Hessian is positive definite and $x_0\gtrsim m^{-1/144}$. This supplies polynomially bounded inverse curvature. The remote terms give superpolynomially small errors at samples as in Section~\ref{lines}.

\paragraph{An order bound for the logarithmic slices.}
The following argument also applies to the unequal scales in Section~\ref{unequal}. Put
\begin{equation}\label{logorder}
 \mathcal J_d=2(3d)^2+7(3d).
\end{equation}
For $c\ge0$ let $F_c$ be the germ at zero
\[
 F_c(x)=\lambda^{-1}\log\left(\frac{(1+x)^2}{1+2x}
                                      \frac{(1+cx)^2}{1+2cx}\right).
\]
For any nonzero polynomial $H(x,Y)$ of total degree at most $3d$, the order at zero of $H(x,F_c(x))$ is at most $\mathcal J_d$. Indeed the rational argument has expansion $1+(1+c^2)x^2+O(x^3)$ and is nonconstant. Continuation about a zero or pole gives infinitely many logarithmic values at a generic base point, excluding any polynomial identity. Write $F_c'=A/B$, where $B=(1+x)(1+2x)(1+cx)(1+2cx)$ and $\deg A\le3$. These bounds also hold for $c=0$ and coincident factors.

Consider an irreducible complex factor $H_1$ of degree $n$ with positive order $r$ on the germ. If independent of $Y$ its order is at most $n$. Otherwise set $V=B\partial_x+A\partial_Y$. The restriction of $VH_1$ has order exactly $r-1$ since $B(0)=1$. Thus $H_1$ cannot divide $VH_1$. The nonzero resultant in $Y$ has degree in $x$ at most $2n(n+3)$ by the Sylvester determinant, since $\deg VH_1\le n+3$. Its expression as a polynomial combination of the two inputs (by the adjugate matrix) shows its order is at least $r-1$ after substitution. Hence $r\le 2n^2+7n$. Adding over factors with multiplicity gives \eqref{logorder}.

\paragraph{Comparable scales and the surviving coefficient.}
For condition 2 substitute $X=x_0/x_1,Z=x_0/x_2$ in $P_m$, multiply by $(x_1x_2)^d$ and normalize the maximum coefficient in $(x_1,x_2,Y)$ to one. The substitution takes $X^i Z^k Y^h$ to $x_0^{i+k}x_1^{d-i}x_2^{d-k}Y^h$ before normalization. It is injective with total degree at most $3d$. Extract $Q_m\to Q\ne0$. For a generic positive $c$ near one the restriction $Q(x,cx,Y)$ is nonzero. The limiting height on that slice at $w_1=w_2=0$ is $F_c$. Consequently in the composition $Q_m(x_1,x_2,K_m^*)$ some coefficient of $x^\alpha w^0$ has nonzero limit with $j=|\alpha|\le \mathcal J_d$. Here the Taylor coefficients converge by holomorphic convergence on smaller disks at $w=0$.

Keep total $x$ degree and total $w$ degree each at most $j$. With $\xi=(1/X,1/Z)$, the discarded terms on a smaller fixed bidisk are
\[
 O(x_0^{j+1}+(w_0/x_0^2)^{j+1})=o(x_0^j).
\]
Indeed the bounds of Section~\ref{lines} suffice, as do the weaker $x_0\gtrsim m^{-1/24}$ and $w_0/x_0^2=O(m^{-11/12})$ used below. A retained term indexed by $(a,b)$ contributes to $\xi^{a-2b}$. If $a-2b=\alpha$ then $|a|=j+2|b|$, so only $(\alpha,0)$ contributes. The maximum absolute Laurent coefficient $C_m$ therefore satisfies $C_m\gtrsim x_0^j$. Normalize the exact composition by $C_m$ and multiply by $(\xi_1\xi_2)^{2j}$. The retained polynomial has degree at most $5j$, since $|a|\le j$. Its maximum coefficient modulus is one. Extracting its coefficients gives a nonzero polynomial limit for the exact normalized functions, since the normalized tail tends to zero. Inversion is locally biholomorphic at the center, so the order of this limit germ is at most $5j$.

At a sample the normalized $Q_m$ vanishes at the actual height, and its height derivative is uniformly bounded on a fixed smaller box by the coefficient normalization. Thus a height error $e_m$ gives sample values $O(m^{\mathcal J_d/24}e_m)$ after the remaining normalization. The discarded Taylor terms are used only to prove convergence. They are never added to the error at samples.

\sect{Unequal gaps and projected curves}\label{unequal}
The estimates here are local. Write $l=k+n$, $K=k_0$, $L=l_0$ when using different scales for the two gap coordinates. Unless explicitly changed, take $Y$ as in Section~\ref{lines}. We start with $T\le m^{13/12}$, $S\le m^{13/8}$, $U\asymp m\ell$, $p/U=o(1)$ and an inverse-power lower bound for $L(p)$. We verify changes of scale separately where these estimates are applied.
\paragraph{Transfer to comparable gaps.}
We isolate the hypotheses needed from the reduction. The estimates for projected factors used in the proof are established independently below.

\begin{lemma}[Comparable gaps in the wider range]\label{transfer}
Fix $C\ge1$ and the constants in $U\asymp m\ell$. Fix an ordinary first position $p$ with $p/U=o(1)$ and $L(p)\ge m^{-H}$ for fixed $H$. Consider ordered ordinary sites $p<U<T<S$ above $u$ in the original coordinate, with
\[
 T\le m^{13/12},\qquad C^{-1}\le n/k\le C,\qquad
 F_2+F_3+F_4=1,\qquad F_i=a_iL(t_i)/L(p)>0 .
\]
For any fixed $\ep>0$ the number of such triples is at most $m^{1/3+\ep}$ for sufficiently large even $m$. The little-oh condition is understood along sequences, uniformly for a prescribed vanishing upper bound on $p/U$.
\end{lemma}
\begin{proof}
The phase formula gives $I(S)\le(1+C)I(T)$, hence $S=O_C(T)$ by inversion. For the application above, the ordered original index differences have this same interpretation: the increasing phase index up to $(1+C)I(T)=o(m)$ still lies in the endpoint disk. Thus the fourth position is ordinary and below the cutoff $m^{13/8}$ in scaled distance. The signs and baseline equation give the positive balance. Neither an affine relation between the gaps nor a bound on its intercept is assumed.

Use the two independent variables of Section~\ref{surface}, with $K=k_0$ on both axes. Put $I_0=I(U_0)$ and $M=m/(\pi V(U_0))$. Then
\begin{equation}\label{transfersteps}
 I_0\asymp\sqrt{m\ell},\qquad M\asymp m/I_0,\qquad
 K\lesssim m^{13/24},\qquad Z-X\asymp 1 .
\end{equation}
The last comparison holds on the real box, with the difference bounded away from zero on a smaller complex neighborhood. There are only subpower many dyadic boxes, intervals of length $m$ for $U$, and shrinking subdivisions as in Section~\ref{coords}.

If $T/U$ stays bounded, $K=O(I_0)$ and $D\asymp A$ by phase inversion (here $D=S-T$). In the bounded $A_0/m$ case the three central shares stay positive in the limit by the gap comparisons and bounded exponential shifts. For divergent $A_0/m$ the last two terms vanish on a smaller bidisk. These are exactly the two logarithmic limits of Section~\ref{surface}: the use of localization in Section~\ref{lines} is supplied by $p/U=o(1)$. The equation is exact, with negative vertical derivative bounded away from zero. The limiting Hessian is positive definite and the nonalgebraic slice gives the nonzero composition required there.

If $T/U$ diverges, $K/I_0\to\infty$. The tail is smaller than every inverse power at samples by Section~\ref{far}, since division by $L(p)$ costs at most $m^H$. With $x_0=I_0/K$ and $w_0=(I_0/(c_m m))^2$,
\[
 x_0\gtrsim m^{-1/24},\qquad
 w_0/x_0^2=O(m^{-11/12}),\qquad
 (w_0/x_0^2)^{j+1}/x_0^j=O_j(m^{-(21j+22)/24}).
\]
Thus the Laurent normalization of Section~\ref{surface} works for every fixed $j$. Its loss at samples is at most a constant times $m^{\mathcal J_d/24}$. Moreover, holomorphic convergence after division by $x_0^2$ gives convergence of the Hessians on smaller disks to the diagonal matrix with entries $6/(\lambda X^4),6/(\lambda Z^4)$. This gives both curvature bounds needed below.

In either case the two determinants of Section~\ref{surface} produce a bounded-degree plane polynomial on a retained square. For a nonlinear factor, \eqref{curvegrid} below costs at most
\[
 (13/24)(25/49)=325/1176<1/3
\]
in the exponent. For a line put $\rho=\min(1,I_0/K)$. The preceding Hessian bounds give directional second derivatives between positive multiples of $\rho^2$ in every direction of maximum norm one, along the extracted sequence. By \eqref{linestep} below, $\Delta\ge1/K$. The divided difference error is $O(K^2 e_m)=o(\rho^2)$ for the actual height error $e_m$, which is zero or smaller than every inverse power. Each collinear piece therefore contains at most two points. The number of pieces is
\begin{equation}\label{linebudget}
 O(1+(\rho^2 KM)^{1/3})=O(1+m^{1/3}),\qquad
 \rho^2 KM=I_0M\min(K/I_0,I_0/K)\lesssim m .
\end{equation}
This uses the upper curvature bound as well as the lower one. Retain a most populated square with $2\eta<\ep/2$ before extraction. Its boundedly many factors cannot accommodate a fixed-power excess after the subpower subdivisions. This proves the lemma.
\end{proof}

\subsection{Two variants of the surface argument}
Allow distinct horizontal divisors $K,L$ and vertical divisor $M$, bounded by fixed powers. Both determinant estimates in Section~\ref{surface} use the maximum divisor, changing only the required fixed degrees. Here $X,Z$ denote the normalized horizontal coordinates, in that order, and $Y$ the height. We have $K\le m^{13/24+o(1)}$, $L\le m^{13/16+o(1)}$ and $M\le m^{1/2+o(1)}$. Translation of the lattices is harmless. We refine the last step after the plane polynomial on the retained square has been selected. Its degree $D$ is now fixed, so all constants depending on $D$ in the following cuts are independent of $m$ along this subsequence.

\paragraph{Nonlinear projected factors.}
Let $P(X,Z)$ be an irreducible real factor of degree between 2 and the fixed bound $D$. Put $B=\max(2,K,L)$. We prove a bound
\begin{equation}\label{curvegrid}
 O_D(B^{25/49}\log(2B))
\end{equation}
for the projected grid points in a bounded box, uniformly in the coefficients. This is the elementary determinant method on a plane curve. Choose a quadratic monomial dividing the leading monomial of $P$ in graded lexicographic order. Use all monomials of degree at most 24 except multiples of this quadratic. They form a lower set with two elements of each positive degree through 24. Thus
\[
 h=49,\qquad Q=\binom{49}{2}=1176,\qquad
 D_*=2\sum_{j=1}^{24}j=600 .
\]
No nonzero polynomial on this set is divisible by $P$, by the leading monomial of a product. The lattice determinant at $h$ grid points is zero or has modulus at least $B^{-D_*}$ by triangular translation.

\paragraph{Uniform cuts including singular fibers.}
If $P$ depends only on $X$, irreducibility over the reals and degree at least two exclude real points. Otherwise put $W=P_Z$ and $\mathcal T=W\partial_X-P_X\partial_Z$. Along a regular graph with $W\ne0$ differentiation is $\mathcal T/W$. For any selected monomial $u$ set $N_0=u$ and use
\begin{equation}\label{cutrec}
 N_{j+1}=W\mathcal T N_j-2jN_j\mathcal T W,\qquad
 u^{(j)}=N_j/W^{2j}.
\end{equation}
The quotient rule proves the identity without cancellation of common factors. Since $\mathcal T$ raises total degree by at most $D-2$, nonzero numerators through order 49 have degree at most $A_D=24+49(2D-3)$.

Cut the horizontal axis at the box endpoints, at the roots of $P$ restricted to the two horizontal edges, and at real zeros of the resultants in $Z$ of $P$ with $W$ and with each $N_j$ for $2\le j\le49$ not divisible by $P$. Neither edge is a component. The resultant with $W$ is nonzero by irreducibility in characteristic zero. For the others use primitivity in $Z$ and coprimality over $\mathbb R(X)$. Zero numerators are skipped. A resultant with a polynomial of degree at most $A$ has $X$ degree at most $2DA$ by the Sylvester determinant. Hence the number of cut abscissae is at most
\[
 C_D=2+2D+2D(D-1)+49\cdot48\cdot2DA_D .
\]
Each cut fiber has at most $D$ points since a vertical component is impossible. This accounts for all singular points, including isolated real points. Between consecutive cuts the simple roots in the box are ordered smooth graphs, at most $D$ in number. Indeed the implicit function theorem continues each local branch, and compactness in the closed vertical interval prevents loss of a branch except at a multiple root or a boundary crossing. No separation of the cuts or lower bound on $|W|$ is needed. On each graph every derivative of orders 2 through 49 has constant sign or vanishes identically. Thus orders 1 through 48 are monotone.

On a piece let $r$ be the distance to the nearer endpoint in the $X$ coordinate. For a restricted monomial $u$, $|u^{(j)}|\lesssim_j r^{-j}$ for $1\le j\le48$. To see this take forward and backward differences of order $j$ with step $r/(2j)$. After division by the step to power $j$, they give derivative values on either side by the mean value theorem. Both are bounded by the asserted quantity since $u$ is bounded. Monotonicity traps the central value between them, giving explicitly $(4j/r)^j\sup|u|$ as an upper bound. In particular this bound uses no extension across a singular endpoint.

Within distance $1/B$ of the endpoints there are at most $2(1+\lfloor K/B\rfloor)\le4$ grid abscissae per graph by the spacing $1/K$. This also covers any entire piece shorter than $2/B$. Split the rest into $O(\log(2B))$ intervals where $r$ is comparable to the interval scale $R_0$, of length $O(R_0)$. On subintervals of length at most $\gamma R_0 B^{-D_*/Q}$, Newton divided differences of the rows give the determinant bound
\[
 O\left(R_0^{-Q}\prod_{i<j}|X_i-X_j|\right)
 \le O(\gamma^Q B^{-D_*}).
\]
Indeed the row of order $j$ is bounded by the supremum of the $j$th derivatives divided by $j!$. Taking fixed $\gamma$ small forces rank deficiency on each subinterval. There is therefore a nonzero polynomial in the chosen space through all its points, including when there are fewer than $h$ points. Coprimality with $P$ bounds the intersections by $O_D(1)$. This proves \eqref{curvegrid}. The projection is injective by the graph error and lattice spacing, so the exponent is at most
\[
 (13/16)(25/49)=325/784<5/12 .
\]

\paragraph{Projected lines.}
We work with the primitive integer direction to avoid dividing by a small projected velocity. A line with fewer than two projected samples costs at most one by injectivity. Otherwise multiply differences in $(X,Z)$ by $K,L$ respectively. Divide one resulting nonzero integer vector by the greatest common divisor of its absolute entries to obtain $(a,b)$. Every other integer difference is an integer multiple of this vector by coprimality. Put
\begin{equation}\label{linestep}
 \Delta=\max(|a|/K,|b|/L),\qquad
 \omega=(a/K,b/L)/\Delta .
\end{equation}
Relative to one projected sample the points are $t\omega$ with $t\in\Delta\mathbb Z$ and $\|\omega\|_\infty=1$. Hence the determinant with columns $1,t,Y$ is a multiple of $\Delta/M$, even on translated lattices. On a parameter interval of length $h_0\le1$, subtract the affine Taylor part of the height. If the directional second derivative has absolute value at most $C_2$, the determinant is
\[
 O(C_2 h_0^3)+O(h_0 m^{-\infty}).
\]
The smallest possible $\Delta$ is bounded below by $1/\max(K,L)$, so the error is negligible against the lattice step. A small absolute constant times $(1+(C_2M/\Delta)^{1/3})^{-1}$ suffices for the interval length. All triples then have zero determinant and the samples lie on a single affine line in space on that interval.

If $X$ varies, $a\ne0$ and $\Delta\ge1/K$, even along sequences with $|\omega_X|\to0$. The uniform second derivative bound therefore gives $O(1+(KM)^{1/3})$ intervals, of exponent at most $25/72$. If $X$ is constant, primitivity gives $|b|=1$, so $\Delta=1/L$. We now denote the scale ratio in the charts by $b$ again.

If $X$ is constant and $L\le m^{1/2+o(1)}$, use $(Z,Y)$ at cost exponent $1/3$. For the unequal gaps still under consideration, the only larger second divisor occurs with $S/U\to\infty$ and $L=l_0$ in the charts below, after extraction. There $b=I_0/L$ and the expansions below give $|\partial_Z^2 f_m|\lesssim b^2$. This follows from the $x_2^2$ factor in the divergent third-position chart and the explicit $b^2$ factor in the larger second-gap chart, by Cauchy estimates on smaller disks. The determinant bound becomes $O(b^2 h_0^3)+O(m^{-\infty})$ against the step $1/(LM)$. Thus the cost is $O(1+(LMb^2)^{1/3})$, again of exponent at most $1/3$ since $I_0\asymp\sqrt{m\ell}$ and $L\gtrsim I_0$.

For a lower Hessian bound $m^{-B_0}$, the second divided difference in $t$ of the true graph is at least $m^{-B_0}/2$ since $\|\omega\|_2\ge1$. At three distinct samples, errors bounded by $e_m=O(m^{-\infty})$ perturb it by at most $3e_m/\Delta^2$ by the interpolation formula. Hence at most two samples occur on each collinear piece in this case.

For exact graphs we also use the following variant. When two or more samples occur the affine height has bounded slope in $t$ by the first derivative bound. It suffices that along any sequence of such lines the graph minus the affine ordinate, after scalar normalization and further extraction, converges holomorphically to a nonzero germ about a sample center. The argument principle then bounds the number of exact intersections in the shrinking box. The complex parameter disk can be fixed independently of direction since the velocity has maximum norm one.

\subsection{Very distant last position}
First suppose $S>m^{13/8}$. Use $X=k/k_0$. Sending $S$ to infinity gives
\[
 (1+g/A)L(U)+(g/A)L(T)=L(p).
\]
When $T/U$ diverges omit the second term as well. At samples the relative error is $O(m^{-5/8+o(1)})$: the first correction differs from one by $O(U/S)$ and the second is needed only for bounded $T/U$. All omitted remote weights have superpolynomial decay. The vertical log derivative of the retained sum is negative and bounded away from zero locally by phase inversion. Thus the vertical error has the same order.

For bounded $T/U$, pass to $k_0/I(U_0)\to c$. If $A_0/m\to b<\infty$, the limiting graph up to a constant is
$\lambda^{-1}\log((1+e^{-\lambda b X})/X)$.
If $A_0/m\to\infty$, it is $\lambda^{-1}\log g_c(X)$, with $g_c$ the function $g$ of Section~\ref{surface} for $c>0$ and $g_0(X)=1/X$. Indeed divide by the central sum, use $p/U=o(1)$ and integrate the inverse phase derivative across $k$. In the latter case the second term vanishes holomorphically as in Section~\ref{lines}. All limits have strictly positive second derivative. For divergent $T/U$, the one-factor version of the flattening calculation in Section~\ref{surface} gives $X^{-2}/\lambda$ after subtraction of a constant and division by $(I(U_0)/k_0)^2$. This uses the principal root alone. In all cases the graph has bounded derivatives and curvature at least $c_1m^{-1/12}$ on a smaller interval.

\paragraph{Counting near integers.}
We give the exponential sum estimate used here. Write $e(x)=\exp(2\pi i x)$ and let $\|x\|$ denote distance to the nearest integer. On a real interval of length $O(K)$, $K\ge1$, suppose a real twice continuously differentiable function $F$ satisfies
\[
 cR/K^2\le F''\le CR/K^2,\qquad R>0 .
\]
For integers $H\ge2$ the number of integers $k$ there with $\|F(k)\|\le1/(2H)$ is
\begin{equation}\label{nearint}
 O\left(K/H+\sqrt{HR}+K/\sqrt{HR}\right).
\end{equation}
The constants depend only on the interval length factor and $c,C$.

Indeed for $1\le j<H$ put $G=jF$, $\Lambda=jR/K^2$. The second derivative estimate is
\[
 \left|\sum_k e(G(k))\right|\lesssim K\sqrt{\Lambda}+1/\sqrt{\Lambda}.
\]
For $\Lambda\ge1/16$ use the trivial bound. Otherwise set $\rho=\sqrt{\Lambda}$. The increasing derivative $G'$ has range of length $O(K\Lambda)$. Its inverse images within $\rho$ of integers comprise $O(1+K\Lambda)$ intervals each of length $O(\rho/\Lambda)$. Bound the integer points there trivially. On each complementary interval $G'$ stays between $n+\rho$ and $n+1-\rho$ for some integer $n$. Consecutive differences $u_k=G(k+1)-G(k)$ for integer pairs inside are increasing in that same range. Sum
\[
 e(G(k))=\frac{e(G(k+1))-e(G(k))}{e(u_k)-1}
\]
by parts, allowing one endpoint per interval. The reciprocal has size and total variation $O(1/\rho)$ since it is $-1/2-(i/2)\cot(\pi u_k)$. This proves the estimate. Finally the nonnegative kernel
\[
 H^{-2}\left|\sum_{r=0}^{H-1}e(rx)\right|^2
\]
is at least $4/\pi^2$ for $\|x\|\le1/(2H)$ by the sine formula. Its Fourier coefficients are at most $1/H$ and vanish for $|j|\ge H$. Summing the preceding bounds proves \eqref{nearint}.

\subsection{Divergent third position within the phase disk}
Suppose $T/U\to\infty$ and $S\le m^{13/8}$. Use $X=k/k_0$, $Z=l/l_0$, with divisors of exponents at most $\kappa,13/16$. Use the principal graph of Section~\ref{surface}, with
\[
 I_0=I(U_0),\quad a=I_0/k_0,\quad b=I_0/l_0,\quad
 x_1=a/X,\quad x_2=b/Z,\qquad w_i=w_0/x_i^2 .
\]
Now $b\le a\to0$ and $w_0/b^2=O(m^{-3/8})$. The independent-variable implicit root there satisfies
\[
 K_m^*=K_m^*(0)+x_1^2 C_{1,m}(x_1,w_1)+x_2^2 C_{2,m}(x_2,w_2)+x_1^2x_2^2 E_m^* .
\]
Indeed setting either $x_i=0$ removes its whole factor including $w_i$, and taking one derivative there gives zero. The analytic coefficients are uniformly bounded on smaller disks and $C_{i,m}(0,0)\to1/\lambda$. After substitution the diagonal second derivatives divided respectively by $a^2,b^2$ tend to $6/(\lambda X^4),6/(\lambda Z^4)$, and the mixed derivative is $O(a^2b^2)$. This gives a polynomial lower bound for the Hessian.

Put $x=a/X$, $v=Z/X$, $\rho=b/a$, $w=w_0/(\rho^2 x^2)$. Then
\[
 (x_1,x_2,w_1,w_2)=(x,\rho x/v,\rho^2 w,v^2w).
\]
Use independent $x,w$ near zero and $v$ near one. Substitute $(X,Z)=(a/x,av/x)$ in the determinant polynomial, multiply by $x^d$ and normalize in $(x,v,Y)$. The substitution is injective. At $w=0$ the limiting graph is the logarithm divided by $\lambda$ of
\[
 \frac{(1+x)^2}{1+2x}\frac{(1+\rho_* x/v)^2}{1+2\rho_* x/v},\qquad \rho_*=\lim\rho .
\]
For generic fixed positive $v$ near one the limiting normalized polynomial in $(x,Y)$ is nonzero. Indeed the image of $X^i Z^k Y^h$ before normalization is $a^{i+k}x^{d-i-k}v^kY^h$, and the normalized coefficient vector has a nonzero subsequential limit. The slice has degree at most $2d$ and limiting height $F_c$ with $c=\rho_*/v$, including zero. By \eqref{logorder} some coefficient of $x^j w^0$ has a nonzero limiting value on this slice with $j\le \mathcal J_d$.

Truncate the independent powers of $x,w$ through $j$ each. In the composition before the substitution of $x,w$, a term of $x$ degree $r$ and $w$ degree $s$ has Laurent exponents in $v$ between $-r$ and $d+2s$. Indeed a power of $x_2$ contributes the opposite power of $v$, a power of $w_2$ contributes twice its power, and the polynomial contributes between zero and $d$. No negative power of $\rho$ enters these coefficients. For $\xi=1/X$ the actual substitution is
\[
 x=a\xi,\qquad w=(w_0/b^2)\xi^{-2}.
\]
The tail is $O(a^{j+1}+(w_0/b^2)^{j+1})=o(a^j)$ since $a\gtrsim m^{-1/24}$ and $w_0/b^2=O(m^{-3/8})$. Only $(r,s)=(j,0)$ can give $\xi^j$. Its coefficient as a Laurent polynomial in $v$ has norm at least a constant times $a^j$, by evaluation on the fixed slice and the bounded range of exponents. Divide the exact composition by the largest absolute coefficient of the retained Laurent polynomial in $(\xi,v)$ and multiply by $\xi^{2j}v^j$. The two degrees are at most $3j,d+3j$ after clearing. The normalized tail vanishes in the limit. Thus after extraction the limit is a nonzero polynomial of total degree at most $d+6j$ in coordinates locally invertible at the center. The sample error is $O(m^{\mathcal J_d/24}e_m)$ by the same height derivative argument as for comparable scales. Only the original lattice axes enter the determinants.

\subsection{The larger second gap}
Suppose $T/U$ is bounded and $n/k\to\infty$. Continue with $X=k/k_0,Z=l/l_0$, $l=k+n$ and $S\le m^{13/8}$. Write $R_V=(S-p)/(S-V)$ for $V=U,T$. The first two contributions remaining after division by $L(p)$ are
\[
 F_2=(1+g/A)L(U)R_U/L(p),\qquad
 F_3=(g/A)L(T)R_T/L(p).
\]
These are the two terms of the very distant equation with their corrections restored. Let $H(X)$ denote the positive horizontal factor from that equation, up to normalization.

\paragraph{Bounded $S/U$.}
Here $k_0/I_0\to0$, $T/U\to1$ and $A/D\to0$ by integrated phase inversion. We have exactly
\begin{equation}\label{largeratios}
 \frac{F_4}{F_3}=\frac{A(T-p)}{(S-U)(S-p)}\frac{L(S)}{L(T)},
 \qquad \frac{R_T}{R_U}=1+\frac{A}{D}.
\end{equation}
On smaller fixed complex disks about the central sample, $l_0Z-k_0X$ stays comparable in modulus to $l_0$, and the phase integrals keep $A,D$ comparable to their central values with positive real parts. The weight quotient is bounded by Section~\ref{phase}: its polynomial prefactor stays bounded and the exponential has real exponent $-\lambda_m\Re D/m+o(1)$. Thus $F_4/F_3=O(A_0/D_0)=o(1)$ there. We retain $F_4$ in the exact equation at samples. This estimate is used only for passage to the limit.

Put $c=\lim l_0/I_0$. If $c=0$, $(S-U)/(S_0-U_0)\to Z$ by the integrated phase derivative. Otherwise $S/U\to(1+cZ)^2$. In either case the normalized correction tends to $g_c(Z)/g_c(1)$ with $g_0(Z)=1/Z$. The sum $F_2+F_3$ thus has the same normalized limit as the product of the distant sum and $R_U$. The vertical derivative of the limiting sum is $-\lambda$ at the central root. Simple-root inversion gives the limiting height
\[
 \lambda^{-1}\log\frac{H(X)g_c(Z)}{H(1)g_c(1)} .
\]
Both diagonal Hessian entries are positive and the mixed entry vanishes. Nonalgebraicity follows on the $Z$ slice.

\paragraph{Divergent $S/U$.}
Now $S/(m\ell)\to\infty$. The fourth term at real samples is $O(m^{-\infty})$ by the weight tail, polynomial interpolation bounds and the inverse-power lower bound for $L(p)$. Keep both corrections exactly. Put $b=I_0/l_0$, $x=b/Z$, $w=w_0/x^2$. In the ratio formula of Section~\ref{surface} write $U_0/(S+B)=x^2 J_m(x,w,Y)$. The coefficient is uniformly holomorphic near zero and $J_m(0,0,Y)\to1$ since $U_0/(m^2w_0)\to1$. Thus
\[
 R_V=1+x^2\frac{(V-p)J_m/U_0}{1-x^2(V+B)J_m/U_0}.
\]
Treating $x,w$ as independent, the implicit root at $x=0$ is the distant root $f_m^0(X)$ for every $w$. Its first $x$ derivative vanishes. Consequently the retained graph is
\[
 f_m(X,Z)=f_m^0(X)+b^2 Z^{-2} C_m(X,b/Z,w_0 Z^2/b^2)
\]
with bounded analytic coefficients. At $x=w=0$ the limiting coefficient is $1/\lambda$. Indeed the first correction has quadratic coefficient $(U-p)/U_0\to1$ in the limit. The second has $(T-p)/U_0\to1$ whenever $A_0/m$ stays bounded, and otherwise its share vanishes uniformly. The limiting vertical derivative at the root is $-\lambda$. Simple-root inversion transfers the fourth-term error to the sample heights.

Since $w_0/b^2=O(m^{-3/8})$, Cauchy estimates on smaller disks give
\[
 b^{-2}\partial_Z^2 f_m\longrightarrow 6/(\lambda Z^4),\qquad
 \partial_X\partial_Z f_m=O(b^2).
\]
The $X$ curvature stays positive, so the Hessian determinant and smaller eigenvalue are comparable to $b^2$ on a smaller real box. Here $b^2\gtrsim m^{-5/8}$ by $l_0\lesssim m^{13/16}$ and $I_0\asymp\sqrt{m\ell}$. This gives both the lower bound for the three-point test and the upper bound used on vertical projected lines. For condition 2 use the limiting height $\lambda^{-1}\log(H(X)/H(1))$, independent of $Z$.

\subsection{The smaller second gap}
It remains to take bounded $T/U$ and $n/k\to0$. Now $S/U$ is bounded and $D/A\to0$. The graph is exact. Use $t=k/k_0-1$, $Z=n/n_0$, $r=n_0/k_0$, $B_*=A_0/m$. When $B_*$ stays bounded, terms 3 and 4 dominate term 2 by the interpolation ratios, $D/m\to0$, and their limiting horizontal factor is proportional to
\[
 e^{-\lambda b t}/((1+t)Z),\qquad b=\lim B_* .
\]
Indeed $A/A_0\to1+t$ and $D/D_0\to Z$ by the inverse phase derivative. The logarithm has positive definite Hessian and is nonalgebraic. We may therefore take $B_*\to\infty$. Write $h=1/B_*$, so $h^{-1}=O(\ell)$. At the central sample let $q=(F_3+F_4)/F_2$. Direct division gives
\[
 q\asymp r^{-1}\exp(-\lambda_m B_*) .
\]
Here $g/(T-p)$ and $T/U$ are bounded above and below, $A/D\asymp1/r$, and $F_4/F_3$ is bounded. We use the two vertical coordinates in Section~\ref{comparable}, each corresponding to a translated lattice. For clarity, at the $U$ center let $J=I(U_0)$ and $K=k_0$. Under the shift $k=K(1+hX)$, holding the vertical coordinate at $U$ fixed, phase inversion gives
\[
 T-T_0=\pi V(T_0)(KhX+I(U)-J)+o(m).
\]
The corresponding formula holding the vertical coordinate at $T$ fixed is
\[
 U-U_0=\pi V(U_0)(I(T)-I(T_0)-KhX)+o(m).
\]
These expansions hold on fixed bounded complex disks since $Kh\asymp m/\sqrt{U_0}$ and the relative variation of the inverse derivative is $O(1/\ell)$. In both charts $D/D_0=Z(1+o(1))$ by integration across the second gap. When $r/h=o(1)$ both $D_0/m$ and $D/m$ tend to zero there. This justifies taking the same exponential limit for terms 3 and 4 in the transition charts below.

The local variable $X=t/h$ where used below has divisor $hk_0$ of exponent at most $1/2$ and tending to infinity. The preliminary logarithmic subdivisions suffice.

\paragraph{Small central ratio.}
Take $q\to0$ and the vertical index at $U$. The reduced root retaining only $F_2$ is $f_m^0(t,rZ)$, holomorphic on a fixed bidisk at zero. This follows since the two index gaps from $U$, divided by $k_0$, are $1+t$ and $1+t+rZ$. The limiting root up to a constant is
\[
 \lambda^{-1}\log\big(g_c(1+t)g_c(1+t+rZ)\big),\qquad c=\lim k_0/I_0,
\]
where $rZ$ here denotes the independent second argument. Its Hessian in those arguments is positive definite. 
For the fixed first determinant degree $d\ge1$, define
\begin{equation}\label{gaporder}
 J=2d^2+5d,\qquad L=(d+1)(J+1)-1+2d .
\end{equation}
Here $J$ is a local order bound, distinct from the earlier central index. Write $F(t)$ for the limiting reduced height at second argument zero. Up to an additive constant it is $2\lambda^{-1}\log g_c(1+t)$. For $c>0$ its derivative is
\[
 F'(t)=\frac{-4}{\lambda(1+c(1+t))(1+t)(2+c(1+t))}.
\]
This holds also for $c=0$ with $g_0(x)=1/x$. Thus for any nonzero polynomial $H(t,Y)$ of degree at most $d$, the order of $H(t,F(t))$ at zero is at most $J$. Indeed the nonconstant rational argument excludes a polynomial identity by logarithmic continuation. The resultant proof of \eqref{logorder} now uses a denominator of degree at most three, nonzero at zero, and a constant numerator. For a factor of degree $n$ the differentiated polynomial has degree at most $n+2$, giving order at most $2n(n+2)+1\le 2n^2+5n$. Sum with multiplicities.

After extraction there are two cases. If $r\ge h^{J+1}$, work on fixed disks in $t,Z$ at $0,1$. There $F_3+F_4=O(r^{-1}e^{-c_2/h})$ at bounded heights for some $c_2>0$ by the integrated gap estimates. The exact height differs from the reduced one by less than every power of $h$, including fixed derivatives on smaller disks. The reduced Hessian in $(t,Z)$ is bounded below by a constant times $r^2$ by the diagonal scaling $(1,r)$. The error is $o(r^2)$, and the lower bound is polynomial in $m$ since $r\ge1/k_0$. For condition 2 normalize the polynomial in $(t,Z,Y)$ and extract a nonzero limit. In its expansion in $Z-1$ take the first nonzero coefficient, of index at most $d$. After substitution of $F(t)$ that coefficient has order at most $J$. Thus the limit composition has order at most $d+J$ at $(0,1)$.

Now suppose $r<h^{J+1}$. In particular $r/h\to0$. On fixed small disks in $X,Z$ at $0,1$ we have
\[
 f_m(X,Z)=f_m^0(hX,rZ)+q E_m(X,Z),\qquad
 E_m\longrightarrow C e^{-\gamma X}/Z
\]
for $C,\gamma>0$. To verify this, $D_0/m=O(r/h)=o(1)$, the reduced height tends to zero, and on the reduced graph $D/D_0\to Z$. Varying $k$ by $hk_0 X$ changes $T$ by $m(\gamma/\lambda)X+o(m)$ after extraction, with positive finite coefficient since $\pi V(T_0)k_0\asymp A_0$. The inverse derivative varies relatively by $o(1)$ on this scale. All smooth position and large gap ratios tend to their central values. Thus $(F_3+F_4)/q$ tends to $e^{-\gamma X}/Z$ at the reduced root. The vertical derivative of $F_2$ tends to $-\lambda$, giving the assertion by implicit inversion. These comparisons are holomorphic on smaller disks by Section~\ref{phase}. The Hessian of $e^{-\gamma X}/Z$ is positive definite since its determinant is $\gamma^2 e^{-2\gamma X}/Z^4$. Adding the reduced Hessian gives a polynomial lower bound since $r=n_0/k_0\ge 1/k_0$.

\paragraph{Normalization for the smaller values of $r$.}
Rewrite the determinant polynomial as a polynomial in $(t,Z,Y)$ by $X=t/h$ and normalize its maximum coefficient modulus to one. This invertible change is made only after the lattice determinant. Extract $P_m\to P\ne0$. Write
\[
 P_m(t,Z,f_m^0(t,v)+u)=\sum_{i=0}^d u^i C_{i,m}(t,v,Z).
\]
The coefficients are uniformly holomorphic in $t,v$ on smaller fixed disks and polynomial in $Z$ of degree at most $d$. Fix a generic $Z$ near one so $P(t,Z,Y)$ is not identically zero. By \eqref{gaporder} some coefficient of $t^j$ in $C_{0,m}(t,0,Z)$ has nonzero limit there with $j\le J$. In particular its coefficient norm as a polynomial in $Z$ is bounded below.

Substitute $t=hX,v=rZ,u=qE_m$. In each $C_{i,m}$ set $v=0$ and truncate in $t$ through $j$. The resulting expression has the form $\sum_{i=0}^d B_{i,m}(X,Z)E_m^i$, where $B_{i,m}$ includes the factor $q^i$, and has degrees at most $j,d$ in $X,Z$. The total error is $O(r+h^{j+1})=O(h^{j+1})$ by Cauchy bounds, since $q\to0$ and $E_m$ stays bounded. The largest modulus $A_m$ among the coefficients of all the $B_{i,m}$ is at least a constant times $h^j$ from the coefficient of $X^j$ at $i=0$. There is no division by $q$ in this estimate. Divide the exact composition by $A_m$ and multiply by $Z^d$. The normalized truncation error is $O(h)$ and the values at assigned samples remain exactly zero. After extraction the limit is
\[
 \sum_{i=0}^d C^i Z^{d-i} B_i(X,Z)e^{-i\gamma X},
\]
where $i$ is an integer index and the limiting normalized polynomials are not all zero. For generic $Z$ distinct real exponential rates preclude cancellation by successive comparison along the positive real axis.

In powers of $Z-1$ this expression has degree at most $2d$. Each coefficient is annihilated by $\prod_{i=0}^d(\partial_X+i\gamma)^{j+1}$. The first nonzero coefficient therefore has order at most $(d+1)(j+1)-1$ in $X$, proving the total order bound $L$ in \eqref{gaporder}.

\paragraph{Comparable or large central ratio.}
Use $X=t/h$ and the vertical coordinate based at $T$. If $q$ stays bounded below then $r=O(e^{-c_3/h})$ and $D/m\to0$. For $q$ tending to a finite positive number the limiting equation is
\[
 a e^{\gamma X-\lambda'Y}+(1-a)e^{-\lambda Y}/Z=1
 \qquad(0<a<1,\ \gamma,\lambda'>0).
\]
Indeed at fixed $T$ the change of $U$ is a negative multiple of $mX$ to first order and its vertical derivative divided by $m$ tends to a positive constant. The other two terms have the common $1/Z$ factor as above. The limit graph is nonalgebraic by solving for $Z$ at fixed $X$ as a meromorphic function of $Y$ with infinitely many poles. A polynomial identity would contradict the nonzero leading coefficient in $Z$ at all but finitely many poles. No affine line lies on the graph: a varying $Z$ gives an uncancelled pole after affine substitution, and at constant $Z$ a sum of positive exponentials can be constant only if both exponents are constant. In fact one can use the ordinary curvature condition here. On an affine horizontal path with velocity $(v,w)$ write $y$ for the first derivative of the implicit height, $y_2$ for the second, and $A,B$ for the two positive terms in the limit equation. Differentiating twice gives
\[
 (\lambda' A+\lambda B)y_2=
 A(\gamma v-\lambda' y)^2+
 B\left((-\lambda y-w/Z)^2+w^2/Z^2\right).
\]
Vanishing forces $w=y=v=0$. This proves positive definiteness at the center, retained locally by holomorphic convergence. The nonalgebraic limit gives the composition condition.

If $q\to\infty$ the limiting graph is $-\lambda^{-1}\log Z$, which gives the composition condition. We verify the line variant for directions tending to horizontal, the only ones not already settled by this limit. Write $\epsilon_0=1/q$. Retaining terms 3 and 4 gives a root $G_m(t,Z)$ on fixed disks about $0,1$, converging up to a constant to
\[
 G(t,Z)=\lambda^{-1}\log(\Phi(t)/Z),\qquad
 \Phi(t)=
 \begin{cases}
 (1-\theta(1+t))^2/[1-(1-\theta(1+t))^2],&\theta>0,\\
 1/(1+t),&\theta=0,
 \end{cases}
\]
where $\theta=\lim(1-\sqrt{U_0/T_0})<1$. This is the reduced factor of Section~\ref{comparable} with $p/T_0\to0$, now including the variable gap $D/D_0\to Z$. On the scaled disks the exact root is
\[
 G_m(hX,Z)+\epsilon_0 E_m(X,Z).
\]
To justify the error scale let $H_m=F_3+F_4-1$, $J_m=F_2/\epsilon_0$ locally. At the central sample $J_m=q/(1+q)\to1$. On smaller fixed scaled disks these functions are bounded: the changes in $U,T$ are $O(m)$, the normalized gap ratios are bounded away from zero and the weight ratios have bounded complex modulus by Section~\ref{phase}. At the reduced root $\partial_Y H_m$ stays separated from zero. The implicit theorem with an auxiliary parameter multiplying $J_m$ therefore gives
\[
 E_m=-\frac{J_m(X,Z,G_m(hX,Z))}{\partial_Y H_m(X,Z,G_m(hX,Z))}
       + O(\epsilon_0)
\]
uniformly on smaller disks, by Taylor expansion in that parameter. When $Z\to1$ the reduced height tends to zero. The shift in $U$ at this root is $-\pi V(U_0)k_0hX+o(m)$, and the interpolation ratio for term 2 changes relatively by $o(1)$. Hence $E_m$ tends there to $\lambda^{-1}e^{\gamma X}$ with $\gamma=\lim\lambda_m\pi V(U_0)k_0h/m>0$ after extraction. The convergence is uniform for complex $X$ in a smaller disk and complex $Z$ approaching one.

Parameterize a line by $X=X_c+s$, $Z=Z_c+\sigma s$, with $X_c\to0,Z_c\to1,\sigma\to0$. Put $b=\max(h,|\sigma|)$ and pass to $(h,\sigma)/b\to(a_1,a_2)$ of maximum norm one. For directions with nonzero limiting $Z$ component the limit $-\lambda^{-1}\log Z$ has nonzero second directional derivative, so the ordinary line argument applies. For the horizontal limit we give a uniform bound on the order of contact.

\paragraph{Five derivatives suffice.}
Write $L(s)=G(a_1s,1+a_2s)$ in this paragraph, and let $v=1-\theta(1+a_1s)$. For $\theta>0$,
\[
 \lambda L'(s)=
 \frac{-2\theta a_1}{v(1-v^2)}-\frac{a_2}{1+a_2s}.
\]
For $\theta=0$ the first term is $-a_1/(1+a_1s)$. In either case the denominator is nonzero at zero. After subtracting $\lambda L'(0)$ the numerator over the common denominator has degree at most four. It cannot vanish identically: the exponential of $\lambda L$ is proportional to $\Phi(a_1s)/(1+a_2s)$, a nonconstant rational function. For $a_1\ne0$ the numerator function $\Phi(a_1s)$ has a pole and cannot be affine, while $a_1=0$ forces $a_2\ne0$. A nonconstant rational function cannot have constant logarithmic derivative. Thus some $L^{(j)}(0)\ne0$ with $2\le j\le5$.

Let $R_m(s)=G_m(hX_c+hs,Z_c+\sigma s)$. By convergence on fixed complex disks,
\[
 b^{-j} R_m^{(j)}(0)\longrightarrow L^{(j)}(0).
\]
The Taylor polynomial of $R_m$ through degree five has error $O(b^6)$ on a fixed smaller parameter disk by Cauchy estimates in the two original variables. Subtract the affine ordinate from this polynomial and let $A_m$ be the maximum of its coefficient moduli and $\epsilon_0$. The derivative just found gives $A_m\gtrsim b^j\ge b^5$. Consequently the error divided by $A_m$ tends to zero even when $\epsilon_0$ is very small. After extraction, the exact difference divided by $A_m$ converges to
\[
 P(s)+c e^{\gamma s},\qquad \deg P\le5,
\]
where $P$ and $c$ are not both zero by normalization. If $c\ne0$ its sixth derivative never vanishes. Otherwise its zero order is at most five. On a small circle about zero the limit therefore encloses at most six zeros, counted with multiplicity. Rouch\'e's theorem excludes seven distinct exact intersections converging to the center. This proves the exact line variant for the horizontal limit. The bound of six applies within a shrinking collinear piece, not to a whole line crossing multiple charts.

\paragraph{Multiplicity in the other small-gap charts.}
For bounded $B_*$ use $x=t$, and otherwise use $x=X$ for the comparable and large central ratios. In these three cases the limiting equation can be solved locally for $Z$ in terms of $(x,Y)$ with nonzero vertical derivative at the center. At $x=0$ it has the form
\[
 Z=\frac{b e^{-\lambda Y}}{1-a e^{-\lambda'Y}},
 \qquad b>0,\quad 0\le a<1.
\]
Here the height is centered at zero, $b=1-a$, and $a=0$ in the two pure logarithmic cases. In the limiting nonzero determinant polynomial remove the largest common power $x^p$, $p\le d$. The remaining slice at $x=0$ is a nonzero polynomial in $Z,Y$. Its substitution cannot be identically zero: for $a>0$ the displayed function has infinitely many poles, whereas for $a=0$ distinct exponential rates are independent over polynomials. Multiply by the denominator to power $d$, a unit at the center. The slice is then a sum with at most $\binom{d+2}{2}$ rates $-k\lambda-l\lambda'$ for $k,l\ge0$, $k+l\le d$, and polynomial coefficients of degree at most $d$. Combining equal rates and using the same differential equation argument bounds the original order by
\[
 p+(d+1)\binom{d+2}{2}-1\le L.
\]
Local invertibility preserves order. Consequently all cases with bounded $T/U$ and $n/k\to0$ admit $l\le L$ in the generic direction of Section~\ref{surface}, hence $D\le\lceil8L/(3\eta)\rceil$. This concerns condition 2 only. In the large central ratio case the separate exact line argument above is still needed.

\subsection{Weighted plane counts and polynomial graphs}
\paragraph{Nonlinear factors with distinct lattice scales.}
For any fixed lower set of $N$ monomials with coordinate sums $d_X,d_Z$, the cuts and divided differences proving \eqref{curvegrid} give
\begin{equation}\label{weightedgrid}
 O_D\left((1+(K^{d_X}L^{d_Z})^{1/\binom N2})\log(2\max(2,K,L))\right)
\end{equation}
points provided no nonzero polynomial on the set is divisible by the factor. Indeed replace 49 by $N$ in the derivative cuts, 24 by the maximum degree in the numerator bound, and use the translated determinant step $K^{-d_X}L^{-d_Z}$. The endpoint strips are unchanged. On each dyadic piece use relative length $\gamma(K^{d_X}L^{d_Z})^{-1/\binom N2}$. All sets below are fixed.

For the following component argument consider $S/U\to\infty$, $L/K\to\infty$, with $X=k/K$, $Z=l/L$ and $b=I_0/L$. We use it when $b^2$ is bounded below by an inverse power, $w_0/b^2=o(1)$ and $K\le m^{13/24+o(1)}$.
Put $A_*=1$ for bounded $T/U$ and $A_*=(I_0/K)^2$ otherwise, locally in this proof. On fixed smaller complex disks the preceding expansions give
\begin{equation}\label{splitheight}
 f_m(X,Z)=g_m(X)+b^2 H_m(X,Z),\qquad
 g_m''/A_*\longrightarrow G(X),\qquad
 H_m\longrightarrow 1/(\lambda Z^2)
\end{equation}
with $G$ positive on the real interval. Indeed take the root with the last factor removed for $g_m$. For divergent $T/U$ the mixed term divided by $b^2$ is $O(A_*)$ and $G=6/(\lambda X^4)$. For bounded $T/U$ use the expansion about the distant root. In both cases $b^2/A_*\to0$: in the divergent third-position case comparable gaps were removed, so $L/K\to\infty$. The real Hessian has eigenvalues between constant multiples of $b^2$ and $A_*$ in the sense of lower and upper bounds, by the diagonal and mixed estimates above.

\paragraph{Polynomial graphs.}
It remains to treat $Z=P_m(X)$ of bounded degree. Use a fixed closed real rectangle about the limiting center strictly inside the analytic domain of \eqref{splitheight}, with $Z$ bounded away from zero. Its intersection with the graph has boundedly many interval components by cutting at the two horizontal edges. Singletons cost one. On a component write $X=c+r t$, $0\le t\le1$, where $r$ is its length. If $r<1/K$ there is at most one abscissa. Otherwise $Q_m(t)=P_m(c+rt)$ has uniformly bounded coefficients by interpolation on $[0,1]$. Extract a polynomial limit $Q$ and limits of $c,r$. The compositions are holomorphic on a fixed neighborhood of $[0,1]$ after shrinking it, by the rectangle margin and the coefficient bounds.

Subtract the affine Taylor part of $g_m(c+rt)$ at zero and divide the resulting height by
$J_m=\max(A_* r^2,b^2)$. The normalized functions converge along a further subsequence to a nonaffine function. Indeed if $r$ has positive limit the second derivative tends to $G(\lim(c+rt))>0$. If $r\to0$, both endpoints are interior to the horizontal domain for components meeting the shrinking sample box. Thus at an endpoint $Q_m$ reaches a horizontal edge, while some sample tends to the interior center. Hence $Q$ is nonconstant. The limit is
\[
 \alpha G(\lim c)t^2/2+\beta/(\lambda Q(t)^2),\qquad
 (\alpha,\beta)=\lim\big((A_*r^2,b^2)/J_m\big),\quad \max(\alpha,\beta)=1 .
\]
Here the limit notation means the limit of the pair of ratios. If $\beta>0$ a complex zero of $Q$ gives a pole. Otherwise the quadratic term survives.

In $t$ the lattice spacing is $1/(Kr)$. Using the original height, whose second derivative in $t$ is $O(J_m)$, the three-point determinant gives collinearity on
$O(1+(Kr M J_m)^{1/3})$ intervals, as in \eqref{linestep}. This has exponent at most $1/3$ since $r=O(1)$ and $b^2\lesssim A_*$. On each interval there are boundedly many samples along the extracted sequence. To see this, cover $[0,1]$ by finitely many intervals on each of which some derivative of fixed order $j\ge2$ of the normalized limit is bounded away from zero. Such orders exist by analyticity and nonaffinity. The same bounds up to a factor of two hold for the normalized functions. At $j+1$ collinear samples the divided difference of order $j$ would be $O_j((Kr)^j e_m/J_m)=o(1)$, since $J_m\ge b^2$ and $e_m$ is smaller than every inverse power. This contradicts the mean value theorem.

\paragraph{Rational graphs with a nonconstant denominator.}
Let $x,z$ be integer coordinates of modulus at most $m$ on an irreducible polynomial of total degree at most $D$. The argument also holds with a bound $C m$ for fixed $C\ge1$ by replacing $m$ by $Cm$ throughout this paragraph.
In these coordinates suppose the factor has form $P(x)z-Q(x)$, with coprime real polynomials and $P$ nonconstant. Irreducibility excludes $Q=0$. No point on the factor can have $P(x)=0$, so each abscissa yields at most one point.

Put $d_1=\deg P$, $d_2=\deg Q$, $s=d_1+d_2$ and $t=s+1$. The total degree bound gives $d_1+1,d_2\le D$. With fewer than $t$ points the count is already bounded. Otherwise choose any $t$ and form the integer matrix with rows
\begin{equation}\label{reconstruct53}
 (z_i,x_i z_i,\ldots,x_i^{d_1}z_i,\ -1,-x_i,\ldots,-x_i^{d_2}).
\end{equation}
The last block consists only of $-1$ when $d_2=0$. For a kernel pair $(A,B)$ of the indicated degrees, $AQ-BP$ vanishes at $t$ distinct abscissae and has degree at most $s<t$. Hence it is identically zero. Coprimality forces $P$ to divide $A$, and the degree caps force a common constant multiplier, also for the zero pair. Thus the matrix has rank $t$ and its signed maximal minors give a nonzero integer pair proportional to $(P,Q)$ over the reals. This pair represents every point of the original graph. No rationality of the original real coefficients is assumed.

Use the integer pair as $P,Q$. Each entry of \eqref{reconstruct53} has modulus at most $m^D$. The coefficients and the nonzero integer resultant $R$ therefore satisfy
\begin{equation}\label{resultant53}
 \max(\|P\|_\infty,\|Q\|_\infty)\le t!\,m^{Dt},\qquad
 |R|\le s!\,(t!\,m^{Dt})^s ,
\end{equation}
where the norms are maximum coefficient moduli. These are the permutation bounds for the minors and the Sylvester determinant. Its adjugate gives $AP+BQ=R$ with integer polynomials, using new $A,B$. For constant $Q$ take $R=Q^{d_1}$ directly. Evaluation at every point gives $P(x_i)\mid R$ since $Q(x_i)=z_i P(x_i)$. Thus there are at most $2d_1$ times the number of positive divisors of $|R|$ points, allowing both signs. For every fixed $\delta>0$ the divisor count is $O_\delta(|R|^\delta)$: in the prime factorization use $e+1\le2^e\le q^{\delta e}$ for large primes $q$, bounding the finitely many other ratios by their suprema over $e$. For a desired loss $\xi>0$, take the divisor exponent $\delta=\xi/(4D^3+1)$ since $Dts\le4D^3$. The divisor estimate is uniform for a fixed degree cap.

\sect{Exceptional supports in the high range}\label{highcomplete}
\begin{proposition}[Signed exceptions]\label{highcount}
For fixed $\ep,\delta>0$, the number of supports in the range $W>1/5$ satisfying
\begin{equation}\label{exception53}
 y_1<0\quad\text{or}\quad p\ge m^{2/3+\delta}
\end{equation}
is at most $m^{7/12+\ep}$ for all sufficiently large even $m$ (depending also on $\delta$). Here $y_1$ is the signed moment displacement, not the reciprocal change.
\end{proposition}
\begin{proof}
We work on the dyadic boxes of Section~\ref{coords}, always allowing arbitrarily small fixed losses. The first site is the sole ordinary decrease, $U\asymp m\ell$ and $g\asymp U$ by Section~\ref{rows}. We first exclude divergent $T/U$ on the exceptional boxes. All choices of subsequences below can be made on boxes retaining a fixed-power excess.

\paragraph{Signed alternatives.}
Write $p=m^{\beta+o(1)}$ on an extracted box. If $y_1>0$ and $\beta\le2/3$, the box cannot retain samples from \eqref{exception53} for fixed $\delta>0$.

Suppose instead $y_1<0$ or $\beta>2/3$. In \eqref{signedcost} the middle term is absent or has exponent strictly below $11/6$, so the last term must supply the required magnitude. Divergent $T/U$ is impossible by Section~\ref{far}, where $mpJ_*\le m^{1+o(1)}$. For bounded $T/U$ and divergent $S/U$, Section~\ref{far} then gives exponent at most $7/12$ before determinant losses.

For bounded $S/U$ use the smaller and larger index-gap exponents $a\le b$ of Section~\ref{comparable}. There $2a+b\le2/3$. Fixing $p$ and the smaller gap costs $\beta/2+a$ before determinant losses. For $\beta\le2/3$ this is at most $1/3+2/9=5/9$. For $\beta>2/3$ and $a\le1/12$ it is at most $1/2+1/12=7/12$, including equality. In both cases the local intersection proof of Section~\ref{comparable} applies.

\paragraph{Fixing both gaps.}
It remains to consider $\beta>2/3$ and $a>1/12$. Now $b\le2/3-2a<1/2$ and $a+b\le2/3-a<7/12$. This choice of cutoff balances the bounds $1/2+a$ and $2/3-a$ at $a=1/12$. The strict inequality $b<1/2$ is needed only on the extracted sequence using the second bound. Fix both positive integers $k,n$ at cost $a+b$. Now $A,D=o(m)$ and the positive balance has a useful cancellation. Center at a sample $(p_0,U_0)$ and use the squared lattice coordinates
\[
 X=I(p)^2/I(p_0)^2,\qquad Y=I(U)^2/I(U_0)^2,\qquad
 r_m=p_0/U_0\to r<1 .
\]
Both divisors are at most $m^{1+o(1)}$. In a fixed small complex bidisk about $(1,1)$ the inverse phase gives $p=p_0 X+o(m)$, $U=U_0Y+o(m)$, with relative errors $o(1)$ as well. Indeed the error at either position $v_0$ is $O(1+v_0^2/m^2)$ by $G_m(z)=z+O(z^2)$, and $p_0=m^{\beta+o(1)}$ with $\beta>2/3$. Fixing the gaps defines $T,S$ by the same inverse phase. Integrating its derivative gives $A=(2/c_m)k\sqrt U(1+o(1))$ and $D=(2/c_m)n\sqrt U(1+o(1))$ uniformly there.

Write $B_m^*=\sum_{i=2}^4 a_i L(t_i)/L(p)$ locally. A direct identity controls even very unequal gaps:
\begin{equation}\label{exactgap53}
 a_2+a_3+a_4=1+\frac{2g(g+A+D)}{AD}.
\end{equation}
Indeed substitute $T-p=g+A$, $S-p=g+A+D$ in Section~\ref{coords} and clear $AD(A+D)$. On a smaller bidisk $|g|\asymp U_0$ and $|A+D|\asymp |A|+|D|$ by the common square-root factor in the phase derivatives. The three ratios $a_i AD/g^2$ are bounded there, while their sum tends to two. Thus replacing $L(T),L(S)$ by $L(U)$ gives relative error $o(1)$ uniformly, since $|A|+|D|\le m^{1/2+b+o(1)}=o(m)$. In particular no lower bound on $k/n$ or $n/k$ is used.

Subscripts zero denote central values. The phase expansion gives $AD/(A_0D_0)=Y(1+o(1))$. The polynomial prefactors of $L(U)/L(p)$ relative to the center contribute $Y^2/X^2$ up to $1+o(1)$. Combining these with $B_m^*(1,1)=1$ gives
\[
 B_m^*=\frac{(g/g_0)^2 Y}{X^2}
 \exp\{-\lambda_m(g-g_0)/m\}(1+o(1)),\qquad g_0=U_0-p_0 .
\]
All remainders here are holomorphic. Put
\begin{equation}\label{gapheight}
 V=\frac{U_0}{m}\big(Y-1-r_m(X-1)\big).
\end{equation}
For bounded $V$, $g-g_0=mV+o(m)$ and $g/g_0\to1$. Substitute $Y=1+r_m(X-1)+(m/U_0)V$ in the exact equation. On a fixed smaller bidisk about $(1,0)$ its left side $B_m^*-1$ converges holomorphically to
\[
 \frac{1+r(X-1)}{X^2}e^{-\lambda V}-1 .
\]
The derivative in $V$ at $(1,0)$ is $-\lambda\ne0$. Thus the implicit graph $V_m(X)$ exists on a fixed smaller disk and converges to $\lambda^{-1}\log((1+r(X-1))/X^2)$ with value zero at one. To check that the selected samples lie on this graph, first take real logarithms of the relative formula in the original coordinates. As $X,Y\to1$, $g/g_0\to1$ because $g_0\asymp U_0$. Thus $(g-g_0)/m=o(1)$, which implies $V=o(1)$ by the inverse phase errors, even before imposing boundedness on $V$. The numerator at zero is $1-r>0$, including $r=0$. Continuation about zero adds $-4\pi i/\lambda$ to the logarithmic height. Repetition produces infinitely many values at a generic base point, impossible for an algebraic germ.

Apply Lemma~\ref{det} to $Y=1+r_m(X-1)+(m/U_0)V_m(X)$ in the original squared coordinates. In each polynomial substitute this affine expression with a free variable $V$ in place of $V_m(X)$ and normalize its coefficients. The substitution has determinant $m/U_0>0$. Although this tends to zero, normalization takes place after substitution, and the transformed sample values are exactly zero. No error is divided by a vanishing coefficient norm. Every nonzero limiting polynomial gives a nonzero germ on the limiting logarithm. Lemma~\ref{samples} bounds the number of intersections after extraction, with uniqueness at fixed $X$ from the graph and fixed gaps. The additional cost is at most $2c_d$ before subpower losses. This closes the bounded-ratio case and proves the sharper estimate in \eqref{exception53} after reserving the determinant and subdivision losses.

\end{proof}
\sect{The distant third position}\label{remote61}
\subsection{Extending the squared-index and reflection estimates}\label{remote54}
\begin{proposition}[A distant third position]\label{far54}
Under the inputs of Theorem~\ref{global59}, for every fixed $\ep>0$ and all sufficiently large even $m$,
\begin{align*}
 N_m(m^{5/4}\le T\le m^{5/3})&\le m^{7/12+\ep},\\
 N_m(T\ge m^{5/3})&\le m^{25/42+\ep}.
\end{align*}
For $T\ge m^{5/3}$ with $p\le m^{5/8}$ the exponent also drops to $7/12$. The overlap at equality is intentional. In particular the exponent for $N_m^{\rm far}$ improves from $2/3$ to $25/42$.
\end{proposition}
\begin{proof}
Here the low range is absent. By Section~\ref{far}, $p\le m^{2/3+o(1)}$, $U\asymp m\ell$, and on boxes $T=m^{1+t+o(1)}$ fixing $p,U$ costs at most
\begin{equation}\label{pair54}
 1/3+\max(0,1/2-t).
\end{equation}
All exponent statements below allow arbitrarily small losses. We work by extraction from any fixed-power excess.

\paragraph{No fixed power cutoff for the squared indices.}
Suppose $S/m^2\to0$. Use Section~\ref{square} with $e=T_0/m^2$, $s_0=J_m((S_0+B)/m^2)$. Now $e\lesssim s_0=o(1)$ and $e/s_0\le 1+o(1)$. We still have $e\gtrsim m^{-1}$, $s_0\gtrsim m^{-1}$ and $b_0,\gamma\to0$. The principal equation, the sample disk, the outer circle and the bound for the cleared denominator use only these conditions and $T/U\to\infty$. The power cutoff on $e$ entered in estimating the phase truncation. In the notation of Section~\ref{square} we can instead divide by the coefficient lower bound at the actual scale:
\begin{equation}\label{scaletail54}
 \frac{e^{N-d}}{b_m}\lesssim_d
 \frac{s_0^{N-d}}{s_0^{L_d}}=s_0^{L_d+2}=o(1),
 \qquad N=d+2L_d+2.
\end{equation}
The normalized Taylor error is still $O_d(s_0)$. These errors need only tend to zero on the disk. At samples one uses the exact composition with $1/b_m\lesssim_d m^{L_d}$, preserving all-orders smallness. Hence the two squared lattice axes again cost at most $4c_d$, in addition to \eqref{pair54}. This proves exponent $7/12$ for $t\ge1/4$ on this branch, and $1/3$ for $t\ge1/2$.

\paragraph{Macroscopic fourth position and $m^{5/4}\le T<m^{3/2}$.}
Otherwise extract $S/m^2$ bounded below. Section~\ref{far} allows at most $O(1+T^{3/2}/S)$ third positions per fixed pair on a dyadic box, then eight completions. Including \eqref{pair54} the cost is
\[
 5/6-t+\max(0,3t/2-1/2)
 =\max(5/6-t,1/3+t/2)\le7/12
 \qquad(1/4\le t\le1/2).
\]

\paragraph{Macroscopic fourth position and $m^{3/2}\le T\le m^{5/3}$.}
Fix $p,U$ at cost $1/3$. In Section~\ref{reflect} write $r_i=H(x_i)-H_0$ for $i=T,S$. The exceptional site below $u$ costs only eight completions. For $x_S>u$, $r_S=O(1)$, while $H(x_T)\asymp m^2/T\gtrsim m^{1/3}$. If $0<x_S-u<m^{-4/9}$, then $r_S=O(m^{-4/9})$ by the integral formula. Reflection restricts $H(x_T)$ to this width up to an all-orders error. Its phase density is $O(m H(x_T)^{-3/2})=O(m^{1/2})$, so there are $O(1+m^{1/18})$ third indices, each allowing eight completions. This argument uses no lower density estimate near $u$.

On the retained boxes of Section~\ref{reflect}, a positive limiting smaller scale uses the full triangle as there. For a vanishing smaller scale the larger-scale phase is affine in the limit. Write $X$ for the normalized third phase and $Y$ for the fourth. The divisors are at most $O(m^{1/2})$ and $O(m)$ respectively, since the common width is bounded and the third density has the bound just proved. If a divisor is below one, use the bounded-choice case of Section~\ref{reflect}. Otherwise the limiting curve is, up to separate affine changes, $(v,v^{3/2})$. Use the lower set
\begin{equation}\label{thin54}
 i+j\le d,\qquad j<2 .
\end{equation}
The powers $i+3j/2$ are distinct by their fractional parts and the space is invariant under separate affine changes. Thus the intersection argument there applies. The set has $2d+1$ elements and coordinate sums $d^2,d$, so the additional cost is at most
\[
 \frac{d^2/2+d}{d(2d+1)}=\frac14+\frac{3}{4(2d+1)} .
\]
Taking $d$ large proves the first claim.

\paragraph{Reducing the pair cost for $T\ge m^{5/3}$.}
For this range we retain the $1/3$ exponent per fixed pair from Section~\ref{reflect}. We improve the cost of selecting that pair. By Section~\ref{far}, $L(p)/L(U)=1+O(U/T)$. Write $k=I(p)$, $K=I(p_0)$ at a sample center and $M=m/(\pi V(U_0))=m^{1/2+o(1)}$. Use dyadic first-index intervals, second-position intervals of length $m$, and shrinking subdivisions as in Section~\ref{coords}. On $K\le m^{1/4}$ the trivial pair count suffices since each $p$ allows $m^{o(1)}$ choices of $U$.

Otherwise put $X=k/K$, $Y=(I(U)-I(U_0))/M$. On fixed small disks about $(1,0)$ the exact comparison equation $L(U)=L(p)$ gives a graph $Y=f_m(X)$ converging holomorphically to $-4\log X/\lambda$. Indeed $p/p_0\to X^2$, $p_0=o(m)$, $p_0\to\infty$ and $(U-U_0)/m\to Y$ by phase inversion. The normalized weights converge to $X^4$ and $e^{-\lambda Y}$, respectively, and their central ratio tends to one. The vertical derivative is bounded away from zero. Hence on a smaller real interval $-f_m^{(3)}\asymp1$, and at samples
\begin{equation}\label{third54}
 F(k)=I(U_0)+M f_m(k/K),\qquad
 |I(U)-F(k)|\lesssim M U/T\le m^{-1/6+o(1)} .
\end{equation}
In particular the integer $I(U)$ is unique for each such $k$ in the chart.

For completeness, on any interval of length $O(K)$ in this chart consider the sum $S_j=\sum_k e(jF(k))$ with the exponential notation of \eqref{nearint}. For $1\le j<H=\lfloor m^{1/14}\rfloor$ let $\Lambda=jM/K^3$. Then $\Lambda=o(1)$ and $Q=\lfloor\Lambda^{-1/3}\rfloor$ lies between one and $K$. Extend the summands by zero. Averaging $Q$ shifts and applying Cauchy--Schwarz on their union gives
\[
 |S_j|^2\lesssim K^2/Q+(K/Q)\sum_{q=1}^{Q-1}
 \left|\sum_k e(j(F(k+q)-F(k)))\right|,
\]
where the inner sum is over the overlap. Indeed the diagonal contributes $O(QK)$ before the factor $O(K/Q^2)$ and each difference occurs at most $2Q$ times. On the overlap the second derivative has constant sign and magnitude comparable to $q\Lambda$ by \eqref{third54} and the third derivative bound. Applying the second derivative estimate preceding the kernel argument of \eqref{nearint}, with a sign reversal if needed, gives
\[
 |S_j|^2\lesssim K^2/Q+K^2(Q\Lambda)^{1/2}+K(Q\Lambda)^{-1/2}.
\]
Thus $|S_j|\lesssim K^{1/2}(jM)^{1/6}+K(jM)^{-1/6}$. The error in \eqref{third54} is eventually below $1/(2H)$. The same nonnegative kernel as in \eqref{nearint} now bounds the pair count by
\begin{equation}\label{pairkernel54}
 O\big(K/H+K^{1/2}(HM)^{1/6}+K(HM)^{-1/6}\big).
\end{equation}
Since $K\le m^{1/3+o(1)}$, the three exponents are at most $11/42,11/42,5/21$, respectively. The subpower subdivisions do not change the resulting exponent $11/42$. Adding $1/3$ from reflection proves $25/42$. This last sum exceeds $7/12$ by $1/84$ and does not establish the stronger bound in the entire far range.

There is a further restriction on the unresolved part. If $p\le m^{5/8}$, use $K\le m^{5/16+o(1)}$ and $H=\lfloor m^{1/16}\rfloor$ throughout the same argument. The three exponents in \eqref{pairkernel54} become at most $1/4,1/4,7/32$. Thus in this subrange the exponent including reflection is $7/12$.
 
\end{proof}

\subsection{Two scales at the left endpoint}\label{twoscales55}
\begin{lemma}[Radial exterior bound]\label{radial60}
Use the P3 Section 4 alternating polynomial data in Section~\ref{phase}. For some fixed $y_0>0$ and $0<y\le y_0$,
\[
 0\le-\log P(u-y)\lesssim m y^{3/2},
 \qquad a_4^{\rm site}-u\gtrsim m^{-2/3}.
\]
\end{lemma}
\begin{proof}
We recover P3 Section 20, (13a), by a radial inequality. Write $n=4m+4$, $d=(1-u)/2$. By the alternating bound and factorization, $0\le P\le1$ on $[u,1]$, $P(u)=1$, $P'(u)=0$, and the only zeros outside $[u,1]$ are $0,c$, of multiplicities $m+3,m$. The first zero to the right of $u$ is double. Set
\[
 X(w)=u+d(1-(w+w^{-1})/2),\qquad W(w)=w^nP(X(w)).
\]
This polynomial is nonzero at zero. On the unit circle $X$ ranges over $[u,1]$. Each exterior zero $j=0,c$ has a single preimage $r_j$ in the open disk, real and positive, uniformly below one by separation. The other zeros have only unit-circle preimages. Divide $W$ by
\[
 B(w)=\prod_{j=0,c}\left(\frac{w-r_j}{1-r_jw}\right)^{\nu_j},
 \qquad(\nu_0,\nu_c)=(m+3,m).
\]
After removal of singularities $W/B$ is zero-free in the open disk and continuous on the closed disk with boundary modulus at most one. Hence $H=-\log|W/B|$ is nonnegative harmonic inside. No boundary logarithm is integrated.

For $v>0$ uniformly small put $y=d(\cosh v-1)$. Then $P(u-y),B(e^{-v})>0$ and
\[
 -\log P(u-y)=H(e^{-v})-A(v),\quad
 A(v)=nv+\log B(e^{-v})=Gv+O(mv^3).
\]
Each individual log factor is odd by inversion and has uniformly bounded third derivative before multiplication by its multiplicity. Thus
$G=n-\sum_j\nu_j(1+r_j)/(1-r_j)\le n$.
At fixed $m$, stationarity gives $\log P(u-y)=O_m(v^4)$, so $H(e^{-v})/v\to G\ge0$.
For $0<s<v$ the disk Harnack inequality gives
\[
 H(e^{-v})\le
 \frac{\tanh(v/2)}{\tanh(s/2)}H(e^{-s}).
\]
Indeed sending $e^{-s}$ to zero by a disk automorphism puts the other point at modulus $\rho=(e^{-s}-e^{-v})/(1-e^{-s-v})$. The Poisson kernel on a circle of radius $R>\rho$ is bounded by $(R+\rho)/(R-\rho)$ relative to the central kernel. Let $R$ increase to one and simplify. Now let $s$ decrease to zero at fixed $m$. We obtain $H(e^{-v})\le2G\tanh(v/2)\le Gv$. Subtracting $A(v)$ gives the uniform upper bound since $d\asymp1$.

The tangent inequality for each log absolute linear factor gives the lower bound, since their linear terms sum to zero. If $l=a_4^{\rm site}-u\le y_0$, at $y=l$ its two factors alone give loss $2(1-\log2)$, proving the separation. Larger $l$ is immediate.
\end{proof}

\begin{proposition}[Refined reflection]\label{far55}
Assume the inputs of Theorem~\ref{global59}. For every fixed $\ep>0$ and sufficiently large even $m$,
\begin{align*}
 N_m(T\ge m^{5/4})&\le m^{7/12+\ep},\\
 N_m(T\ge m^{3/2})&\le m^{1/2+\ep},\\
 N_m(T\ge m^{5/3})&\le m^{3/7+\ep}.
\end{align*}
\end{proposition}
\begin{proof}
We prove that for $T\ge m^{3/2}$ each fixed $p,U$ costs at most $1/6$ in the remaining exponent, allowing arbitrarily small losses. When $S/m^2\to0$ the squared-index proof of Proposition~\ref{far54} already gives an arbitrarily small exponent after fixing the pair. Otherwise extract $S/m^2$ bounded below. The exceptional site below $u$ needs only eight completions.

\paragraph{Endpoint estimates and the smallest strip.}
With $\delta=x_S-u>0$, the number of sites in $0<\delta\le h$ for small $h$ is $O(1+mh^{3/2})$. Indeed in $-\log P(u-h)$ subtract the zero linear term of the log product as in Lemma~\ref{radial60}. Every right root at distance $d\le h$ contributes $h/d-\log(1+h/d)\ge1-\log 2$ and the other contributions are nonnegative. Apply Lemma~\ref{radial60}. Every other alternating site is a root by the P3 Section 4 factorization. Thus $\delta\le m^{-5/9}$ costs at most $1/6$ by fixing $S$.

For a right root at distance $d\gtrsim h$, the loss $h/d-\log(1+h/d)$ is bounded below by a positive constant times $(h/d)^2$. The left roots contribute $O(m)$ to the inverse square sum. At $h=m^{-2/3}$ the same tangent bound and $a_4-u\gtrsim h$ give $\sum_j d_j^{-2}=O(m^{4/3})$. Hence the jump bound is $O(\min(m^{2/3}\sqrt\eta,\eta^{-1/2}))$ up to height one. Integrating as in Section~\ref{phase} gives
\begin{equation}\label{density55}
 |\mathcal B_m(u)|\lesssim m^{1/3},\qquad
 |E_m(z)|\lesssim \delta^{-1/2}\quad(|z-u-\delta|\le\delta/2).
\end{equation}
The two errors relative to $m\delta$ tend to zero for $\delta\ge m^{-5/9}$. This extends the left limiting density of Section~\ref{reflect} to all retained scales.

\paragraph{Scales and elementary cases.}
Write $r_i=H(x_i)-H_0$ for $i=T,S$, and set
\[
 A=\frac{m^2}{g}\log\frac{L(p)}{L(U)}-2H_0,\qquad R=\min(1,A).
\]
Here $A$ is local to this proof. Then $r_T+r_S=A+O(m^{-\infty})$ and $r_T>r_S$. Let $s$ be the dyadic scale of $r_S$. We have $r_S=O(1)$ and $r_S\asymp\delta$ near zero. A positive limiting smaller scale uses the full triangle by Section~\ref{reflect}. Hence take $s\to0$.

For comparable scales $r_T\asymp r_S$ the limiting curve is, up to separate affine changes, $(v^{3/2},(a-v)^{3/2})$ with $a>0$. Use
\begin{equation}\label{six55}
 i+j\le d,\qquad i<6 .
\end{equation}
A relation splits by the two parities on continuation about zero and $a$. Removing common factors leaves
$\sum_{k=0}^2 v^{3k}P_k((a-v)^3)=0$.
Put $w=a-v$ and replace $w$ by each cube-root-of-unity multiple. The three values $(a-\omega w)^3$ are distinct for generic $w$ since $a\ne0$. The Vandermonde matrix is invertible, so every $P_k$ vanishes. The set is lower and is preserved in span under separate affine changes. Its size is $6d+O(1)$ and its total degree sum is $3d^2+O(d)$. With both divisors $O(m)$ this costs $1/6+O(1/d)$ by Lemma~\ref{det}.

Now suppose $s/R\to0$. If $s\le m^{-1/3}$, use the affine partner as first coordinate and the left phase as second. The limiting curve is $(v,v^{3/2})$. Use $i<3$ within the triangle as in Section~\ref{reflect}. The first divisor is $O(m)$ and the second $O(ms^{3/2})=O(m^{1/2})$. The two degree sums are $O(d)$ and $3d^2/2+O(d)$ with $3d+O(1)$ terms. This again costs $1/6+O(1/d)$. As before a divisor below one gives boundedly many choices.

\paragraph{The separated scales with $s>m^{-1/3}$.}
Here we need the six columns of \eqref{six55}, although the small-scale limit alone satisfies a cubic equation. Use the left phase first and the reflected partner second. Apply Lemma~\ref{det} in the original local phase coordinates on the common width $s$ as in Section~\ref{reflect}. These exact principal graphs have fixed holomorphic disks after scaling, and the errors at samples are smaller than every inverse power. We prove the intersection bound on a larger scale before returning to the samples.

Put $r_S=R z^2$, $r_T=A-Rz^2$ on the principal curve, and $\rho=\sqrt{s/R}\to0$. The samples have $z=\rho v$ with $v$ in a compact positive interval. For $|z|\le 2c$ with small fixed $c>0$, write
\[
 x(z)=x(H_0+Rz^2),\qquad x(z)-u=Rz^2 D_m(z)
\]
using the explicit inverse in Section~\ref{reflect}. The even analytic factor $D_m$ is bounded above and away from zero by the derivative formula. In these coordinates take the two phase primitives $Y_m,Z_m$ centered at $z=c$, divided respectively by $mR^{3/2}$ and $R$ times the phase density at $H_0+A$. Choose either fixed orientation for each. The partner $Z_m$ is holomorphic and bounded on this disk: its argument changes by at most $4c^2R$, so its density relative to its central value is bounded there by the three density limits. The exact left primitive is initially taken only on a narrow sector about the positive real axis. The factors converting these ordinates to the original normalized sample coordinates are separate affine changes. All scales and their reciprocals cost at most fixed powers of $m$. The omitted reflection error therefore remains $O(m^{-\infty})$ at samples.

\paragraph{Replacing the jump on a punctured disk.}
For each fixed integer $N\ge1$ the Cauchy integral of Section~\ref{phase} gives, on that sector for $|z|\gtrsim\rho$,
\begin{equation}\label{jump55}
 E_m(x(z))=\sum_{j=0}^{N-1}\frac{\mu_{j,m}}{(x(z)-u)^{j+1}}
 +O_N\left(\frac{m^{-5N/12}}{|x(z)-u|^{N+1}}\right),\qquad
 |\mu_{j,m}|\lesssim_j m^{-5j/12}.
\end{equation}
Indeed absolute jump moments of order $j$ obey this bound. Below $\eta=m^{-5/12}$ use the bounded total mass. Above that height up to one, the roots at zero give $|P(u+i\eta)|\ge(1+\eta^2/u^2)^{(m+3)/2}$, so the jump is exponentially small in $m^{1/6}$ up to polynomial factors. Beyond one the same bound absorbs every fixed moment. Expand the Cauchy kernel by the finite geometric identity; the remaining denominator has modulus at least a constant times $|x(z)-u|$ on the sector.

In the derivative of $Y_m$, replace $E_m$ by this finite sum and integrate from $c$ to obtain $\widehat Y_m$. Indeed, up to orientation the derivative is
\[
 \frac{2x'(H_0+Rz^2)}{\pi\sqrt{D_m(z)(1-x(z))}}
 \frac{\mathcal B_m(x(z))+E_m(x(z))}{mR}.
\]
Here the prime denotes differentiation in $H$. The resulting derivative is even meromorphic, with pole order at most $2N$ and no residue. The primitive is single valued with pole order at most $2N-1$. On the sector from $c$ down to $|z|\asymp\rho$, integration along bounded-length paths gives
\begin{equation}\label{jumpcost55}
 |Y_m-\widehat Y_m|\lesssim_N
 (mRs)^{-1}(m^{-5/12}/s)^N
 \lesssim_N m^{-1/3-N/12}.
\end{equation}
Both primitives are bounded there: the regular numerator divided by $mR$ is bounded by \eqref{density55} and the derivative of $\mathcal B_m$, and the jump error term before approximation is $O(s^{-1/2}/(mR))$.

\paragraph{Independence at the larger scale.}
On $|z|=c$ the moment terms after division by $mR$ are $O_N((mR^2)^{-1})=o(1)$. The bound also holds on a fixed annulus about that circle. After extraction the approximating primitives there converge to limits independent of $N$, obtained by integrating the limiting regular densities. The limiting left primitive is holomorphic through zero, since $\mathcal B_m(u)/(mR)\to0$. If $A\to0$, the two limits are separate affine transforms of $z^3$ and $(1-z^2)^{3/2}$. Independence on \eqref{six55} follows from the preceding Vandermonde argument. If $A$ tends to a positive finite limit or to infinity, $R$ tends to a positive limit. The left primitive has the nonzero logarithmic increment at $h=1$ of Section~\ref{reflect}. In the variable $h=(1-u_\infty)^{-1}+R_*z^2$ the partner is regular there, being reflected to an interior argument or affine in $z^2$. Continuation to the pole avoids the left branch point, and the partner is nonconstant. Infinitely many continued values at a generic base point exclude a polynomial relation.

\paragraph{Returning to the small scale.}
For an assigned polynomial in the original phase ordinates make the exact affine changes to $(Y_m,Z_m)$ and normalize the maximum coefficient to one, obtaining $Q_m\to Q\ne0$ along a subsequence. The space \eqref{six55} is preserved. The normalization uses the exact centering at $c$ and does not depend on $N$. The limiting composition on the circle extends holomorphically to zero and is nonzero by independence. Let $j$ be its finite order at zero. Now choose $N>j+1$. The Laurent series of $Q_m(\widehat Y_m,Z_m)$ has no powers below $-d(2N-1)$ and its coefficient at $j$ tends to a nonzero value by integration on the circle.

At $z=\rho v$ retain all terms through power $j$ including all negative powers. The largest retained coefficient modulus in $v$, say $B_m$, is at least a constant times $\rho^j$. The positive tail on a fixed small complex neighborhood of the sample interval is $O(\rho^{j+1})$ by the circle bound. Also $\rho\ge m^{-1/6}$, so choose $N$ larger if necessary, with $1/3+N/12>j/6$. By \eqref{jumpcost55} the replacement error is then $o(B_m)$. Divide the \emph{exact} composition by $B_m$ and extract coefficients. It converges locally uniformly there to a nonzero Laurent polynomial. At actual assigned samples the normalized exact composition is $O(m^{-\infty})$: $Q_m$ vanishes at the actual transformed pair and $B_m^{-1}$ is polynomially bounded. The moment approximation is used only for convergence.

Distinct left indices have polynomial separation in $v$ by the phase density and the scale bounds. Equal left indices determine the partner uniquely within the all-orders error by lattice spacing. Lemma~\ref{samples} proves bounded intersection counts along the extraction. An unbounded sequence on one polynomial per shrinking box would admit this same extraction, so no uniform numerical order $j$ is needed before the determinant cover.

This proves the fixed-pair exponent $1/6$ throughout. Add $1/3$ from \eqref{pair54} for $T\ge m^{3/2}$, or $11/42$ from \eqref{pairkernel54} for $T\ge m^{5/3}$. These give $1/2$ and $3/7$ respectively. For $m^{5/4}\le T<m^{3/2}$ retain Proposition~\ref{far54}. Taking $d$ large before extraction and reserving smaller losses for the finite sums proves the claims.
\end{proof}

\paragraph{Domain check for the preceding reflection argument.}
The estimate in Lemma~\ref{radial60} is uniform for sufficiently small positive distances, including both $m^{-2/3}$ and $m^{-5/9}$. In \eqref{jump55} the sector may be fixed: $D_m(0)$ is positive and uniformly separated from zero, and the explicit inverse bounds its derivatives on a fixed smaller disk. Thus $\Re(x(z)-u)\gtrsim R|z|^2$ there in a narrow sector. For the reflected argument the relative change from $A$ is at most $4c^2R/A\le4c^2$. Taking $c$ small on the extracted sequence puts the whole partner disk in the regular inverse chart, also when $A$ diverges. For the left primitive integrate radially and on a circular arc with minimum radius comparable to $\rho$. On the outer annulus use only the meromorphic replacement. Its terms after division by $mR$ are bounded for each fixed moment index $k$ by
\[
 O_k\big((mR^2)^{-1}(m^{-5/12}/R)^k\big)
 = O_k(m^{-1/3-k/12}).
\]
Here $R\ge s>m^{-1/3}$ eventually in the separated case. This gives the same limiting germ for each fixed truncation. Once its order $j$ is known, $N=2j+2$ leaves a margin $1/2$ in $1/3+N/12-j/6$. This check concerns only Proposition~\ref{far55}.

\sect{Third positions with subpower growth relative to the order}\label{small61}
\subsection{Counting again in the parameter and height}\label{height57}

\begin{proposition}[An upper cutoff on the fourth position]\label{inner57}
Under the inputs of Theorem~\ref{global59}, for fixed $\delta>0$, $0\le q\le1/5$ with $q<2\delta$, and any fixed $\ep>0$, for sufficiently large even $m$,
\begin{equation}\label{cut57}
 N_m(T\le m^{1+q+\xi_m},\ S\le m^{2-\delta})
 \le m^{7/12+q/4+\ep}
\end{equation}
for any prescribed $\xi_m\to0$.
\end{proposition}
We retain the parameter $q$ in this estimate to specify where the lattice loss occurs. Only $q=0$, $\delta=1/8$ will be needed for the main theorem.
\begin{proof}
By Proposition~\ref{combined} and Proposition~\ref{highcount} we can restrict a fixed-power excess to the high range with $y_1>0$ and $\beta\le2/3$ in the limit: if $\beta>2/3$, use a fixed threshold strictly between these exponents. Thus $U\asymp m\ell$, $p/U=o(1)$ and $L(p)$ has an inverse-power lower bound. Fixing $p$ costs at most $1/3$. Extract $T=m^{1+t+o(1)}$, $0\le t\le q$, and put
\[
 \nu=(1+t)/2 .
\]
We prove a fixed-site exponent $\nu/2$. In particular $t=0$ allows both bounded and divergent $T/U$.

\paragraph{A second use of the plane count.}
Suppose the abscissa and height on a fixed compact interval have translated lattice divisors at most $m^{\nu+o(1)}$, with the abscissae distinct. Suppose the heights follow a uniformly bounded holomorphic graph on a fixed complex neighborhood up to all-orders small errors. Assume that each affine line contains boundedly many of the samples in question. As throughout, it suffices to obtain this bound after further extraction on any sequence of offending lines. Then the sample exponent is at most $\nu/2$.

Indeed first use Lemma~\ref{det} with the full triangle of a large fixed degree $d'$, at cost at most $2\nu c_{d'}$ in the exponent. Factor the resulting polynomials over the reals. Linear factors use the hypothesis. For an irreducible nonlinear factor apply the proof of \eqref{curvegrid} with cutoff $n$ instead of 24, deleting multiples of a quadratic divisor of its leading monomial. There are $2n+1$ terms and the degree sum is $n(n+1)$. Use cuts through order $2n+1$ as in \eqref{weightedgrid}. The exponent for each such factor is at most
\[
 \nu\,\frac{n+1}{2n+1}.
\]
This count is on the actual grid, without requiring closeness to the factor. Both $d'$ and $n$ may be chosen large and fixed before extraction. A divisor below one gives boundedly many values on that axis, so use the line hypothesis directly.

\paragraph{Surface reduction with the new cutoff.}
Use the two surface determinants in Sections~\ref{surface}--\ref{unequal}. For bounded $T/U,S/U$ all charts are unchanged, with both horizontal divisors at most $m^{1/2+o(1)}$. For bounded $T/U$ and divergent $S/U$, the larger second-gap expansion still applies with
\[
 L\lesssim m^{1-\delta/2},\quad w_0/b^2=O(m^{-\delta}),
 \qquad b^2\gtrsim m^{-1+\delta}.
\]
The correction thus converges after division by $b^2$ and the limiting height on the first axis is unchanged. For divergent $T/U$ use the divergent chart for all gap ratios, since the limit of $K/L$ in Section~\ref{unequal} may be anywhere in $[0,1]$. Here $K=m^{\nu+o(1)}$, $a=m^{-t/2+o(1)}$, $b\le a$, and the same bounds on $L,w_0/b^2,b^2$ hold. The only new tail comparison at fixed $j$ is
\[
 (w_0/b^2)^{j+1}/a^j
 \lesssim m^{-\delta-j(\delta-t/2)+o(1)}=o(1).
\]
Sample amplification by $a^{-\mathcal J_d}$ remains polynomial. All indices used in phase inversion are $o(m)$, and the omitted terms are smaller than every inverse power as in the original charts. Thus the multiplicities and degree choices for the surface reduction remain valid, using actual precision. The first horizontal divisor is at most $m^{\nu+o(1)}$, including the smaller-gap rescaling, and $M=m^{1/2+o(1)}$.

\paragraph{Projected lines.}
Use the parameter in \eqref{linestep} through a sample on the line. Its divisor $1/\Delta$ is at most the first horizontal divisor whenever the first coordinate varies. The height on a fixed parameter disk has the required holomorphic bounds by the chart bounds and the unit maximum norm of the direction. Distinct projected points give distinct parameters and the height is unique by its lattice spacing. For the line hypothesis in the parameter and height coordinates, the lower curvature estimate in Section~\ref{unequal} excludes three collinear samples by divided differences, with polynomially separated parameters. In the exceptional exact horizontal limit of the smaller second-gap chart, use instead the five-derivative argument there, which excludes seven collinear samples in the shrinking box. Indeed all points on an offending line in the retained square converge in parameter to the center, and passing from the unit direction to the first coordinate rescales by a factor tending in modulus to one. The preceding plane count now gives $\nu/2$. This also applies to vertical projected lines when the second divisor is at most $m^{\nu+o(1)}$.

\paragraph{Vertical lines with a larger divisor.}
Otherwise $S/U\to\infty$ and $L=m^{v+o(1)}$ with $v>\nu$. Fix $X$ on the projected line. Subtract the height with the last correction removed and divide by $b^2$. The new height divisor is $Mb^2=m^{3/2-2v+o(1)}$, and the normalized graph converges holomorphically to $1/(\lambda Z^2)$ on a small disk. This follows from the larger second-gap expansion or from the $x_2^2$ term of the divergent chart, since its mixed term divided by $b^2$ tends to zero. A bounded number of height values suffices if the divisor is below one: each fixes the vertical index and hence $U,T$, giving eight completions.

Otherwise use Lemma~\ref{det} on $Z$ and the new height with $0\le i<2$, $0\le j<n$. The limiting monomials are independent since the powers $i-2j$ are distinct. Normalize the assigned polynomials and apply Lemma~\ref{samples} on the disk, using spacing $1/L$. The exponent is at most
\[
 \frac{v+(n-1)\max(0,3/2-2v)}{2n-1},
\]
with limiting cost at most $1/4$ since $v>1/2$. This avoids paying the larger divisor on both axes.

\paragraph{Nonlinear projected factors.}
If the second divisor is also at most $m^{\nu+o(1)}$, use the variable cutoff version of \eqref{curvegrid} directly on the projection. Otherwise use the rectangle $X^i Z^j$, $0\le i<n$, $0\le j<2$, in \eqref{weightedgrid} for factors of second degree or higher in $Z$: the cost is at most $((n-1)\nu+v)/(2n-1)$, tending to $\nu/2$. Factors independent of $Z$ give no nonlinear arcs. Rational graphs with nonconstant denominator use \eqref{reconstruct53}--\eqref{resultant53}; the integer coordinates $k,l$ are still at most $m$. 

For polynomial graphs use the component argument following \eqref{splitheight}. Indeed $v>\nu$ gives $b^2/A_*\to0$ with $A_*=1$ or $a^2$ respectively. On each retained component in the parameter $y\in[0,1]$ the abscissa divisor is $Kr\le O(K)$ and the original height divisor is $M$. The original graph composed with $Q_m(y)$ is uniformly holomorphic on a fixed neighborhood by the same interpolation and rectangle margins. The affine subtraction and division by $J_m=\max(A_*r^2,b^2)$ are used only to check line occupancy. The nonaffine limit established there gives finitely many intervals with some derivative of order at least two separated from zero. The divided difference error vanishes since $J_m\ge b^2$ and $Kr$ is polynomially bounded. Thus every affine line has bounded occupancy, and the plane count on the original height gives $\nu/2$ here too.

The two surface determinants cost an arbitrarily small subdivision exponent. The subsequent plane estimates are alternatives on the boundedly many factors per square. Choose the degrees for each prescribed loss before extraction. Adding the first-site exponent gives $1/3+\nu/2=7/12+t/4$, proving \eqref{cut57}.
\end{proof}

\subsection{Keeping the distant fourth phase}\label{keep58}
\begin{proposition}[Subpower third-position ratio]\label{global58}
For any prescribed $\xi_m\to0$, fixed $\ep>0$ and sufficiently large even $m$,
\[
 N_m(T\le m^{1+\xi_m})\le m^{7/12+\ep}.
\]
\end{proposition}
\begin{proof}
By Proposition~\ref{inner57} with $q=0$ and $\delta=1/8$ only $S>m^{15/8}$ remains. As there, discard the low and exceptional counts, fix $p$ at cost at most $1/3$, extract $T=m^{1+t+o(1)}$, $t=0$, and put $\nu=1/2$. Our target at fixed $p$ is $\nu/2$ with arbitrarily small losses. Use $X=k/K$, $K=k_0\le m^{\nu+o(1)}$, and the height $Y$ of Section~\ref{lines} with divisor $M=m^{1/2+o(1)}$. A fixed pair $(X,Y)$ specifies $T,U$, hence has at most eight completions.

\paragraph{Individual fourth sites.}
Keep $S$ fixed in the retained equation of the larger second-gap chart, using the exact corrections $R_V=(S-p)/(S-V)$, $V=U,T$. Retain both terms for bounded $T/U$ and only the first for divergent $T/U$. By Section~\ref{far} the sample height error is smaller than every inverse power, also for exceptional fourth sites. The corrections used are $1+O(m^{-7/8+o(1)})$ on smaller fixed complex disks, since $V=O(m\ell)$ for the terms retained. Thus the simple implicit root $Y=f_{m,S}(X)$ exists with the same bounded holomorphic charts and limiting center as in the very distant argument. This works uniformly for all $S$ in a box centered at one sample, as the implicit perturbation tends uniformly to zero.

We need the following one-variable property for any sequence of these sites and any nonzero real polynomials $P_m(X,Y)$ of degree at most fixed $d$, normalized to maximum coefficient one. After extraction,
\begin{equation}\label{slice58}
 m^{O_d(1)}\ \text{bounds } |c_m^*|,\qquad
 c_m^* P_m(X,f_{m,S}(X))\longrightarrow G(X)\not\equiv0
\end{equation}
locally uniformly on a disk at one, for suitable real scalars $c_m^*$. For bounded $T/U$ this follows directly by coefficient extraction and the nonalgebraic logarithm of the very distant argument: the argument of the logarithm has a pole at zero in each case.

For divergent $T/U$ put $a=I_0/K\to0$, $x=a/X$, $w=w_0/x^2$ as in Section~\ref{surface}. The one-factor implicit root $H_{m,S}(x,w)$ is bounded on a fixed polydisk in independent variables. Indeed the correction $R_U$ depends only on the height and is uniformly close to one there. At $w=0$ the limit is $F_0(x)$ of \eqref{logorder}. Substitute $X=a/x$ into $P_m$, multiply by $x^d$, and divide by the resulting coefficient norm, between $a^d$ and one. Extract a nonzero limiting polynomial. On substituting $H_{m,S}$ some coefficient of $x^j w^0$ has nonzero limit with $j\le\mathcal J_d$ by \eqref{logorder}. Truncate each variable through $j$. With $\zeta=1/X$ substitute $x=a\zeta$, $w=(w_0/a^2)\zeta^{-2}$. The remainder is
\[
 O_d(a^{j+1}+(w_0/a^2)^{j+1})=o(a^j),
\]
because $a=m^{-t/2+o(1)}$ and $w_0/a^2=m^{-1+t+o(1)}$. Only $(j,0)$ contributes to $\zeta^j$ in the truncation. Divide by the largest Laurent coefficient, at least a constant times $a^j$, and extract a nonzero Laurent limit. Undoing the factor $\zeta^d$ leaves a nonzero germ and all scalar rescalings are polynomially bounded. This proves \eqref{slice58}. In particular Lemmas~\ref{det} and~\ref{samples} with the full triangle give arbitrarily small exponent per fixed $S$ at fixed $p$. The abscissae have polynomial separation and equal abscissae give unique heights by spacing.

\paragraph{A chart for the fourth phase.}
Write $x_S=b-S/m^2$, $D=x_S-u$. Fix small $\tau>0$. For $D\le m^{-1/2+\tau}$ there are at most $m^{1/4+3\tau/2+o(1)}$ sites. The exceptional sites cost a constant. For $0<D<m^{-1}$ angular spacing gives $O(1)$ in this interior interval. For the rest use $|E_m(u+D)|\lesssim D^{-1/2}$, obtained by integrating the jump bound $\eta^{-1/2}$ against $O((D+\eta)^{-1})$ up to one and using the bounded tail. Thus the density is
\[
 O(\sqrt m\,D^{-1/2}+m\sqrt D+D^{-1}).
\]
Integrate from $m^{-1}$ and use phase spacing. This part is covered by the individual-site estimate. No exterior estimate (13a) is required.

For the remaining sites split $D$ and $1-x_S$ dyadically. Take a sample center $x_*$ and write $r=\min(x_*-u,1-x_*)$. On a small disk of radius proportional to $r$ the phase density $f/\pi$ is holomorphic and bounded by a constant times its positive central value. Indeed $\mathcal B_m'(x)\asymp m$ on the real interval and $\mathcal B_m(u)=O(\sqrt m)$, so $\mathcal B_m(x_*)\asymp m(x_*-u)$. The error is relatively $O(1/(m(x_*-u)^2))=o(1)$ by Section~\ref{phase}. The rational derivative bound on smaller disks and the square-root factors give the asserted comparison. Use the centered integrated phase divided by $L=r f(x_*)/\pi$ as $Z$. Its samples have step $1/L$ by phase spacing. Here $L\lesssim m$ and $L\gtrsim1$ by the cutoffs at both ends. In coordinates $(x_S-x_*)/r$ the derivative at zero is one with bounded higher derivatives, giving a uniform inverse on a smaller disk. Shrinking subdivisions fit this disk. There $S(Z)=m^2(b-x_S(Z))$ stays comparable in modulus to its central value since $1-b=O(m^{-2})$. Consequently the exact retained graph $Y=f_m(X,Z)$ is uniformly holomorphic on a fixed bidisk. In this paragraph $Z$ uses the fourth phase alone, independent of $U$.

\paragraph{From the surface to a nearby real plane curve.}
Use the first determinant of Section~\ref{surface} on squares of side $m^{-\eta}$ for fixed small $\eta>0$. It needs only holomorphic bounds and polynomial lattice steps as in \eqref{latsteps}. In a selected square let $P(X,Z,Y)$ be the resulting polynomial of degree at most $d$, normalized to coefficient norm one. For all but at most $d$ distinct sampled $Z$ the coefficient norm of $P(X,Z,Y)$ in $X,Y$ is at least $m^{-2d-2}$. Otherwise interpolate a coefficient polynomial containing a unit coefficient at $d+1$ such ordinates, separated by at least a constant times $m^{-1}$ in a bounded interval. Its coefficients would be $O_d(m^d m^{-2d-2})$. The exceptional ordinates use the individual-site estimate.

Put $B_m(X,Z)=P(X,Z,f_m(X,Z))$ locally. Along the retained sequence there is a fixed integer $J\ge1$ such that at every remaining sample
\begin{equation}\label{finite58}
 \max_{1\le j\le J}|\partial_X^j B_m(X,Z)|\ge m^{-J}.
\end{equation}
Otherwise choose an increasing sequence of orders with offending samples at increasing $m$. Normalize the corresponding slices as above. The zeroth value is smaller than every inverse power by the sample relation. All fixed derivatives would vanish in the limit of \eqref{slice58} at the limiting center by Cauchy convergence and polynomial amplification, contradicting the nonzero germ. This is a bound on separate real slices, not a joint normalization in $Z$.

Fix any large integer $B>2$ and $h=m^{-B}$. From \eqref{finite58} and bounded derivatives through order $J+1$, some derivative of order $j\le J$ retains its sign and at least half its lower bound over length $h$ if $B>J+1$, as we may assume. Taking a forward difference with step $h/j$ shows that somewhere on this interval $|B_m|\ge c_J m^{-J}h^J$. Choose $A>J(1+B)+2$. Replace $f_m$ by its real Taylor polynomial $F$ at a square sample of fixed degree $N$ with $\eta(N+1)>A+2$, taking $B>\eta$. On the enlarged square the error is $o(m^{-A})$. Thus $P(X,Z,F)$ has modulus below $m^{-A}$ at the sample and above $m^{-A}$ somewhere within horizontal distance $h$. By continuity one of the real level curves
\[
 P(X,Z,F(X,Z))=\pm m^{-A}
\]
passes within $h$ at this same $Z$. The two polynomials defining the curves are nonzero whenever samples remain, by the strict inequalities. Mapping the nearby point to $(X,F(X,Z))$ moves the original projected sample $(X,Y)$ by $O(h)$.

The images lie on a real plane algebraic curve of bounded degree depending only on the chosen degrees. Indeed modulo a nonconstant level polynomial of degree $e$, polynomials of degree at most $s$ span dimension at most $\binom{s+2}2-\binom{s-e+2}2$ for $s\ge e$. For large fixed $n$ the $\binom{n+2}2$ monomials in $X,F$ of degree at most $n$ therefore have dependent classes with $s=n\max(1,N)$. This gives a nonzero relation in the image coordinates. Ignore empty constant levels and multiply the two relations if necessary.

\paragraph{Returning to exact grid points.}
Choose a large fixed triangle degree $D'$ for a plane determinant before choosing $B$. Put $H=\binom{D'+2}2$, $Q=\binom H2$, $E=\binom{D'+2}3$. Take $B>2E+3$ as well. The actual determinant step is at least $m^{-2E}$ for large $m$. Replacing its rows by nearby curve points costs $O_{D'}(m^{-B})$ on bounded boxes.

On each irreducible image factor use the cuts in \eqref{cutrec} through order $H$ for the triangle monomials. Vertical lines, cut fibers and endpoint strips of width $m^{-1}$ involve boundedly many original abscissae by spacing. Each abscissa has at most one height: dropping both corrections changes $Y$ by $O(m^{-7/8+o(1)})=o(1/M)$. For nonvertical lines use the same graph argument directly. On the remaining dyadic pieces of scale $R_0$ the nearby rows on the graph have determinant $O((s/R_0)^Q)$ on intervals of length $s$ by the derivative bounds of Section~\ref{unequal}. Repeated nearby points give zero directly. Taking $s=R_0m^{-(2E+1)/Q}$ forces the original determinant to vanish. Thus the actual points lie on at most
\[
 O\big(m^{(2E+1)/Q}\log m\big)
\]
plane polynomials of degree at most $D'$ per square. The exponent tends to zero. The possibly much larger degree of the nearby curve affects only the constants in the cuts. In particular $B$ need not dominate that degree.

\paragraph{Counting the actual factors.}
For nonlinear factors the variable cutoff argument of Section~\ref{height57} gives exponent at most $\nu/2$ with arbitrarily small loss. For a nonvertical line, its points are within vertical error $e=m^{-7/8+o(1)}$ of the graph with the corrections omitted. That graph has second derivative bounded below by $m^{-t+o(1)}$ on the small interval by the very distant limits (for divergent ratio use $a^2$). Subtract the line. The set where the absolute difference is at most $e$ has at most two interval components by convexity. Each has length $O((e/m^{-t+o(1)})^{1/2})$ by the midpoint second difference. Hence the exponent on a line is at most
\[
 \max(0,\nu-7/16+t/2)=1/16+t\le (1+t)/4=\nu/2
 \qquad(0\le t\le1/5).
\]
Vertical lines have one abscissa. Restore the bounded completion factor.

Choose $\eta,\tau$ small, the plane degrees large for the prescribed losses, and extract before choosing $J,B,A,N$ in that order. The fixed-degree estimates apply along each such extraction. Including $p$ gives $1/3+1/4=7/12$.
\end{proof}
\sect{Two projections using the same height}\label{pairplanes59}
\begin{proof}[Proof of Theorem~\ref{global59}]
It suffices to treat $T<m^{5/4}$ by Proposition~\ref{far55}. Use Proposition~\ref{combined} and Proposition~\ref{highcount} to discard the low and exceptional counts as in Section~\ref{height57}. Extract $T=m^{1+t+o(1)}$, $0\le t\le1/4$. At $t=0$ use Proposition~\ref{global58} with the extracted vanishing envelope (extend it by zero off the subsequence). Hence assume $t>0$. Now $T/U\to\infty$. Fix $p$ at cost $1/3$ and target $1/4$ for the remaining exponent.

\paragraph{Height and fibers.}
Use $X=k/K$, $K=k_0$, $I_0=I(U_0)$, $a=I_0/K$, and the original height $Y$ with divisor $M$ in Section~\ref{lines}. Write $Y_*$ for the one-factor root at $x=w=0$ with the fourth correction omitted, using the independent variables of \eqref{slice58}. Use the common height
\[
 y=(Y-Y_*)/a^2,\qquad
 K=m^{\nu+o(1)},\quad \nu=(1+t)/2,\quad
 Ma^2=m^{\mu+o(1)},\quad \mu=1/2-t .
\]
The normalized one-factor graph $g_m(X)$ converges holomorphically to $1/(\lambda X^2)$ by the flattening calculation. In particular its local inverse converges on smaller disks to $(\lambda y)^{-1/2}$. When using this inverse with a second contribution present we subtract that contribution first, or take its limit zero as specified below.

A fixed $y$ specifies $U$. For fixed $p,U$ the remaining count has arbitrarily small exponent. If $S/m^2\to0$ use the squared indices and \eqref{scaletail54}: $T/U\to\infty$, $e\gtrsim m^{-1}$ and $e/s_0\le1+o(1)$ suffice, and the discarded terms are smaller than every inverse power. Otherwise $T^{3/2}/S=o(1)$ by $t\le1/4$ and the width argument of Section~\ref{far} applies. A fixed $(X,y)$ specifies three sites. The same holds for $(Z,y)$ below when $Z=l/L$ with $l=I(S)-I(U)$, $L=l_0$. In either case there are at most eight completions.

\paragraph{Counting on a plane factor.}
For either $V=X$ or $V=Z$ suppose the actual points in $(V,y)$ are on a plane polynomial of fixed degree. The divisor of $V$ has exponent $v\le1$. A factor depending only on $y$ uses the preceding fiber bound. For an irreducible factor of $V$-degree at least two use \eqref{weightedgrid} with $V^i y^j$, $0\le i<2$, $0\le j<n$. Its cost is
\begin{equation}\label{rect59}
 \frac{v+(n-1)\mu}{2n-1}\longrightarrow \mu/2\le1/4 .
\end{equation}
The cuts may take $y$ as abscissa. For degree one in $V$ a nonconstant denominator gives arbitrarily small exponent by \eqref{reconstruct53}--\eqref{resultant53}, in the original integer coordinates. Separate affine changes preserve coprimality and a genuine pole. The integers $k,l,I(U)$ are $O(m)$, since each is a phase index or a difference of indices among $2m+3$ interior sites. Thus only polynomial graphs $V=P_m(y)$ remain, including constants. For $V=X$ we can even discard degrees at least three: use $X^i y^j$, $0\le i<n$, $0\le j<3$. Their restrictions are independent by distinct leading degrees $i\deg P_m+j$. The exponent tends to $\nu/3\le5/24$.

\paragraph{Fourth position above $m^{15/8}$.}
The plane cover in Section~\ref{keep58} up to and including its return to the exact grid applies for $0<t\le1/4$. Indeed the slice remainder there divided by $a^j$ has second term of exponent
\[
 -(1-t)(j+1)+tj/2\le-3/4-5j/8 .
\]
The retained fourth correction is still $R_U$ alone, with change in $Y$ at most $m^{-7/8+o(1)}$. The small endpoint strip and exceptional ordinates use the individual-site estimate there, costing at most $1/4+3\tau/2$ up to arbitrarily small losses. The first determinant uses the original $Y$, and the second determinant step is unchanged. In particular small values on slices imply \eqref{finite58} after excluding the interpolation exceptions. The curve degree affects the number of derivative cuts but not the exponent of the lattice step. Only after obtaining the actual plane polynomials do we change to $y$.

For a remaining $X=P_m(y)$ of degree at most two, every assigned sample satisfies
\[
 |P_m(y)-g_m^{-1}(y)|\lesssim m^{-7/8+t+o(1)}.
\]
The third derivative of the inverse is bounded away from zero on the fixed small real interval. If there are $N\ge8$ distinct assigned heights, select four ordered heights at rank spacings at least $\lfloor(N-1)/3\rfloor$. Their third divided difference and the lattice spacing imply
\[
 N\lesssim 1+Ma^2(m^{-7/8+t+o(1)})^{1/3}.
\]
The resulting exponent is at most $\max(0,5/24-2t/3)<1/4$. No bound on the coefficients of the quadratic was needed.

\paragraph{Fourth position at most $m^{15/8}$.}
Use the divergent chart of Section~\ref{height57} in $X,Z$. The strict restriction $t<2\delta$ used there may be relaxed here at $\delta=1/8$, since
\[
 (w_0/b^2)^{j+1}/a^j
 \le m^{-(j+1)/8+tj/2+o(1)}\le m^{-1/8+o(1)}
\]
for every fixed $j$, where $b=I_0/L$. This gives the same nonzero normalized composition and polynomial amplification, even at $t=1/4$. Use the first surface determinant and the monic polynomial $W_m$ of Section~\ref{surface} on a retained square.

Apply the second determinant there twice, to $(X,Y)$ and $(Z,Y)$. To justify the change, replace the horizontal monomial in the contour formula for $R_H$ by $H=X^i f_m(X,Z)^j$ or $Z^i f_m(X,Z)^j$, with $f_m$ the original holomorphic height. The same remainder formula holds for any bounded holomorphic $H$ by Cauchy's formula, and the height substitution costs only an all-orders error. The dimension per power in \eqref{striporder} is still at most the degree of $W_m$. The actual steps are $(KM)^{-B_D}$ and $(LM)^{-B_D}$, both at least $m^{-2B_D}$ eventually. Thus the same square yields two nonzero plane relations, one for each projection, without another subdivision. In each projection all maximal evaluation minors vanish on the entire retained sample set, so each evaluation matrix has a nonzero kernel even with repeated projected rows. Choose one kernel vector per matrix before assigning factors. After the affine change to $y$, assign each sample one factor from each relation. There are at most $D^2$ pairs. If either factor admits the plane count, lift its points using the eight completions per projected pair (or the fixed-height estimate for a factor in $y$ alone). No product of the two counts is taken. The remaining pairs impose
\begin{equation}\label{double59}
 X=P_m(y),\qquad Z=Q_m(y)
\end{equation}
with $\deg P_m\le2$ and $\deg Q_m\le D$.

\paragraph{The two polynomial graphs.}
Write $\theta_m=b^2/a^2\le1$. In normalized coordinates the graph at the samples is
\begin{equation}\label{split59}
 y=g_m(X)+\theta_m H_m(X,Z)+O(m^{-\infty}),
 \qquad H_m(X,Z)\longrightarrow 1/(\lambda Z^2)
\end{equation}
on fixed smaller disks, with holomorphic convergence. Indeed subtract the root with the second factor removed in the divergent chart expansion. The $x_2^2$ term gives the stated limit and the mixed term divided by $b^2$ is $O(a^2)$. Also $\theta_m\ge m^{-1}$ eventually by the divisor bounds.

We show that each such pair has at most $(2D+5)^2$ distinct assigned heights eventually along the extraction. Use a small fixed closed interval about one for both polynomial values and a small fixed closed interval about the limiting sample height $(1+\theta_*)/\lambda$, where $\theta_*=\lim\theta_m$. The intervals lie strictly inside the corresponding chart neighborhoods (for height we need only boundedness). The simultaneous real preimage in the height interval has at most $2D+5$ components: each gap between consecutive components has a distinct left endpoint on a polynomial boundary, with at most $2(2+D)$ such roots. Ignore constant constraints satisfied everywhere.

If the bound fails along a sequence, choose a component with more than $2D+5$ assigned heights. Write it as $y=y_c+rz$, $0\le z\le1$, with $y_c$ its left endpoint and $r>0$ its length. The rescaled polynomials $P_m^*,Q_m^*$ have bounded coefficients by interpolation on $[0,1]$. Extract limits $P,Q$, $r_*$ and $y_*=\lim y_c$. A fixed complex neighborhood of this whole interval is available by the strict chart margins and bounded coefficients. Heights in the scaled variable remain polynomially separated since $r$ is bounded above. If $r_*=0$, both endpoints eventually lie inside the height interval because the component contains a sample tending to its center. At an endpoint at least one polynomial reaches a boundary value, whereas at a sample both tend to one. Passing to a subsequence gives at least one nonconstant limit.

The limiting difference in \eqref{split59} is
\[
 y_*+r_*z-\lambda^{-1}(P(z)^{-2}+\theta_*Q(z)^{-2}).
\]
For $r_*>0$ it cannot vanish identically by growth at infinity. For $r_*=0$ each nonconstant term of positive weight in the rational sum is positive on the interval and tends to zero at real infinity. Thus the only possible identity has $\theta_*=0$ and $P$ constant. Outside that case clearing $P^2Q^2$ gives a nonzero polynomial of degree at most $2D+5$. By the proof of Lemma~\ref{samples} there are at most this many assigned heights: count the limiting zeros on the interval with multiplicity, using disjoint disks and the all-orders sample error.

In the exceptional case $Q$ is nonconstant, $P=1$ and $y_*=1/\lambda$. Write $h_m=g_m^{-1}$. Inverting \eqref{split59} in $X$ on a smaller fixed neighborhood gives at the samples
\[
 P_m^*(z)-h_m(y_c+rz)=\theta_m C_m(z)+O(m^{-\infty}),
 \qquad C_m(z)\longrightarrow 1/(2Q(z)^2).
\]
Indeed the inverse is holomorphic in a free multiplier on $H_m$ near zero. Its first derivative is $-H_m/g_m'$ at the unperturbed inverse and the remaining terms after division by $\theta_m$ are $O(\theta_m)$.

Subtract from $P_m^*$ the cubic Taylor expansion of $h_m(y_c+rz)$ in $rz$. The coefficient of $z^3$ has modulus at least $c r^3$, since $\deg P_m\le2$ and the limiting inverse $(\lambda y)^{-1/2}$ has nonzero third derivative at $1/\lambda$. Divide the exact difference including the correction by the maximum of the cubic coefficient norm (all four coefficients of the difference) and $\theta_m$. The normalized Taylor error is $O(r)$ and the sample errors retain all orders since $\theta_m\ge m^{-1}$. After extraction the limit is a polynomial of degree at most three minus a nonnegative multiple of $1/(2Q^2)$, with the polynomial and multiplier not both zero. Clearing $Q^2$ gives a nonzero polynomial of degree at most $2D+3$, since $Q$ is nonconstant. The same zero count again contradicts the selected component.

This proves the fixed-site exponent $1/4$ after taking the subdivision losses small and the rectangle lengths large for the prescribed loss. The two projections are used on the same subset, so their exponents are not added. Adding $1/3$ gives $7/12$ for $T<m^{5/4}$. Combining the two ranges with smaller losses proves the theorem.
\end{proof}

\sect{Inputs from the alternating family}\label{sources61}
\paragraph{Source of the assumed estimates.}
For P3~\cite{P3}, the section and equation numbers refer to the submitted source of 20 December 2026.

\paragraph{Where the P3 estimates enter.}

The table lists the inputs used throughout the proof. For Proposition~\ref{far55}, Lemma~\ref{radial60} derives P3 (13a) and the first-root separation internally. Section~\ref{rows} proves the band estimate directly. The proof of P3 (16) also uses the P3 Section 20 estimate, now supplied here. Section~\ref{lowcomplete} uses P3 (16) only for $U\le m/20$ and reuses the root disk of P3 Section 14 and the row and column bounds of Section~\ref{rows}. 
\begin{center}\small
\begin{tabular}{@{}p{.26\linewidth}p{.50\linewidth}p{.15\linewidth}@{}}
\toprule
P3 source & Input & Used here\\
\midrule
1--2, 4--5 & Midpoint, sites, factorization and spacing & 1--4\\
12 & At most eight completions of a fixed triple & 2, \ref{far}, \ref{pairplanes59}\\
2, 14, (4) & Linear coefficient, root disk and quadratic identity & 3--4\\
15 & Opposite changes ($m\ge300$) in the endpoint band & 3--4\\
18--19, (6), (10) & Spacing, diagonal and exponential bound in the proof of (10) & 4, \ref{far}\\
14, after (5) & Unit column sign above $s$ & 4\\
21, proof of (17a) & Endpoint derivative of the residual $J$ & 3\\
21, proof estimates & Original column tails under the ranges in Section 4 here & 4\\
21, (16) and proof & Gap and sign constraints for $U\le m/20$ & 4, \ref{lowcomplete}\\
\bottomrule
\end{tabular}
\end{center}

\paragraph{Disclosure.}
ChatGPT generated the principal mathematical arguments, manuscript text and computational checks. These checks use shared inputs and cover selected identities and estimates. Independent review of the full proof is pending.


\begin{thebibliography}{9}
\bibitem{BP} E. Bombieri and J. Pila,
\emph{The number of integral points on arcs and ovals},
Duke Math. J. \textbf{59} (1989), no.~2,
\href{https://doi.org/10.1215/S0012-7094-89-05915-2}{doi:10.1215/S0012-7094-89-05915-2}.
\bibitem{HS} M. Huxley and P. Sargos,
\emph{Points entiers au voisinage d'une courbe plane de classe $C^n$},
Acta Arith. \textbf{69} (1995), 359--366,
\href{https://doi.org/10.4064/aa-69-4-359-366}{doi:10.4064/aa-69-4-359-366}.
\bibitem{P3} A. Sadahiro,
\emph{Five-site cancellation of a cubic coefficient at every nonnegative baseline increment},
\href{https://hexagonmath.org/2612.04824v1}{Hexagon 2612.04824v1} (2026).
\end{thebibliography}
\end{document}